\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,enumitem}
\usepackage[margin=1.05in]{geometry}
\usepackage{microtype,needspace,xcolor}
\definecolor{ink}{RGB}{22,52,103}
\usepackage[colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,pdfencoding=auto,
  pdftitle={A finite-time singularity for Ricci flow on K3 times a circle}]{hyperref}
\usepackage{bookmark}
\setlist[enumerate]{leftmargin=1.8em,itemsep=.2em,topsep=.4em}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\numberwithin{equation}{section}

\newcommand{\step}[1]{\par\smallskip\noindent\textit{#1.}\enspace\ignorespaces}
\makeatletter
\newcommand{\resultmark}[2]{\bookmark[level=\ifnum\value{subsection}>0 3\else 2\fi,
  dest=\@currentHref]{#1 \thetheorem. #2}}
\makeatother
\newcommand{\Ric}{\operatorname{Ric}}
\newcommand{\Rm}{\operatorname{Rm}}
\newcommand{\Scal}{\operatorname{Scal}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Id}{\operatorname{Id}}
\newcommand{\dd}{\mathrm{d}}
\newcommand{\ii}{\mathrm{i}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\T}{\mathbb{T}}
\newcommand{\NN}{\mathcal{N}}
\newcommand{\PP}{\mathcal{P}}
\newcommand{\GG}{\mathcal{G}}
\newcommand{\OO}{\mathcal{O}}
\newcommand{\LL}{\mathcal{L}}
\newcommand{\QQ}{\mathcal{Q}}
\newcommand{\RR}{\mathcal{R}}
\newcommand{\WW}{\mathcal{W}}
\newcommand{\BB}{\mathcal{B}}
\newcommand{\AAop}{\mathcal{A}}
\newcommand{\DD}{\mathcal{D}}
\newcommand{\HH}{\mathcal{H}}
\newcommand{\ZZ}{\mathcal{Z}}
\newcommand{\KK}{\mathcal{K}}

\begin{document}
\begin{center}
\Large\textbf{Closed Ricci flows with bounded scalar curvature  and finite-time curvature blowup in dimension at least five}
\par\vspace{1em}
{\large Yuxing Deng and Wenxuan Wu}
\end{center}

\medskip
\begin{abstract}
We construct a Ricci flow on $\mathrm{K3}\times S^1$ that develops a finite-time singularity with uniformly
bounded scalar curvature. We determine the blow-up rates and the distinct locations of the
full and Ricci curvature maxima, and obtain the sharp range of uniform time-slice $L^p$ bounds
for the Ricci tensor. Flat products give examples in every dimension at least five.
\end{abstract}
\pdfbookmark[1]{Contents}{contents}
\tableofcontents
\clearpage

\Needspace{9\baselineskip}
\section{Introduction}\label{sec:1}
Can a Ricci flow on a closed manifold develop a singularity in finite time while its scalar curvature
stays bounded? For a flow $\partial_tg=-2\Ric(g)$, the scalar curvature $S=\tr_g\Ric$ satisfies
\[
  \partial_t\dd\mu_g=-S\dd\mu_g,\qquad(\partial_t-\Delta_g)S=2|\Ric|^2_g.
\]
A bound on $S$ controls the change of volume at every point. The second identity raises a more
delicate question. How can the positive source $2|\Ric|^2$ become unbounded without forcing $S$ to
become unbounded as well? We exhibit this behavior on a five-manifold. We compute how quickly
the regions of large $|\Ric|$ shrink as the singular time approaches.

We place the singular time at zero and write $\tau=-t$, $Q(t)=\max|\Rm(g(t))|$ and $A(t)= \max|\Ric(g(t))|$. For $k=2N$ let $0<y_1<\cdots<y_N$ be the positive roots of $P_k$, where
\[
  P_j(y)=e^{-\partial^2_y}y^j=\sum^{\lfloor j/2\rfloor}_{b=0}\frac{(-1)^bj!}{b!(j-2b)!}y^{j-2b}.
\]
We write $\ZZ_k$ for the set of all roots of $P_k$ and put $c_k=2|P'_k(y_1)|$ and $\Lambda=\sqrt{384}$. We use the norm
of the full four-covariant curvature tensor.

\Needspace{4\baselineskip}
\begin{theorem}[Finite-time singularity in dimension five]\label{res:finite-time-singularity-in-dimension-five}
\resultmark{Theorem}{Finite-time singularity in dimension five}
For each integer $N\ge6$ there are
constants $T,\lambda_0>0$ such that, for every $0<\lambda<\lambda_0$, there is a smooth Ricci flow $g(t)$ on
$M=\mathrm{K3}\times S^1$, $-T\le t<0$, satisfying
\begin{gather*}
  \sup_{M\times[-T,0)}|\Scal|<\infty,\\
  \lim_{\tau\downarrow0}\tau^{N+1/2}Q(-\tau)=\frac{\Lambda}{\lambda^2c_k},\qquad\lim_{\tau\downarrow0}\tau^{3/2}A(-\tau)=\frac{y_N}{4}.\tag{1.1}\label{eq:1.1}
\end{gather*}
For any choice of $x_t\in M$ with $|\Rm|(x_t,t)=Q(t)$, one has $\tau^{3/2}|\Ric|(x_t,t)\to y_1/4$. The maximal
time is zero and the singularity is of Type II.
\end{theorem}
In particular, the ratio $|\Ric|(x_t,t)/A(t)$ tends to $y_1/y_N<1$. Thus the two curvature maxima
are attained at different points for all $t$ sufficiently close to zero. The critical exponent for the
Ricci tensor also depends on $N$.

\Needspace{4\baselineskip}
\begin{corollary}[Flat products and the critical Ricci exponent]\label{res:flat-products-and-the-critical-ricci-exponent}
\resultmark{Corollary}{Flat products and the critical Ricci exponent}
Let $n\ge5$. The flows of Theorem~\ref{res:finite-time-singularity-in-dimension-five} and their products with flat tori give flows
on $\mathrm{K3}\times\T^{n-4}$ with the same pointwise limits. The full curvature is uniformly bounded in $L^2$ on
time slices. For every real $1\le j<\infty$,
\[
  \sup_{-T\le t<0}\int|\Ric|^j\dd\mu_t<\infty \iff j\le j_{\ast}=\frac{4N+4}{3}.\tag{1.2}\label{eq:1.2}
\]
\end{corollary}
The endpoint is included. For example, when $N=6$ the integral with $j=28/3$ remains
bounded, even though $A(t)$ diverges. In Section~\ref{sec:12} we identify the part of the critical integral that
concentrates near the exceptional spheres.
\Needspace{8\baselineskip}
\subsection{The extension problem and the role of the circle}\label{sec:1.1}
Hamilton's extension theorem \cite{r4} ensures smooth continuation of a closed Ricci flow across a
finite endpoint if the full curvature stays uniformly bounded. Šešum \cite{r10} proved that a bound
on $|\Ric|$ suffices. For a Type I singularity, Enders, Müller and Topping \cite[Theorem 1.8]{r3} showed
that the scalar curvature itself must become unbounded. In \eqref{eq:1.1} one has $\tau Q(-\tau)\to\infty$ and
$A(-\tau)/Q(-\tau)\to0$. Thus the Ricci tensor diverges on the original scale and tends to zero when
its norm is measured in units of the maximum curvature.

The four-dimensional extension result in \cite{r7} and the higher-dimensional examples in \cite{r8} provide
two points of comparison. Neither is an input to the construction. The geometric question here
is how one additional direction can change the evolution of a nearly Ricci-flat four-dimensional
region.

The Kummer resolution replaces the sixteen singular points of $\T^4/\{\pm1\}$ by exceptional spheres.
Brendle and Kapouleas \cite{r2} used Eguchi--Hanson metrics at the sixteen points to construct an
ancient flow whose resolution scales tend to zero in the remote past. In our construction the scale
and the identification of the end of each resolution vary along a circle. The same complex function
governs all sixteen resolutions. Its modulus measures the square of the transverse length, and its
phase specifies a rotation. The circle variable enters the Ricci tensor through the first and second
derivatives of these data. Taking a flat product at this stage would remove precisely those terms.
\Needspace{8\baselineskip}
\subsection{The heat profile and the two curvature maxima}\label{sec:1.2}
The leading equation for the complex parameter is the heat equation on the circle. To see the
effect of the phase, write a nonvanishing heat solution locally as $\zeta=me^{\ii\theta}$. Then
\[
  e^{-\ii\theta}\zeta_{zz}=m_{zz}-m\theta^2_z+\ii(2m_z\theta_z+m\theta_{zz}),\qquad e^{-\ii\theta}\zeta_t=m_t+\ii m\theta_t.
\]
Consequently
\[
  m_t=m_{zz}-m\theta^2_z,\qquad\theta_t=\theta_{zz}+2(\log m)_z\theta_z.
\]
At a spatial minimum of $m$, the term $-m\theta^2_z$ can dominate $m_{zz}\ge0$. This permits a shrinking
resolution at a minimum. The linearized geometric meaning of the two components is a change of
area of the exceptional sphere and a rotation at infinity.

For the reference solution we prescribe at $t=0$ the finite Fourier sum $\lambda^2(2-2\cos z)^N(1+\ii\sin z)$.
At $z=\sqrt{\tau}y$, its real and imaginary parts, divided by $\lambda^2\tau^N$, have leading terms $P_k(y)$ and
$\sqrt{\tau}P_{k+1}(y)$. Since $P_{k+1}(y_{\ast})=-2P'_k(y_{\ast})\ne0$ at a root $y_{\ast}$ of $P_k$, the imaginary part separates the
solution from zero there. The transition between the two terms occurs on the scale $z-y_{\ast}\sqrt{\tau}=O(\tau)$.
In that interval the transverse length $\sqrt{m}$ is of order $\lambda\tau^{N/2+1/4}$, and hence
\[
  \frac{\sqrt{m}}{\tau}=O(\lambda\tau^{N/2-3/4}),\qquad\frac{\tau}{\sqrt{\tau}}=\sqrt{\tau}.
\]
The first ratio allows us to freeze the geometry after transverse dilation. The second separates the
intervals associated with distinct roots.

The reason for the two locations in Theorem~\ref{res:finite-time-singularity-in-dimension-five} is visible in the leading terms at an exceptional
sphere over $z=y_{\ast}\sqrt{\tau}+\tau D$. For bounded $D$, Section~\ref{sec:11} gives
\[
  \lambda^2\tau^{N+1/2}|\Rm|=\frac{\Lambda}{|P'_k(y_{\ast})|\sqrt{D^2+4}}+o(1),\qquad\tau^{3/2}|\Ric|=\frac{|y_{\ast}|}{2\sqrt{D^2+4}}+o(1).
\]
Both expressions are largest at $D=0$ for a fixed root. Among the positive roots $|P'_k|$ is smallest
at $y_1$, whereas the second expression increases with $y_{\ast}$. The full curvature therefore selects the
innermost pair of roots and the Ricci tensor the outermost pair.
\Needspace{8\baselineskip}
\subsection{Proof structure}\label{sec:1.3}
The proof separates the control of scalar curvature from the construction of the flow.
Sections~\ref{sec:2} and~\ref{sec:3} specify the reference profile and the lifts of the circle and time directions.
Proposition~\ref{res:axial} computes the spatial Ricci tensor. The correction in Lemma~\ref{res:slice-correction}
cancels the term that would give a large trace, leaving a trace-free leading term.
Only after this spatial calculation do we add the time derivative. Lemma~\ref{res:order-two}
then identifies the heat operator on the complex parameter. An estimate for the space-time
residual alone would give no bound on the spatial trace.

Section~\ref{sec:5} sets up the weighted spaces and the equation. The exterior and circle heat problems
in Section~\ref{sec:6} require different terminal moments. On each Eguchi--Hanson slice the
Lichnerowicz operator has a three-dimensional decaying kernel. Lemma~\ref{res:projector} bounds
the projection onto it. Proposition~\ref{res:uniform-product-solver} solves the heat equation on the
orthogonal complement, uniformly in the length of the time interval. This uniformity matters
because the interval becomes arbitrarily long in units of the smallest resolutions.
Lemmas~\ref{res:product-liouville-theorem} and~\ref{res:flat-limit} exclude the two possible nonzero limits in the proof of the estimate.

In Section~\ref{sec:8} we combine the exterior and product solvers into a linear map $J_{\ast}$. For $J_{\ast}F=(h,e)$,
where $h$ is a metric correction and $e$ a complex heat source, we have
\[
  \NN(e,h)=F+(\AAop J_{\ast}-\Id)F+\RR(J_{\ast}F).
\]
Lemma~\ref{res:glue-error} separates the six contributions to the linear error. Proposition~\ref{res:uniform-approximate-right-inverse}
sums their bounds. Proposition~\ref{res:nonlinear-estimate} controls the remainder and its variation.
Retaining the dependence of the logarithmic derivative on the transverse radius gives a
positive power even at $N=6$. We fix $N$ and then $t_0$ by Lemma~\ref{res:splitting-and-differentiation}. We choose
the interpolation maps, charts and cutoffs before taking $\lambda$ small. The estimates are
uniform in the upper time cutoff $-\varepsilon$.

Section~\ref{sec:10} gives two constructions. Proposition~\ref{res:truncated-equation} and Corollary~\ref{res:limit-with-matched-initial-data}
give a solution by passage to the limit on compact time intervals. Proposition~\ref{res:direct}
works directly on the half-open interval. Both arguments use Proposition~\ref{res:smooth-ricci-flow-on-the-fixed-manifold}
to remove the drift. Section~\ref{sec:11} proves Theorem~\ref{res:finite-time-singularity-in-dimension-five}, and Sections~\ref{sec:12} and~\ref{sec:14} prove Corollary~\ref{res:flat-products-and-the-critical-ricci-exponent}.
Section~\ref{sec:13} compares scalar curvature with heat evolution for the metric at a fixed earlier time. The
comparison theorem and the product theorem hold independently of the construction. Appendix~\ref{sec:A}
treats a heat profile on a two-dimensional base, and Appendix~\ref{sec:B} gives independent checks of the
model constants.
\Needspace{8\baselineskip}
\subsection{Conventions}\label{sec:1.4}
We take $\Delta=\operatorname{div}\nabla$, $\BB h=\operatorname{div}h-\frac{1}{2}\dd\tr h$ and
\[
  \Delta_Lh=\Delta h+2\Rm\ast h-\Ric\circ h-h\circ\Ric,\qquad(\Rm\ast h)_{ij}=R_{ikjl}h^{kl},\qquad\Rm\ast g=\Ric.
\]
Thus $2D\Ric[h]=-\Delta_Lh+\LL_{(\BB h)^{\sharp}}g$. We write $\partial^{[j]}$ for a derivative of parabolic order $j$, counting
each time derivative twice. Constants in $\lesssim$ may depend on $N,t_0$ and fixed charts and cutoffs.
They are uniform in small $\lambda$ and $0<\varepsilon<t_0/4$ through Section~\ref{sec:10} unless otherwise specified. In
terminal limits $\lambda$ is fixed.

The convention for $R_{ikjl}$ is that the curvature endomorphism of a pair $e_i,e_k$ has $(j,l)$ entry
$\langle R(e_i,e_k)e_l,e_j\rangle$. In an orthonormal frame $|\Rm|^2$ sums over all ordered index quadruples. We
derive the lower order terms in the variation formula. The connection derivative of $g+\varepsilon h$ at zero is
\[
  (\delta\Gamma)^k_{ij}=\frac{1}{2}g^{kl}(\nabla_ih_{jl}+\nabla_jh_{il}-\nabla_lh_{ij}).
\]
Taking $\nabla_k(\delta\Gamma)^k_{ij}-\nabla_j(\delta\Gamma)^k_{ik}$, commuting the divergences past the first two derivatives, and using
$(\delta\Gamma)^k_{ik}=\frac{1}{2}\nabla_i\tr h$ gives
\begin{gather*}
  2D\Ric[h]_{ij}=-\Delta h_{ij}+\nabla_i(\operatorname{div}h)_j+\nabla_j(\operatorname{div}h)_i-\nabla_i\nabla_j\tr h\\
  +\Ric_i^kh_{kj}+\Ric_j^kh_{ki}-2R_{ikjl}h^{kl}.
\end{gather*}
This fixes the signs of both gauge transformations used later. Tensor identities are real-linear even
when a complex parameter denotes two real components.

\medskip
\noindent\textbf{Declaration of AI use.}
This paper is primarily generated by Chatgpt. We only told the Chatgpt to try constructions on closed manifolds which admit Ricci-flat metrics. We do not fully understand the content of the paper yet. We may update the paper after all the arguments and results are independently checked by the authors.

\Needspace{9\baselineskip}
\section{The heat profile and the transverse scale}\label{sec:2}
On $S^1=\R/(2\pi\mathbb{Z})$ for $-t_0\le t<0$ put $F=2-2\cos z$ and
\[
  \zeta_0=\lambda^2e^{t\partial^2_z}[F^N(1+\ii\sin z)],\quad\delta=(\tau+F)^{1/2},\quad s=\lambda^{1/N}\delta,\quad a^2=m_0=|\zeta_0|.\tag{2.1}\label{eq:2.1}
\]
Only a finite Fourier sum is evolved backwards. First fix $t_0$ small, then take $\lambda$ small with
$s_{+}=\sup s<1$.

\Needspace{4\baselineskip}
\begin{lemma}[Splitting and differentiation]\label{res:splitting-and-differentiation}
\resultmark{Lemma}{Splitting and differentiation}
There are constants independent of $t,\lambda$ such that, for
$j\ge1$,
\begin{gather*}
  c\lambda^2\delta^{2N+1}\le m_0\le C\lambda^2\delta^{2N},\qquad cs^{N+1/2}\le a\le Cs^N,\tag{2.2}\label{eq:2.2}\\
  |\partial^{[j]}\zeta_0|\lesssim_j\lambda^2\delta^{2N-j},\qquad|\partial^{[j]}\log\zeta_0|\lesssim_jL^j,\tag{2.3}\label{eq:2.3}\\
  L=s^{2N-1}/a^2,\qquad cs^{-1}\le L\le Cs^{-2}.\tag{2.4}\label{eq:2.4}
\end{gather*}
Also $|\zeta_{0,t}/\zeta_0|\lesssim\delta^{-3}$. Logarithms are local.
\end{lemma}
\begin{proof}
\textit{Real roots and interlacing.}\enspace
The relations $P'_j=jP_{j-1}$ and $P_{j+1}=yP_j-2P'_j$ follow by comparing coefficients. At
successive simple zeros of $P_j$ the signs of $-2P'_j$ alternate, with the two outer signs opposite to
the corresponding signs of the monic $P_{j+1}$ at infinity. Induction from $P_1=y$ gives simple real
interlacing roots. Evenness and $P_{2N}(0)\ne0$ give the root count.

More explicitly, if $r_1<\cdots<r_j$ are the roots of the monic $P_j$, then $\mathrm{sgn}P'_j(r_i)=(-1)^{j-i}$.
Thus $P_{j+1}$ has a zero in every gap, one beyond $r_j$ and one before $r_1$. This accounts for its degree,
so every one is simple. Differentiating the recurrence also gives
\[
  P''_j=\frac{1}{2}(yP'_j-jP_j),\qquad P_{2N}(0)=(-1)^N(2N)!/N!.
\]
Both formulas will be used in locating maxima.
\step{Expansion at the parabolic scale}
Set $h=\sqrt{\tau}$, $z=hy$. In the Taylor series of the finite Fourier solution each terminal monomial
$z^j$ contributes $h^jP_j(y)$, by $\partial_t=\partial^2_z$. Parity separates the next two remainders. Uniformly for
$|y|\le K$ in each fixed $C^l_y$,
\[
  \frac{\zeta_0(hy,-h^2)}{\lambda^2h^{2N}}=P_k(y)+O(h^2)+\ii h(P_{k+1}(y)+O(h^2)).\tag{2.5}\label{eq:2.5}
\]
To see the differentiated form of this expansion, write the terminal function divided by $\lambda^2$ as
$\sum_{j\ge k}b_jz^j$. The finite Fourier sum is jointly analytic in $(z,t)$. Its term with spatial degree $l$
and time degree $q$ has coefficient $(l+2q)!b_{l+2q}/(l!q!)$. Under the substitution above it acquires
the factor $h^{l+2q}(-1)^qy^l$. Collecting the finitely many terms of each degree gives $b_jh^jP_j(y)$. In
particular $b_k=1$, $b_{k+1}=\ii$, and the even and odd coefficients are respectively real and purely
imaginary. Taylor's theorem in $h$ for this analytic expression and its first $l_0$ derivatives in $y$ gives
a uniform remainder on any fixed compact $y$-interval. This also permits two differentiations in
Section~\ref{sec:11}.
\step{Separation from zero}
At each root $y_{\ast}$, $P_{k+1}(y_{\ast})=-2P'_k(y_{\ast})\ne0$. Use the imaginary part in disjoint small neighborhoods
and the real part on the compact remainder. Here $\delta\asymp h$.

For $Kh\le|z|\le r_0$, the $b$th real time term for $1\le b\le N$ costs $C|z|^{2N}(\tau/z^2)^b$. The unexpanded
Fourier remainder is $O(\tau^{N+1})$. Thus the real part divided by $\lambda^2z^{2N}$ is $1+O(z^2)+O(\tau/z^2)$. Choose
$K$ large and $r_0$ small. Off this ball use uniform convergence at time zero. Differentiation gives
the derivative estimate by the same argument through order $2N$, and higher orders follow from
bounded Fourier coefficients. Since $s\le\delta$, \eqref{eq:2.2} follows. Finally
\[
  \frac{|\partial^{[j]}\zeta_0|}{a^2}\lesssim_jLs^{1-j}\lesssim_jL^j.
\]
Products of such quotients give the logarithmic estimates. For the time quotient divide the
sharper bound $\lambda^2\delta^{2N-2}$ by the lower bound in \eqref{eq:2.2}. \par For an alternative direct check of the uniform
derivative estimate, set $G=F^N(1+\ii\sin z)$ and $j=l+2q$. A derivative $\partial^l_z\partial^q_t$ of the heat solution
is $\lambda^2e^{t\partial^2_z}G^{(j)}$. For $j\le k$, expand this last exponential through $b=\lfloor(k-j)/2\rfloor$. The summands are
bounded by $C\lambda^2\tau^b|z|^{k-j-2b}$, and the remainder is bounded by $C\lambda^2\tau^{\lfloor(k-j)/2\rfloor+1}$. Since $\sqrt{\tau}+|z|\asymp\delta$
near the vertex, the claimed estimate follows throughout the overlap of the three regions. For the
logarithm, each term has the form
\[
  C\prod^d_{\ell=1}\frac{\partial^{[i_{\ell}]}\zeta_0}{\zeta_0},\qquad i_{\ell}\ge1,\qquad\sum_{\ell} i_{\ell}=j.
\]
The bound $L^ds^{d-j}\lesssim L^j$ follows from $sL\gtrsim1$. Absolute phase values never enter this argument.
\end{proof}

\Needspace{8\baselineskip}
\subsection{Parameters and separation}\label{sec:2.1}
We use the following parameters.
\begin{gather*}
  \sigma=\frac{1}{4},\quad\alpha=(16N+8)^{-1},\quad\kappa=(N+\frac{1}{2})\alpha=\frac{1}{16},\\
  \nu=3N-\frac{19}{4},\quad\beta=\nu+\sigma(N+\frac{1}{2})=\frac{13N}{4}-\frac{37}{8},\\
  g_{\ast}=\frac{19}{8},\qquad B=s^{g_{\ast}},\quad P=s^{35/16},\quad D_{\mathrm{in}}=s^{11/2}.\tag{2.6}\label{eq:2.6}
\end{gather*}
Here $P$ without an integer polynomial index denotes a patch radius.

\Needspace{4\baselineskip}
\begin{lemma}[Separation of scales and comparison on a patch]\label{res:scales}
\resultmark{Lemma}{Separation of scales and comparison on a patch}
For $N\ge6$ the radii in \eqref{eq:2.6} satisfy
\[
  a\ll D_{\mathrm{in}}\ll B^2\ll B\ll P\ll\delta^2,\qquad PL+B/P\lesssim s^{3/16},\qquad BL\lesssim s^{3/8}.\tag{2.7}\label{eq:2.7}
\]
On every fixed enlargement of a $P$-patch the quantities $\delta,s,a,L$ are comparable to their central values. The change of any continuous local lift of $\log\zeta_0$ along a direct path in the patch is $O(PL)$, with the right side evaluated at the center.
\end{lemma}
\begin{proof}
Here $\ll$ means that the ratio tends to zero uniformly as $\lambda\to0$. In the metric $d_p=|z-z'|+|t-t'|^{1/2}$ using
circle distance, $\delta$ is Lipschitz since $\sqrt{F}=2|\sin(z/2)|$. Thus $\delta,s$ are comparable on any fixed multiple
of a $P$-patch. Integrate the coarse logarithmic bounds to get variation $O(Ps^{-2}+P^2s^{-4})=o(1)$
there. This compares $a$, hence $L$ itself. A second integration gives variation $O(PL)$ of log-modulus
and local phase. For later use the actual ratios in \eqref{eq:2.7} can be bounded separately by
\[
  \frac{a}{D_{\mathrm{in}}}\lesssim s^{N-11/2},\quad\frac{D_{\mathrm{in}}}{B^2}=s^{3/4},\quad\frac{B^2}{B}=s^{19/8},\quad\frac{B}{P}=s^{3/16},\quad\frac{P}{\delta^2}=\lambda^{2/N}s^{3/16}.
\]
For $PL$ and $BL$ subtract $2$ from the exponents of $P$ and $B$. On a time strip, a path between
two points of a patch can first move in the circle direction and then vertically in time. The
two contributions to the change of $\log\zeta_0$ are $O(PL)$ and $O(P^2L^2)$ after the coarse comparison.
Exponentiation yields $a'/a=1+O(PL)$ when the central value of $L$ is used. This argument only
needs a lift of the phase along the path.
\end{proof}

\Needspace{8\baselineskip}
\subsection{Weights adapted to the transverse radius}\label{sec:2.2}
In each transverse tube let $\rho$ be quotient radius. Cap $r$ at a fixed scale off the tubes and define
\[
  r=(\rho^4+a^4)^{1/4},\quad D=\delta+r,\quad W=\lambda^{\beta/N}D^{\beta}r^{-\sigma},\quad U=s^{\beta}a^{-\sigma},\quad V=s^{\nu},\quad\Theta=V/a^2.\tag{2.8}\label{eq:2.8}
\]

\Needspace{4\baselineskip}
\begin{lemma}[Comparison of the weights]\label{res:weights}
\resultmark{Lemma}{Comparison of the weights}
For $r\lesssim\delta$ one has
\[
  W\asymp U(a/r)^{\sigma},\qquad s^{1/8}\lesssim U/V\lesssim1,\qquad W/r^2\lesssim\Theta\lesssim s^{N-23/4}.\tag{2.9}\label{eq:2.9}
\]
On the whole space $\sup(W+W/r^2)\lesssim s_+^{1/4}$. The cubic expression $a^3L^3/U$ is $O(s^{1/4})$.
\end{lemma}
\begin{proof}
In the inner region substitute the definitions to obtain
\[
  U/V=(s^{N+1/2}/a)^{\sigma},\qquad\frac{W}{r^2}\asymp\frac{U}{a^2}(a/r)^{2+\sigma}\lesssim\frac{s^{\nu}}{a^2}\lesssim s^{\nu-2N-1}.
\]
The lower estimate on $U/V$ uses $a\lesssim s^N$ and the upper one uses $a\gtrsim s^{N+1/2}$. Since $\sigma/2=1/8$, the
two weights can differ by a small power. In the core this distinction is important for the forcing
induced by the projection. It follows that $W/r^2\lesssim s^{N-23/4}$ in this region, with exponent $1/4$ when $N=6$. For $r\gtrsim\delta$ one has $W/r^2\lesssim\lambda^{\beta/N}r^{\beta-2-\sigma}$, which gives the global bound since $r$ is capped. For the cubic term we find
\[
  \frac{a^3L^3}{U}=s^{6N-3-\beta}a^{-3+\sigma}\lesssim s^{3N-9/2-\nu}=s^{1/4}.\tag{2.10}\label{eq:2.10}
\]
The negative power selects the lower endpoint of $a$. Replacing $L$ by $s^{-2}$ before this computation
would select the upper endpoint and lose the gain.
\end{proof}

\step{Why the dependence on the modulus matters}
For comparison, if one first bounds $L$ by $Cs^{-2}$ and then uses $a\lesssim s^N$ in $a^{3+\sigma}s^{-6-\beta}$, the resulting
exponent is $(3+\sigma)N-6-\beta=-11/8$. This calculation explains why the individual upper bounds
on $a$ and $L$ cannot be combined in that way. In \eqref{eq:2.10} a small value of $a$ has already been taken
into account in $L$.
\Needspace{9\baselineskip}
\section{The Kummer resolution and its moving frames}\label{sec:3}
We describe how the phase of $\zeta$ enters the identification of a resolved slice with the exterior. The
identification must be single-valued around the circle even when the phase has nonzero winding.
We then choose lifts of $\partial_z$ and $\partial_t$ with which to differentiate the family on the resulting fixed
manifold.
\Needspace{8\baselineskip}
\subsection{The slice metric}\label{sec:3.1}
Identify $\R^4$ with the quaternions. Let $J_i$ be left multiplication by the imaginary units, $V_i=J_ix$
and $\alpha_i=\rho^{-2}\langle J_ix,\dd x\rangle$. For cyclic indices $[V_i,V_j]=-2V_k$. Each flow has period $\pi$ on the quotient
by $\pm1$. For $\zeta=me^{\ii\theta}$ write
\[
  R=(\rho^4+m^2)^{1/4},\quad u=m^2/R^4,\quad l=\sqrt{1-u}=\rho^2/R^2,\quad V_0=m^2/R^2,\quad\chi=\frac{R^2-m}{R^2+m}.
\]
The Eguchi--Hanson metric $g_m$ has orthonormal coframe
\[
  e^0=(\rho/R)\dd\rho,\quad e^1=(\rho^2/R)\alpha_1,\quad e^2=R\alpha_2,\quad e^3=R\alpha_3.\tag{3.1}\label{eq:3.1}
\]

\Needspace{4\baselineskip}
\begin{lemma}[Extension at the bolt and scaling on the end]\label{res:bolt}
\resultmark{Lemma}{Extension at the bolt and scaling on the end}
For $m>0$ the metric defined by \eqref{eq:3.1} and the field $Z_m=lV_2$ extend smoothly across the exceptional sphere. With $a_m=\sqrt m$, the dilation $\rho=a_m\rho'$ pulls $g_m$ back to $a_m^2g_1$. For $\rho\ge a_m$ and every $j\ge0$,
\[
 |\partial^j(g_m-g_{\mathrm{eucl}})|\le C_jm^2\rho^{-4-j}
\]
in Cartesian coordinates on the double cover.
\end{lemma}
\begin{proof}
Write $E$ for the complete resolution with $m=1$. In a Hopf trivialization set $v_0=\rho^2$ and
$\alpha_1=\frac{1}{2}\dd\varphi+\omega_0$. The normal part reads
\[
  \frac{\dd v^2_0+v^2_0(\dd\varphi+2\omega_0)^2}{4R^2}.
\]
It is smooth in $X=v_0\cos\varphi,Y=v_0\sin\varphi$ since $v^2_0\dd\varphi=X\dd Y-Y\dd X$. The horizontal pair rotates
by angle $\varphi$ up to sign, so $v_0\alpha_2$ is smooth, as is its dual $Z_m=lV_2$. The exceptional sphere $v_0=0$
is called the bolt.

More explicitly, in a local section of the Hopf bundle one can write the horizontal forms as a
rotation of a smooth pair $(\beta_2,\beta_3)$ on the base. Then $v_0\alpha_2$ is a linear combination of $X\beta_2,Y\beta_3$ up
to signs. Its metric dual is $v_0R^{-2}V_2$. Also
\[
  \dd v^2_0+v^2_0(\dd\varphi+2\omega_0)^2=\dd X^2+\dd Y^2+4(X\dd Y-Y\dd X)\omega_0+4(X^2+Y^2)\omega^2_0
\]
with symmetric multiplication. The remaining term $R^2(\alpha^2_2+\alpha^2_3)$ is independent of the angular
trivialization. Since $R^2=(X^2+Y^2+m^2)^{1/2}$, positivity and smooth dependence on $m>0$ hold
across the zero section.

For $a_m=\sqrt{m}$, dilation $\rho=a_m\rho'$ gives
\[
  R=a_m(1+(\rho')^4)^{1/4},\qquad(\mathrm{dil}_{a_m})^{\ast}g_m=a^2_mg_1.
\]
In the disk variables the dilation is multiplication by $a^2_m$. This distinction accounts for the different
coordinate scalings on the overlap. On the end $g_m-g_{\mathrm{eucl}}$ and its $j$th ordinary derivatives have
size at most $C_jm^2\rho^{-4-j}$ for $\rho\ge a_m$, as follows by expanding the functions $(1+m^2/\rho^4)^{\pm1/2}$ in a
Euclidean polar frame.
\end{proof}

Use matrix units indexed from zero and $S_{ij}=E_{ij}+E_{ji}$. Write
\[
  A_1=\operatorname{diag}(-1,-1,1,1),\quad A_2=S_{02}-S_{13},\quad A_3=\operatorname{diag}(-1,1,1,-1),\quad A_4=-S_{02}-S_{13}.
\]
In \eqref{eq:3.1} the three decaying modes are
\[
  O_1=uA_1,\qquad O_2=uA_2,\qquad O_3=u(S_{03}+S_{12}).\tag{3.2}\label{eq:3.2}
\]
These agree with the kernel basis of \cite[Prop. 2.1]{r2} up to frame conventions, with $\varepsilon_{\mathrm{EH}}=\sqrt{m}$.
They are trace-free and divergence-free. We use the real-linear map $\OO_{\zeta}(f)=O_1\Re f+O_2\Im f$. In
particular $A_3$ is distinct from the third kernel direction.
\Needspace{8\baselineskip}
\subsection{The circle of resolutions}\label{sec:3.2}

\Needspace{4\baselineskip}
\begin{proposition}[Topology and symmetry]\label{res:topology-and-symmetry}
\resultmark{Proposition}{Topology and symmetry}
Resolve the sixteen inversion points of $\T^4=(\R/2\pi\mathbb{Z})^4$
modulo inversion in disjoint tubes over $S^1$. Glue inner angles to exterior ones by $\exp(-\theta_0J_2/2)$,
$\theta_0=\arg \zeta_0$. The result is diffeomorphic to $\mathrm{K3}\times S^1$. A finite group identifies the tubes and its
stabilizer fixes precisely $\operatorname{span}\{ O_1,O_2\}$ in the decaying kernel.
\end{proposition}
\begin{proof}
\textit{The filling map.}\enspace
The untwisted, consistently oriented Kummer resolution is a K3 surface \cite[Sec. 2]{r6}. From
this filling to the twisted one use
\[
  x\longmapsto\exp(\frac{\theta_0}{2}(\cos\gamma(\rho)J_1+\sin\gamma(\rho)J_2))x,
\]
where $\gamma=0$ near the bolt and $\pi/2$ near the boundary. The generator inside the parentheses
squares to $-I$. A change of lift by $2\pi$ changes the matrix by a sign. The map descends, has the
opposite-angle inverse since it preserves radii, cancels the exterior rotation and acts at the inner
end by multiplication by $e^{\ii\theta_0}$ on the disk. This also works smoothly in time. Alternatively trivialize
time by the relative phase $\int^t_{t_1}\Im(\zeta_{0,t}/\zeta_0)\dd t$, using half the angle about $J_2$ near the boundary and
zero near the bolt.
\step{The stabilizer of a tube}
Half-period translations act transitively on the centers. The lattice permutation $J_2 = \exp(\pi J_2/2)$ commutes with the transition and reverses the Hopf circle parameter, extending
on the disks by conjugation up to a smooth unit factor. Its coframe signs are $(+,-,+,-)$. These
fix $O_1,O_2$ and reverse $O_3$. The translations form a normal subgroup acting freely on the set of
centers, so the origin stabilizer on the quotient is generated by $J_2$. Apply \cite[Prop. 5.1(i)]{r2} and
dilation. To check compatibility at every center, label the centers by the group $(\mathbb{Z}/2)^4$ via the
coordinates $0,\pi$. Translation by a half-period commutes with inversion on the torus and is the
identity in the translated local coordinates. Conjugation by $J_2$ permutes the translations. Any
product of generators can be written as one translation followed by a power of $J_2$. If it fixes
the origin the translation is trivial, and $J^2_2=-I$ acts trivially on the quotient. This proves
that the displayed two invariant directions exhaust the allowed fiber kernel at all sixteen centers.
Transporting an invariant source by the translations therefore gives identical coefficients in the
translated frames.
\step{Independence of the phase lift}
There is no global branch requirement in the filling map. Indeed if $J_{\gamma}=\cos\gamma J_1+\sin\gamma J_2$, then
$J^2_{\gamma}=-I$ and
\[
  \exp((\theta_0+2\pi)J_{\gamma}/2)=-\exp(\theta_0J_{\gamma}/2).
\]
The sign is invisible on the link. Near the bolt the full disk angle changes by $\theta_0$, so the transition
on a disk coordinate is single valued even for a phase of nonzero winding. The relative phase used
for a time trivialization has a fixed initial lift and is periodic in $z$.
\end{proof}

Let $\zeta=\zeta_0+v$, $d_1=\log(1+v/\zeta_0)$ on the branch near zero justified in Section~\ref{sec:6}. Identify the
reference filling with the actual filling by rotating inner angles about $V_2$ through
\[
  (\rho,\Omega)\longmapsto(\rho,\exp(\Phi J_2)\Omega),\qquad\Phi=\frac{1}{2}\eta(\rho/a)\Im d_1,\tag{3.3}\label{eq:3.3}
\]
where $\eta$ vanishes through 1 and equals 1 from 2 on. This map is the identity near the bolt and in
exterior coordinates for $\rho\ge2a$. Only explicit profiles are pulled back by it.
\Needspace{8\baselineskip}
\subsection{Horizontal and time lifts}\label{sec:3.3}
In actual inner angles set
\[
  p+\ii w=\zeta_z/\zeta,\quad q+\ii\omega=\zeta_t/\zeta,\qquad D_z=\partial_z+\frac{1}{2}wZ_m,\quad D_t=\partial_t+\frac{1}{2}\omega Z_m.
\]
We work first on the uncut part of a tube.

\Needspace{4\baselineskip}
\begin{lemma}[The commutator and the pullback of the lifts]\label{res:lifts}
\resultmark{Lemma}{The commutator and the pullback of the lifts}
For a smooth nonvanishing parameter the uncut lifts satisfy
\[
  [D_t,D_z]=-\frac{1}{2}u(qw-p\omega)Z_m.\tag{3.4}\label{eq:3.4}
\]
After the exterior cutoff and the angular change \eqref{eq:3.3}, the reference velocities are given by \eqref{eq:3.5}. In particular the uncut commutator contains no mixed second derivative of the phase.
\end{lemma}
\begin{proof}
Since $\partial_z\log R=up/2$, we have $\partial_z u=2pu(1-u)$ and $\partial_z l=-upl$. In time, $\partial_t l=-uql$. Moreover $w_t=\omega_z$ on each phase chart. These identities give \eqref{eq:3.4} by the bracket calculation below.
In exterior angles the velocities contain $l-1$ in place of $l$. Multiply both by $\xi(\rho/B)$, with $\xi=1$
through 1 and zero from 2 on. On the reference inner punctured chart the pulled-back velocities
are
\[
  A=(\lambda_1\theta_z-\Phi_z)V_2,\qquad C=(\lambda_1\theta_t-\Phi_t)V_2,\qquad\lambda_1=\frac{1}{2}(1+\xi(\rho/B)(l-1)).\tag{3.5}\label{eq:3.5}
\]
Indeed $V_2\Phi=0$ and differentiation of the angular change adds $\Phi_z,\Phi_t$ to pushforwards. In exterior
charts beyond $2a$ use $\Phi=0$ and omit the leading 1 in $\lambda_1$. At the bolt use $Z_m$ directly.

To verify the sign in \eqref{eq:3.5}, use actual and reference inner angular variables $\Omega_{\mathrm{act}}=\exp(\Phi J_2)\Omega_{\mathrm{ref}}$.
The pushforward of the reference $\partial_z$ adds $\Phi_zV_2$, and the pushforward of $V_2$ is itself. The actual
exterior variable is $\exp(-\theta J_2/2)\Omega_{\mathrm{act}}$. For $\eta=1$ the two rotations combine to $\exp(-\theta_0J_2/2)$,
independently of $d_1$. Thus on this exterior chart differentiating the angular identification subtracts
$\theta_zV_2/2$ from the uncut lift. This gives $(l-1)wV_2/2$ and likewise $(l-1)\omega V_2/2$. In the core, using
$[V_2,lV_2]=0$ and the equality of the mixed derivatives of the local phase gives
\[
  [D_t,D_z]=\frac{1}{2}((w_t-\omega_z)l+wl_t-\omega l_z)V_2=-\frac{1}{2}u(qw-p\omega)Z_m.
\]
\end{proof}

For the projection $\pi$ onto $(z,t)$ fix $\mathcal{V}=\ker\dd\pi\oplus\R$ and $I_e(X,c)=X+cD_z(e)$, where $e=\zeta_t-\zeta_{zz}$.
A section $h$ of $\mathrm{Sym}^2\mathcal{V}^{\ast}$ represents $(I^{-1}_e )^{\ast}h$. Its argument in the reference family remains fixed as $e$
changes. In these lifted components $G_0=g_m+\dd z^2$ in the core, with indices $0,\ldots ,3,5$.
\Needspace{9\baselineskip}
\section{The quadratic correction}\label{sec:4}
A family of Ricci-flat slices need not have small Ricci curvature in the total space. In the present
family the first obstruction is quadratic in the logarithmic derivatives of the scale and phase. We
compute this term and remove it by solving a radial equation on each slice.
\Needspace{8\baselineskip}
\subsection{Slice curvature and radial operators}\label{sec:4.1}

\Needspace{4\baselineskip}
\begin{lemma}[Curvature and the maximum on each slice]\label{res:slice-curvature}
\resultmark{Lemma}{Curvature and the maximum on each slice}
The slice metric $g_m$ of \eqref{eq:3.1} satisfies
\[
  \Ric(g_m)=0,\qquad|\Rm(g_m)|^2=4(64+16+16)u^2/R^4=384u^2/R^4.\tag{4.1}\label{eq:4.1}
\]
The maximum of $|\Rm|$ equals $\Lambda/m$ and is attained precisely at the bolt.
\end{lemma}
\begin{proof}
Let $e_i$ be dual to \eqref{eq:3.1}, $J_{ij}=E_{ij}-E_{ji}$, $f=(1+u)/(Rl)$ and $g=l/R$ in this calculation. We have
$e_0=l\partial_R$ and
\[
  [e_0,e_i]=-f_ie_i,\quad(f_1,f_2,f_3)=(f,g,g),\quad[e_1,e_2]=-\frac{2e_3}{Rl},\quad[e_2,e_3]=-2ge_1,\quad[e_3,e_1]=-\frac{2e_2}{Rl}.
\]
The first bracket follows by differentiating the angular lengths $Rl,R,R$ along $l\partial_R$. For example
\[
  l\partial_R\log(Rl)=l/R+2u/(Rl)=(1+u)/(Rl).
\]
The coefficients of $[e_1,e_2]$ and $[e_2,e_3]$ are the ratios $-2R/(Rl\cdot R)$ and $-2Rl/R^2$. This gives the
two distinct structure constants, with the third obtained by cycling.

The Koszul identity $2(C_i)_{kj}=c^k_{ij}-c^i_{jk}+c^j_{ki}$ for these bracket coefficients gives $C_0=0$,
$C_i=f_iT_i$, where
\[
  T_1=J_{10}-J_{32},\qquad T_2=J_{20}-J_{13},\qquad T_3=J_{30}-J_{21}.
\]
With $\RR_{ij}=e_iC_j-e_jC_i+[C_i,C_j]-c^d_{ij}C_d$ the radial pairs are $(lf'_i+f^2_i)T_i$. Using $u'=-4u/R$ and
$l'=2u/(Rl)$ gives
\[
  (\RR_{01},\RR_{02},\RR_{03})=\frac{u}{R^2}(-4T_1,2T_2,2T_3),\quad(\RR_{23},\RR_{31},\RR_{12})=-(\RR_{01},\RR_{02},\RR_{03}).
\]
For instance $[T_2,T_3]=-2T_1$ gives $\RR_{23}=2g(f-g)T_1$. Contract by $(\Rm\ast H)_{ij}=\sum_{b,d}(\RR_{ib})_{jd}H_{bd}$.
For $I$ the diagonal cancels by $-4+2+2=0$, and off-diagonal entries vanish. Since $|T_i|^2=4$,
complementary and reversed pairs give \eqref{eq:4.1}.
Here the radial coefficients can also be evaluated without differentiating the connection matrix.
Directly,
\begin{gather*}
  R^2(lg'+g^2)=2u-l^2+l^2=2u,\\
  R^2(lf'+f^2)=-4u-(1+u)-2u(1+u)/(1-u)+(1+u)^2/(1-u)\\
  =-4u.
\end{gather*}
For the angular pairs $\RR_{31}=2g(1/(Rl)-f)T_2$ and $\RR_{12}=2g(1/(Rl)-f)T_3$, both with coefficient
$-2u/R^2$. The squared norms of the three radial matrices are $64,16,16$ in units $u^2/R^4$. Each
appears once again as an angular pair and twice in the ordered sum. In particular the maximum
on $g_m$ equals $\Lambda/m$ at $R=\sqrt{m}$, since $u/R^2=m^2/R^6$ decreases strictly in $R$.
\end{proof}

\Needspace{4\baselineskip}
\begin{lemma}[Radial Lichnerowicz operators]\label{res:radial}
\resultmark{Lemma}{Radial Lichnerowicz operators}
For radial $F$ the expression $\Delta_L(FA)$ preserves each of the matrix directions in the table below. Its scalar coefficient is $\Delta F+R^{-2}c_A F$, where $c_A$ is the last column. In particular the three tensors in \eqref{eq:3.2} are in the kernel, with zero trace and divergence.
\end{lemma}
\begin{proof}
For a constant symmetric matrix $A$ in this coframe, $\nabla_iA=[C_i,A]$. As $\nabla_{e_i}e_i$ is radial for $i>0$
and $C_0=0$,
\[
  \Delta F=R^{-3}(R^3(1-u)F')',\quad\Delta_L(FA)=(\Delta F)A+F(\sum_i[C_i,[C_i,A]]+2\Rm\ast A).
\]
Matrix multiplication gives the following coefficients along $A$ after multiplying each term by $R^2$.
All other components are zero.
\begin{center}
\begin{tabular}{@{}lccc@{}}
\toprule
$A$ & Double commutator & Curvature & Sum \\
\midrule
$A_1,A_2,S_{03}+S_{12}$ & $-8(1-u)$ & $16u$ & $-8(1-3u)$ \\
$A_3,A_4$ & $-8(1+u^2)/(1-u)$ & $-8u$ & $-8(1+u)/(1-u)$ \\
\bottomrule
\end{tabular}
\end{center}
For example $T_1$ commutes with $A_1$ while $T_2,T_3$ anticommute with it. Each anticommuting factor
contributes $-4f^2_iA_1$ because $T^2_i=-I$.

For the second row of the table, one of $T_2,T_3$ commutes with the indicated matrix and $T_1$ and
the other anticommute. The resulting double commutator is
\[
  -4(f^2+g^2)A=-\frac{8(1+u^2)}{R^2(1-u)}A.
\]
For a diagonal matrix $\operatorname{diag}(d_0,d_1,d_2,d_3)$ the $00$ entry of the curvature contraction is $(4d_1- 2d_2-2d_3)u/R^2$. Substitution of $A_1$ and $A_3$ gives respectively $-8u/R^2$ and $4u/R^2$ in that entry.
For $A=xS_{02}+yS_{13}$ the $02,13$ entries of $R^2\Rm\ast A$ are $u(2x-6y,2y-6x)$. This gives the
two eigenvalues $8u,-4u$ before multiplication by two. Rotation of the horizontal pair gives the
remaining kernel coefficient. Finally, in the radial Laplacian
\[
  \Delta u=8R^{-2}u(1-3u).
\]
The first row now verifies $\Delta_LO_i=0$. The divergence formula below gives $\operatorname{div}O_i=0$ by $lu'=-4gu$
and the trace is zero directly.
\end{proof}

\Needspace{8\baselineskip}
\subsection{The axial variation}\label{sec:4.2}
Write $\DD=\LL_{D_z}$ on vertical tensors and $B_z=g^{-1}_m\DD g_m$. 

\Needspace{4\baselineskip}
\begin{proposition}[Spatial Ricci tensor of the uncorrected family]\label{res:axial}
\resultmark{Proposition}{Spatial Ricci tensor of the uncorrected family}
On an uncut tube, $B_z=u(pA_1+wA_2)$ and
\begin{gather*}
 \DD B_z=\OO_\zeta(\zeta_{zz}/\zeta)+\mathcal{U}(p,w),\tag{4.2}\label{eq:4.2}\\
 \mathcal{U}(p,w)=u(1-2u)(p^2A_1+pwA_2)+u(1-u)(w^2A_3+pwA_4).
\end{gather*}
Lowering the vertical index, we obtain
\[
  2\Ric(G_0)=-\OO_{\zeta}(\zeta_{zz}/\zeta)-\QQ(p,w),\qquad\QQ(p,w)=\mathcal{U}(p,w)+2u^2(p^2+w^2)\dd z^2.\tag{4.3}\label{eq:4.3}
\]
The first summand in $2\Ric(G_0)$ is trace-free. The second is quadratic in first derivatives along the circle.
\end{proposition}
\begin{proof}
\textit{Differentiation in the moving coframe.}\enspace The coframe derivative $\DD e^i=M_{ij}e^j$ follows
from $\LL_{V_2}\alpha_1=2\alpha_3$, $\LL_{V_2}\alpha_3=-2\alpha_1$ and the term $\dd l$ in $\LL_{lV_2}\alpha_2$. It is
\[
  M=\frac{1}{2}puA_1+w(uE_{20}+(1-u)E_{13}-E_{31}).
\]
For example $\DD e^2=(pu/2)e^2+(wR/2)\dd l$, with $\dd l=2ue^0/R$ on a slice. This gives the $20$ entry.
In $\DD e^1$ the angular contribution is $wRl^2\alpha_3=w(1-u)e^3$, and in $\DD e^3$ it is $-wRl\alpha_1=-we^1$. Since
$A^2_1=A^2_2=I$ and $A_1A_2+A_2A_1=0$, squaring the symmetric part gives a multiple of the identity.
In particular the trace of its square is four times this multiple.

Thus $B_z=M+M^{\top}=u(pA_1+wA_2)$, $B^2_z=u^2(p^2+w^2)I$ and $B_t=u(qA_1+\omega A_2)$. Differentiating
an endomorphism in this moving coframe contributes $[B_z,M]$. Thus
\[
  \DD B_z=u(p_zA_1+w_zA_2)+2p(1-u)B_z+[B_z,M].
\]
To obtain \eqref{eq:4.2}, subtract $\OO_\zeta(\zeta_{zz}/\zeta)$ using
$\zeta_{zz}/\zeta=p_z+\ii w_z+(p+\ii w)^2$.
We lower the first index when necessary. Smoothness of $(1-u)A_3,(1-u)A_4$ at the bolt follows
by varying $w^2,pw$ in \eqref{eq:4.2} and using smoothness of the other terms and $u>0$ there.
\step{The quadratic coefficients}
For an explicit check of the commutator in \eqref{eq:4.2}, put $D=pA_1+wA_2$. Subtract the $p_z,w_z$
terms and divide by $u$. The three coefficient identities needed are
\begin{gather*}
  {}[p^2]\{2p(1-u)D+[D,M]\}=2(1-u)A_1,\\
  {}[pw]\{2p(1-u)D+[D,M]\}=(3-2u)A_2+(1-u)A_4,\\
  {}[w^2]\{2p(1-u)D+[D,M]\}=-A_1+(1-u)A_3.
\end{gather*}
Here $[pw]$ denotes coefficient extraction. Subtracting $(p^2-w^2)A_1+2pwA_2$ gives $\mathcal{U}/u$. This also
explains why the fourth matrix in the correction occurs together with the second in the mixed
monomial.
\step{Contraction in the axial direction}
Transport coordinates locally by $D_z$. Then $K^0=g_mB_z/2$ is trace-free and divergence-free.
The derivative of $g_m$ in $-\DD K^0$ cancels $2K^0g^{-1}_mK^0$, leaving $-g_m\DD B_z/2$. The mixed block vanishes
by Codazzi, and $\Ric_{55}=-\tr(B^2_z)/4$. This gives \eqref{eq:4.3}.

In fact in coordinates transported by $D_z$ one has
\[
  \DD K^0=\frac{1}{2}g_m(B^2_z+\DD B_z),\qquad2K^0g^{-1}_mK^0=\frac{1}{2}g_mB^2_z.
\]
The trace of $K^0$ is identically zero along the family. The trace and divergence identities use
only slice derivatives because $p,w$ are constant on each slice. Hence in the $55$ component only
$-|K^0|^2=-u^2(p^2+w^2)$ remains. The more general contraction with nonconstant lapse is derived
in Section~\ref{sec:9.3}.
\end{proof}

\Needspace{4\baselineskip}
\begin{lemma}[Slice correction]\label{res:slice-correction}
\resultmark{Lemma}{Slice correction}
For $P_1,P_2$ constant along a slice, put
\begin{gather*}
  H_2(P_1,P_2)=\frac{V_0}{8}[P^2_1A_1+P_1P_2A_2+\chi(P^2_2A_3+P_1P_2A_4)]\\
  +\frac{V_0}{4}(P^2_1+P^2_2)\dd z^2.\tag{4.4}\label{eq:4.4}
\end{gather*}
Using only transverse derivatives in the product with a line, $\BB H_2=0$ and $-\Delta_LH_2=\QQ(P_1,P_2)$.
\end{lemma}
\begin{proof}
\textit{The Bianchi identity.}\enspace
Smoothness uses $\chi=(1-u)/(1+m/R^2)^2$. The divergence of $FA$ is $(lF')A_{0j}+F\sum_i[C_i,A]_{ij}$.
For $A_1,\ldots ,A_4$ the latter row sums are
\[
  -4ge^0,\quad4ge^2,\quad-2(f+g)e^0,\quad-2(f+g)e^2.
\]
Since $V'_0=-2V_0/R$ and $\chi'=4mR/(R^2+m)^2$, one gets
\[
  -lV'_0-4gV_0=lV'_0,\qquad-l(V_0\chi)'-2(f+g)V_0\chi=lV'_0.
\]
The mixed $P_1P_2$ coefficient has divergence $-lV'_0+lV'_0=0$. Thus the vertical divergence equals
half the differential of the axial trace and the vertical trace is zero. For the Laplacian, $R^3(1- u)V'_0=-2m^2(1-u)$ gives $-\Delta V_0=8u^2$. To check the last radial identity put $x=m/R^2$, so
$\Delta F(x)=4R^{-2}x^2((1-x^2)F_{xx}-2xF_x)$. For $F=V_0\chi=mx(1-x)/(1+x)$, $F_x=m(-1+2/(1+x)^2)$,
$F_{xx}=-4m/(1+x)^3$. Substitution gives
\[
  (-\Delta+\frac{8(1-3u)}{R^2})\frac{V_0}{8}=u(1-2u),\quad(-\Delta+\frac{8(1+u)}{R^2(1-u)})\frac{V_0\chi}{8}=u(1-u).
\]
\step{Divergence of the separate summands}
The matrix table and the factor $1/4$ in the axial component now give the result. One can check
the divergence without leaving a radial cancellation implicit. With $F_1=V_0$ and $F_2=V_0\chi$, the
four contributions to the vertical divergence before the factor $1/8$ are
\begin{center}
\begin{tabular}{@{}lc@{}}
\toprule
Tensor & Divergence \\
\midrule
$F_1A_1$ & $lV'_0e^0$ \\
$F_1A_2$ & $-lV'_0e^2$ \\
$F_2A_3$ & $lV'_0e^0$ \\
$F_2A_4$ & $lV'_0e^2.$ \\
\bottomrule
\end{tabular}
\end{center}
For the last two entries use $f+g=2/(Rl)$ and $R\chi'=4x/(1+x)^2$. Dividing their common scalar
coefficient by $lV_0/R$ gives $2\chi-R\chi'-4\chi/(1-u)=-2$. Consequently
\[
  \operatorname{div}H_{\mathrm{vert}}=\frac{1}{8}(P^2_1+P^2_2)\dd V_0=\frac{1}{2}\dd(H_2)_{55},\qquad\tr H_2=(H_2)_{55}.
\]
The horizontal component of the product divergence vanishes since the input constants do not vary
along the auxiliary line. The axial Laplacian is scalar, so its contribution to $-\Delta_LH_2$ is exactly
$2u^2(P^2_1+P^2_2)\dd z^2$. This verifies the trace and the sign of the final component separately.
\end{proof}

\Needspace{8\baselineskip}
\subsection{The corrected background metric}\label{sec:4.3}

\Needspace{4\baselineskip}
\begin{lemma}[The degree-two part of the evolution equation]\label{res:order-two}
\resultmark{Lemma}{The degree-two part of the evolution equation}
Use the uncut, unsmoothed background $G_0+H_2(p,w)$. Assign degree one to each axial derivative, two to each time derivative and zero to slice derivatives. The degree-two part of $\LL_{D_t}(G_0+H_2)+2\Ric(G_0+H_2)$ is
\[
  K_{\zeta}e=\OO_{\zeta}(e/\zeta),\qquad e=\zeta_t-\zeta_{zz}.\tag{4.5}\label{eq:4.5}
\]
\end{lemma}
\begin{proof}
For $G_0$ the vertical time term is $\OO_{\zeta}(\zeta_t/\zeta)$, the axial one is zero, and the mixed one is $-g_m([D_t,D_z],\cdot)$. In
the degree count below this mixed contribution has degree three by \eqref{eq:3.4}.

The tensor $H_2(p,w)$ has degree two by \eqref{eq:4.4}. The part of $2D\Ric[H_2]$ of this
degree is the slice product linearization, since every axial derivative or extra factor of $B_z$ raises the
degree. Lemma~\ref{res:slice-correction} identifies this linearization with $+\QQ(p,w)$. It cancels the last term of \eqref{eq:4.3}.
The mixed part of the time derivative of the uncorrected product is
\[
  (\LL_{D_t}G_0)(D_z,X)=-G_0([D_t,D_z],X)-G_0(D_z,[D_t,X])=-g_m([D_t,D_z],X)
\]
for vertical $X$. The second term vanishes because the bracket with $X$ is vertical. This proves \eqref{eq:4.5}
at the asserted degree. For the actual smoothed correction one must also estimate $\QQ(\widehat{p},\widehat{w})-\QQ(p,w)$.
\end{proof}

The bracket has order three. Section~\ref{sec:9} estimates this bracket, the higher terms and the smoothing
error separately. Use $H=H_2(\widehat{p},\widehat{w})$ from Section~\ref{sec:6}, retaining actual $\zeta$ for the slice and lifts. In
exterior lifted components interpolate $G_0+H$ to the flat product by multiplying the deviation by
$\xi(\rho/B)$. Use the truncated lifts of Section~\ref{sec:3} and pull back to obtain $G(e)$.
Section~\ref{sec:9.4} gives the exact residual identities.

To specify the interpolation unambiguously let $G_{\mathrm{flat}}$ be the Euclidean product in exterior lifted
components. In the annulus the interpolated tensor is
\[
  G_{\mathrm{flat}}+\xi(\rho/B)[(G_0+H)_{\mathrm{ext}}-G_{\mathrm{flat}}].
\]
Only the vertical arguments undergo the angular change in these components. The last line of $\mathcal{V}$
represents the already truncated lift. This defines a smooth match to the uncut background on
the inner boundary and the fixed flat metric on the outer boundary. The regularity in the base
variables is that of the coefficients established in Sections~\ref{sec:6} and \ref{sec:9}.
\Needspace{9\baselineskip}
\section{Weighted parabolic spaces and the gauge-fixed equation}\label{sec:5}
The metric perturbation $h$ is defined on the total space, whereas the source $e$ for the parameter
equation lives on the circle. We measure $h$ at the local radius $r$ and $e$ at the transverse scale $a$.
Comparing the two norms on the same cylinder will be necessary when we insert the projected
source in the tensor equation.
\Needspace{8\baselineskip}
\subsection{Charts, norms and comparison of scales}\label{sec:5.1}
Fix $I_{\varepsilon}=[-t_0,-\varepsilon]$. At a point of scale $r$ use a backward cylinder of radius $cr$ and duration $c^2r^2$
intersected with $I_{\varepsilon}$, for small fixed $c$. Freeze units at the center. Near $\rho\lesssim a$ dilate to smooth disk
charts on a fixed compact set of $E$. On the end use balls on the Euclidean double cover. Use
reference inner angles up to the overlap $\rho\asymp B$ and exterior angles thereafter. In the overlap the
rotation has bounded scaled derivatives since $rL\ll1$. Covariant metric components are pulled
back under dilation and divided by $r^2$. An original residual in unit frames gains $r^2$ in the scaled
equation.

For component functions the local norm $|f|_{m+\alpha;r}$ is the sum over all indicated derivatives of
\[
  \sum_{k\le m}r^k\|\partial^{[k]}f\|_{\infty}+r^{m+\alpha}[\partial^{[m]}f]_{\alpha;\mathrm{par}}+\mathbf{1}_{m\ge1}r^{m+\alpha}[\partial^{[m-1]}f]_{(1+\alpha)/2;t}.
\]
The last two terms use space plus square-root time distance and pure time distance, respectively.
The last term is omitted at $m=0$. All spatial variables enter the definition, including $z$. At a
bottom face use one-sided traces. A norm of a base function uses no vertical variables.

\Needspace{4\baselineskip}
\begin{lemma}[Local comparability of the center weights]\label{res:charts}
\resultmark{Lemma}{Local comparability of the center weights}
On a sufficiently small cylinder of radius $cr$ the weights $r,D,W$ are comparable to their central values with constants uniform on $I_\varepsilon$. On $r\lesssim B$ the same is true of $a$ and $L$.
\end{lemma}
\begin{proof}
For $r\lesssim B$ Lemma~\ref{res:scales} applies. If $B\ll r\ll\delta$, $s$ is still comparable, and
$a'\lesssim s^N\ll r$ nearby. If $r\gtrsim\delta$, then $\delta'\lesssim r$ and $B',a'\ll r$ uniformly. In both outer cases $\rho'\asymp r$,
so $r,D,W$ remain comparable even when $a'/a$ does not. Small fixed enlargements are allowed.
Covering by smaller cylinders controls close pairs on a common chart, while separated pairs use
suprema. No derivative of a center weight enters the norms.
\end{proof}

Restrict to the invariant tensors of Proposition~\ref{res:topology-and-symmetry} and one common complex source. Use
\[
  \| h\|_X=\sup W^{-1}|h|_{3+\alpha;r},\qquad\| F\|_Y=\sup r^2W^{-1}|F|_{1+\alpha;r},\qquad\|e\|_Z=\sup U^{-1}|e|_{1+\alpha;a}.\tag{5.1}\label{eq:5.1}
\]
Use the sum norm on $X\times Z$. Primes denote $\alpha'=\alpha/2$ with unchanged weights. On each fixed
truncated interval positive minima give Banach spaces by equivalence to ordinary parabolic norms.
\step{Normalization of the component estimates}
Let $\chi_r$ denote a fixed central chart with spatial units
$r$ and time units $r^2$. In a regular Euclidean part it has the form $\chi_r(\widehat{x},\widehat{t})=(x_c+r\widehat{x},t_c+r^2\widehat{t})$.
In the disk part use the smooth dilation of Lemma~\ref{res:bolt}. For a metric the coordinate
representation is $r^{-2}\chi^{\ast}_rg$, while for the equation it is $\chi^{\ast}_rF$. In these conventions
\[
  \partial_{\widehat{t}}(r^{-2}\chi^{\ast}_rg)=\chi^{\ast}_r(\partial_tg),\qquad\Ric(r^{-2}\chi^{\ast}_rg)=\chi^{\ast}_r\Ric(g)
\]
in a product coordinate chart with fixed spatial map. Time-dependent changes of spatial coordinates
require the time lift included in \eqref{eq:5.3}. In unit-frame components a spatial covector contributes
one power of $r$ to the pullback. Thus the residual gains two powers of $r$. This accounts for the
factor in $Y$ in \eqref{eq:5.1}.

For example the first-order norm in original units is equivalent to
\[
  \| f\|_{\infty}+r\|\nabla_xf\|_{\infty}+r^{1+\alpha}([\nabla_xf]_{\alpha;\mathrm{par}}+[f]_{(1+\alpha)/2;t}).
\]
At order $3+\alpha$, derivatives of parabolic order three include $\partial_x\partial_th$. The temporal seminorm at
order two is required both for $\partial_{xx}h$ and for $\partial_th$. It follows directly that the component jet through
parabolic order two, with entries $h,r\partial h,r^2\partial^2h,r^2\partial_th$, has order $1+\alpha$ norm at most $C|h|_{3+\alpha;r}$. In
this list $\partial$ without a time subscript denotes spatial derivatives only.
\step{Local analytic input}
For a uniformly parabolic operator in unit charts with bounded $C^{\gamma,\gamma/2}$
coefficients, $\gamma=\alpha$ or $1+\alpha$, we use the estimate
\[
  |u|_{2+\gamma;1,\mathrm{small}}\lesssim\| u\|_{\infty,\mathrm{large}}+|f|_{\gamma;1,\mathrm{large}}+\| u_{\mathrm{initial}}\|_{C^{2+\gamma}},
\]
for a solution with forcing $f$. Use the initial term only for a cylinder meeting the initial surface.
The spatially interior Cauchy estimate \cite[Thm. 2.2]{r5} with $p=\infty$ is uniform for shortened cylinders.
In the interior one may use nested time cutoffs and interpolation to absorb the lower-order norm
of the solution, or the interior estimate cited there. Upper faces are one-sided. In original units $f$
is multiplied by the square of the scale. The same reasoning works for $\alpha'$.

Here the symbol of the second-order part in each application is a positive definite scalar
quadratic form times the identity on components. On an enlarged chart the metric eigenvalues are
in a fixed compact subinterval of $(0,\infty)$, so the strong parabolicity constant for this symbol is
uniform. For $\gamma=1+\alpha$ we check the coefficients through order $1+\alpha$ as well. The initial estimate
is applied on a smaller spatial chart inside the larger one, with no lateral boundary data. In the
notation of \cite[Thm. 2.2]{r5} the fixed spatial separation and coefficient bounds enter the constant.
The elapsed time does not enter it. For an interior cylinder we use the interior version stated in the
remark following that theorem, on cylinders with a fixed gap between lower faces after rescaling.

For clarity, suppose the equation in original variables is $\partial_tu-a^{ij}\partial_{ij}u-b^i\partial_iu-cu=f$. Writing
$\widehat{u}=u\circ\chi_r$ gives
\[
  \partial_{\widehat{t}}\widehat{u}-\widehat{a}^{ij}\partial_{\widehat{i}\widehat{j}}\widehat{u}-r\widehat{b}^i\partial_{\widehat{i}}\widehat{u}-r^2\widehat{c}\widehat{u}=r^2\widehat{f}.
\]
Thus the small-cylinder estimate in original units has right side
\[
  C(\| u\|_{\infty}+r^2|f|_{\gamma;r}+|u(t_{-})|^{\mathrm{spatial}}_{2+\gamma;r})
\]
with the initial term used as above. This will be applied to a remainder after subtraction of an
affine function for the circle equation, and to the full tensor for the frozen solver.

\Needspace{4\baselineskip}
\begin{lemma}[Change of scale]\label{res:change-of-scale}
\resultmark{Lemma}{Change of scale}
For $K_0=\xi(\rho/B)K_{\zeta_0}$ extended by zero, and $a\le r\lesssim B$,
\[
  \frac{r^2}{W}|K_0e|_{1+\alpha;r}\lesssim(a/r)^{\gamma_{\ast}}\|e\|_Z,\qquad\gamma_{\ast}=1-\sigma-\alpha>0.\tag{5.2}\label{eq:5.2}
\]
\end{lemma}
\begin{proof}
On the $r$-chart all $a$-scales are comparable. Pairs at distance at most $c'a$ use a common
$a$-chart. For larger separations bound each endpoint by its supremum. The gradient seminorm
costs $(r/a)(r/a)^{\alpha}$ and the pure time seminorm costs $(r^2/a^2)^{(1+\alpha)/2}$. The profile divided by $\zeta_0$ has
scaled norm $O((a/r)^4/a^2)$ by the coframe and $rL\lesssim1$. The product is bounded after weighting by
\[
  \frac{r^2}{a^2}(\frac{a}{r})^4\frac{U}{W}(\frac{r}{a})^{1+\alpha}\lesssim(a/r)^{1-\sigma-\alpha}.
\]
On charts touching the cutoff use the same estimate on the enlarged annulus. In detail, for pairs
with $d_p\ge c'a$ the pure time quotient at fixed $z$ is at most $2\sup|e|/(c'a)^{1+\alpha}$, and the gradient
quotient is at most $2\sup|\partial_ze|/(c'a)^{\alpha}$. For the other pairs a backward chart centered at the later
time covers both points after a fixed enlargement. The first two bounds give exactly the same
powers as the bounds on short pairs. Consequently
\[
  |e|_{1+\alpha;r}\lesssim U(r/a)^{1+\alpha}\|e\|_Z.
\]
Since $U/W\asymp(r/a)^{\sigma}$, the net exponent of $r/a$ is $2-4+1+\alpha+\sigma$. In particular the tail of the
kernel projection acquires a positive decay power. This decay will be used even where the inner
metric solution has been cut off.
\end{proof}

\Needspace{8\baselineskip}
\subsection{The nonlinear equation and its linear approximation}\label{sec:5.2}
For $\GG=G(e)+h$, interpret all geometric expressions via $I_e$ and return them to lifted components.
Define
\begin{gather*}
  \WW^k=\GG^{ij}(\Gamma(\GG)^k_{ij}-\Gamma(G(e))^k_{ij}),\\
  \NN(e,h)=\LL_{D_t}\GG+2\Ric(\GG)-\LL_{\WW}\GG,\tag{5.3}\label{eq:5.3}\\
  \PP_eh=\LL_{D_t}h-\Delta_{L,G(e)}h,\quad\PP=\PP_0,\qquad\AAop(h,e)=\PP h+K_0e.
\end{gather*}

\Needspace{4\baselineskip}
\begin{lemma}[Linearization in the metric variable]\label{res:linear}
\resultmark{Lemma}{Linearization in the metric variable}
Fix $e$ and the lift $D_t(e)$. The first variation at $h=0$ is
\[
 D_h\NN(e,0)[h]=\LL_{D_t}h-\Delta_{L,G(e)}h=\PP_e h .
\]
In particular the gauge term cancels the Bianchi term.
\end{lemma}
\begin{proof}
To verify the cancellation in \eqref{eq:5.3}, let $G=G(e)$ be fixed and use its Levi-Civita connection.
Along the variation $G+\varepsilon h$, the derivative of the inverse metric in $\WW$ multiplies a zero
connection difference at $\varepsilon=0$. The term left over is
\[
  G^{ij}(\delta\Gamma)^k_{ij}=G^{kl}(\nabla^ih_{il}-\frac{1}{2}\nabla_l\tr_Gh).
\]
Since $\WW(e,0)=0$, we obtain $D_h\WW(e,0)[h]=(\BB_Gh)^\sharp$. The derivative of the Lie term equals $\LL_{(\BB_Gh)^{\sharp}}G$. It appears with a minus sign and cancels the
same term in the variation of twice Ricci from Section~\ref{sec:1.4}. Since the time lift for this variation is
fixed, its derivative on the tensor is $\LL_{D_t}h$. Hence the sign of the principal part of $\PP_e$ is that of
forward heat flow.
\end{proof}

We estimate the full remainder $\RR(h,e)=\NN(e,h)-\AAop(h,e)$. In the source variable $K_0e$ denotes the model contribution in \eqref{eq:4.5}.
The map $e\mapsto G(e)$ includes both the adjustable homogeneous heat correction and the angular
pullback. A derivative in this variable is not needed to define $\AAop$. In particular the tensor $K_0e$ used
in the approximate inverse comes from Lemma~\ref{res:order-two}, and the proof of smallness of
the other terms is postponed to Section~\ref{sec:9}.
\Needspace{9\baselineskip}
\section{Heat equations with prescribed terminal moments}\label{sec:6}
For heat integrals only, extend a source by zero after $-\varepsilon$. No estimate across this possible jump is
used. The terminal jets determine a finite-dimensional homogeneous correction to the initial data.
For either flat torus, write $K^{(d)}_s$ for the periodized Euclidean kernel in dimension $d$. The basic
estimates used below follow from
\[
  K^{(d)}_s (x)=(4\pi s)^{-d/2}\sum_{k\in\mathbb{Z}^d}\exp(-|x+2\pi k|^2/(4s)),\qquad s>0.
\]
After a derivative of parabolic order $j$, each summand is a polynomial in $(x+2\pi k)/\sqrt{s}$ times
$s^{-(d+j)/2}$ and its Gaussian. Absorb the polynomial in a Gaussian with a larger denominator and
sum the images. On $0<s\le t_0$ the bound is
\[
  C_js^{-(d+j)/2}\exp(-\operatorname{dist}(x,0)^2/(C_js)).
\]
Integrating the original kernel and the absolute value of its first derivative gives $1$ and at most
$Cs^{-1/2}$, respectively. A tensor on the flat cover is treated componentwise in its parallel frame.
\Needspace{8\baselineskip}
\subsection{The exterior equation}\label{sec:6.1}
\Needspace{5\baselineskip}
\begin{lemma}[Finite Fourier interpolation of terminal jets]\label{res:fourier}
\resultmark{Lemma}{Finite Fourier interpolation of terminal jets}
Let $J$ record all spatial derivatives through order $q$ at finitely many distinct points of a flat torus. There is a linear right inverse $\mathcal{I}$ of $J$ with range in a fixed finite Fourier space. If a finite isometry group permutes the points, $\mathcal{I}$ can be chosen equivariant. For $-t_0\le t\le0$, every fixed derivative of $e^{t\Delta}\mathcal{I} b$ is bounded by a constant times $|b|$.
\end{lemma}
\begin{proof}
List the evaluation functionals
$J_{a,I}:H\mapsto\partial^IH(X_a)$ on the spatial torus for $|I|\le q$. A compactly supported cutoff equal to
one near $X_a$ times $(X-X_a)^I/I!$ has the corresponding coordinate vector of jets. Its support
avoids the other vertices. Choose real Fourier approximants $p_{\ell}$ to these functions, all using a fixed
finite set of frequencies, and form the square matrix $M_{k\ell}=J_kp_{\ell}$. Approximation in $C^q$ allows
$\| M-\Id\|<1/2$. Then
\[
  \mathcal{I}(b)=\sum_{\ell} p_{\ell}(M^{-1}b)_{\ell},\qquad J\mathcal{I}(b)=b,\qquad\| M^{-1}\|\le2.
\]
Apply this to every tensor component. For the group action one may replace $\mathcal{I}$ by the average of
$g^{-1}\mathcal{I}g$ on jet arrays, because evaluation intertwines the finite group actions. The interpolation
remains a right inverse. No infinite-dimensional backward heat problem is solved.
Each mode in the resulting finite frequency set is multiplied by $e^{-|n|^2t}$. These multipliers and their fixed derivatives are bounded on the specified interval. Taking the finite union of the frequency orbits preserves this property.
\end{proof}

On $\T^4\times S^1$ use $\rho$ for capped distance to the nearest axis, $d=\delta+\rho$ and $A_0=\lambda^{\beta/N}$.

\Needspace{4\baselineskip}
\begin{proposition}[Exterior heat equation with terminal matching]\label{res:exterior-heat-equation-with-terminal-matching}
\resultmark{Proposition}{Exterior heat equation with terminal matching}
For $f$ vanishing near the axes on the given interval with $|f|_{1+\alpha;\rho}\le A_0d^{\beta}\rho^{-2-\sigma}$,
there is a linear choice
\[
  (\partial_t-\Delta)H=f,\qquad|H|_{3+\alpha;\rho}\lesssim A_0d^{\beta}\rho^{-\sigma}.
\]
The constant is independent of the width of the zero region. Equivariance can be imposed for
invariant data.
\end{proposition}
\begin{proof}
Use a smooth dyadic partition $d\asymp b=2^{-j}$ near the sixteen vertices $(x_i,0,0)$, based on
$(|x-x_i|^2+z^2-t)^{1/2}$, and a remaining large block. Let $H_b$ be the zero-initial heat potential of
each block summed over vertices.

If $f_b$ is the source in one dyadic block, the formula is
\[
  H_b(X,t)=\int^t_{-t_0}\int_{\T^5}K^{(5)}_{t-s'}(X-Y)f_b(Y,s')\dd Y\dd s'.
\]
The partition may be obtained from differences of nested cutoffs at successive radii. Choose the
outer vertex balls disjoint and take the remaining block as the complement. For $b$ small the
support in each vertex ball has transverse radius $O(b)$, axial length $O(b)$ and time length $O(b^2)$.
At fixed $\varepsilon$ only finitely many small blocks meet the original source. The estimates below sum
independently of their number. All Taylor polynomials are taken in a flat local chart at the vertex.
\step{A block near the observation scale}
Integrate out the circle variable by positivity and unit mass. In
the four remaining variables the time integral of the heat kernel up to $t_0$ is at most $C(1+|x-y|^{-2})$
near the diagonal, by the substitution $v=|x-y|^2/(4t)$ and the bounded image sum. For $r_0=\rho(x)$
small, the part $|y-x_i|\le2r_0$ after dividing by $A_0b^{\beta}$ costs
\[
  Cr^{-\sigma}_0 \int_{|\eta|\le2}\frac{\dd\eta}{|\eta|^{2+\sigma}|\eta-\vartheta|^2},\qquad|\vartheta|=1.
\]
Both singularities are integrable and distinct. The rest costs at most $C+C\int^1_{2r_0}v^{-1-\sigma}\dd v$. Thus
\[
  |H_b|\lesssim A_0b^{\beta}\rho^{-\sigma}\tag{6.1}\label{eq:6.1}
\]
also away from the axes.

Indeed, on the double cover in transverse dimension four one has, for $d_{\ast}>0$,
\[
  \int^{t_0}_0 (s')^{-2}e^{-d^2_{\ast}/(4s')}\dd s'=\frac{4}{d^2_{\ast}}\int^{\infty}_{d^2_{\ast}/(4t_0)}e^{-v}\dd v.
\]
For the integral near $|\eta|=0$ the other singularity is at distance at least $1/2$ on the half ball, and
the radial integrand is $O(v^{1-\sigma})$. Near $\vartheta$ it is $O(v)$. On the remaining compact set the integrand is
bounded. In the far annuli $|x-y|\ge|y-x_i|/2$ gives exactly the radial power $3-2-(2+\sigma)=-1-\sigma$.
This proves the uniformity in the width of the deleted tube.
\step{A distant block}
When $d<c_1b$ for small fixed $c_1$, source and evaluation point have spatial
separation $\gtrsim b$ or elapsed time $\gtrsim b^2$. The differentiated five-dimensional kernel costs $C_jb^{-5-j}$ by
Gaussian decay. The mass is bounded by $CA_0b^{\beta}b^3\int^{Cb}_0 v^{1-\sigma}\dd v$. Hence
\[
  |\partial^{[j]}H_b|\lesssim_jA_0b^{\mu-j},\qquad\mu=\beta-\sigma=(26N-39)/8.\tag{6.2}\label{eq:6.2}
\]
The potential is caloric near every vertex, with the same estimate for the large block at $b\asymp1$.

To see the derivative bound even at very small elapsed times, write $h=t-s'$. On the part
$h\gtrsim b^2$ use $h^{-(5+j)/2}\lesssim b^{-5-j}$. On the remaining part use the spatial separation and
\[
  h^{-(5+j)/2}e^{-cb^2/h}\le b^{-5-j}\sup_{v>0}v^{(5+j)/2}e^{-cv}.
\]
Differentiating the time integral creates no upper-end term at a point in this smaller vertex neighborhood,
since the corresponding source block vanishes there. Equivalently one may differentiate
under the integral away from its upper end and then let the time gap decrease, using this Gaussian
decay. The mass exponent is $\beta+3+2-\sigma$, which gives precisely $\mu-j$ after multiplication by the
kernel bound.
\step{Interpolation and summation}
Let $j_0=\lfloor\mu\rfloor$. The spatial jets through $j_0$ in \eqref{eq:6.2} are absolutely
summable. At the sixteen vertices use the right inverse in Lemma~\ref{res:fourier} on the summed spatial jets. Evolve
the interpolant with multipliers $e^{-|n|^2t}$ to get $H_{\ast}$. Every fixed norm is $O(A_0)$, allowing a fixed
backward amplification. Each time derivative of each caloric block equals a spatial Laplacian, so
all parabolic coefficients through $j_0$ agree as sums. Averaging with the covariant action on indices
preserves the matched invariant array.

Write $T_jH$ for the sum of $(X-X_a)^It^q\partial^I\partial^q_tH(X_a,0)/(I!q!)$ over $|I|+2q\le j$. For each caloric
block the coefficient uses $\partial^I\Delta^q$ of its spatial terminal value. Thus the sum of the parabolic
polynomials agrees with the polynomial of $H_{\ast}$ at all vertices. The resulting initial data for the full
potential are $-H_{\ast}(-t_0)$. This selection is linear in $f$.
\step{Remainders and local regularity}
Set $H=\sum_bH_b-H_{\ast}$. Subtract the individual Taylor polynomials of parabolic degree $j_0$ at the
nearest vertex. They cancel in the sum. For $b>C_1d$ use Taylor's formula along $(x_i+\ell(x-x_i),\ell z,\ell^2t)$
in $b,b^2$ units. Every term of order at least $j_0+1$ costs at most $CA_0b^{\mu}(d/b)^{j_0+1}$ by \eqref{eq:6.2}. For
$b\le C_1d$ sum the value bounds and the subtracted polynomials separately. The two geometric
sums are
\[
  d^{j_0+1} \sum_{b>C_1d}b^{\mu-j_0-1}\lesssim d^{\mu},\qquad\sum_{j\le j_0}d^j \sum_{b\le C_1d}b^{\mu-j}\lesssim d^{\mu}.
\]
Here $j_0<\mu<j_0+1$, and $d^{\mu}\le d^{\beta}\rho^{-\sigma}$. The near values cost $CA_0d^{\beta}\rho^{-\sigma}$, the interpolant remainder
$CA_0d^{j_0+1}$. Away from vertices sum the value bounds. Apply the local estimate at scale $\rho$ to the
full equation. On the bottom $d\gtrsim\sqrt{t_0}$ and the data are $-H_{\ast}(-t_0)$, so their scaled norms also
fit. For the last regularity step choose a cylinder of radius $c\rho$ away from the closest axis. All
transverse distances to that axis there are comparable to $\rho$. Since the change of $\delta$ is bounded by
$Cc\rho$, the sum $d$ stays comparable as well. The rescaled forcing costs $\rho^2A_0d^{\beta}\rho^{-2-\sigma}=A_0d^{\beta}\rho^{-\sigma}$.
The supremum term was established above and the bottom spatial norm is bounded by $CA_0$. This
gives the asserted parabolic norm, including on cylinders whose upper face is $-\varepsilon$. No differentiated
estimate has been applied across the jump in the extended source.
\end{proof}

\Needspace{8\baselineskip}
\subsection{Circle equation and enlargement}\label{sec:6.2}
In the rest of this section assume $\|e\|_Z\le1$.

\Needspace{4\baselineskip}
\begin{proposition}[Circle heat equation with terminal matching]\label{res:circle-heat-equation-with-terminal-matching}
\resultmark{Proposition}{Circle heat equation with terminal matching}
There is a linear solution of $v_t-v_{zz}=e$ satisfying
\begin{gather*}
  v_t-v_{zz}=e,\qquad|v|\lesssim V\delta^2,\qquad|v_z|\lesssim V\delta,\tag{6.3}\label{eq:6.3}\\
  |v_{zz}|_{1+\alpha;a}+|v_t|_{1+\alpha;a}\lesssim D_0=Vs^{-\kappa}.\tag{6.4}\label{eq:6.4}
\end{gather*}
\end{proposition}
\begin{proof}
The circle construction has a different summability threshold. From \eqref{eq:2.9}, $|e|\le U\lesssim V= \lambda^{\nu/N}\delta^{\nu}$. Let $v_b$ be the forward potential of the part where $\delta\asymp b$. For $j=0,1$ one obtains directly
\[
  |\partial^j_zv_b|\le C\lambda^{\nu/N}b^{\nu}\int^{Cb^2}_0 h^{-j/2}\dd h\le C_j\lambda^{\nu/N}b^{\nu+2-j}.
\]
If the interval of integration does not start at zero, moving it there can only increase the integral of
the decreasing majorant. For $\delta\ll b$, use the separated derivative kernel $Cb^{-1-j}$ and spatial-time
mass $C\lambda^{\nu/N}b^{\nu+3}$. This explains why the near estimates only use the first derivative, while the
same separated block has estimates for derivatives of all orders.

Match terminal spatial jets through $j_1=\lfloor\nu+2\rfloor=3N-3$ by Lemma~\ref{res:fourier}.
For derivative $j=0,1$ the far remainders cost
\[
  C\lambda^{\nu/N}\delta^{j_1+1-j}\sum_{b>C\delta}b^{\nu+2-j_1-1}\lesssim\lambda^{\nu/N}\delta^{\nu+2-j}.
\]
The near values and Taylor terms sum with positive exponents $\nu+2-l$ for $l\le j_1$. This proves
the two value bounds.

For clarity, the near polynomial terms for the derivative of order $j$ are bounded by
\[
  C\lambda^{\nu/N}\sum^{j_1}_{l=j}\delta^{l-j}\sum_{b\le C\delta}b^{\nu+2-l}\lesssim\lambda^{\nu/N}\delta^{\nu+2-j}.
\]
The smallest summation exponent is $\nu+2-j_1=1/4$. In the far sum the exponent is $-3/4$. Thus
neither sum is logarithmic. The circle interpolating polynomial can be chosen by the same spatial
jet matrix construction at the single vertex. Its derivatives at the initial time are $O_j(\lambda^{\nu/N})$ in any
fixed order.
\step{Passing from the base radius to the slice radius}

On a small $\delta$-cylinder all $a'$ are at least $cs^{N+1/2}$. Splitting pairs at that lower scale gives
$|e|_{\alpha;\delta}\lesssim V(1+(\delta/s^{N+1/2})^{\alpha})\lesssim D_0$. The order $2+\alpha$ estimate bounds $|v_{zz}|+|v_t|$ by $CD_0$. On an
enlarged $a$-cylinder subtract the affine spatial Taylor polynomial at one time. The value remainder
is at most $Ca^2D_0$ by integrating $v_t$ and using $v_{zz}$ at the base time. For initial cylinders take that
time on the bottom. Initial derivatives of the finite Fourier correction are $O(\lambda^{\nu/N})$, and $s\asymp\lambda^{1/N}$
there. Apply the order $3+\alpha$ estimate to the remainder and divide by $a^2$. The two different
applications of the local estimate can be written as
\begin{gather*}
  |v|_{2+\alpha;\delta}\lesssim V\delta^2+\delta^2D_0+\mathbf{1}_{\mathrm{initial}}C_{t_0}\lambda^{\nu/N}\lesssim D_0\delta^2,\\
  |v-\mathfrak{l}|_{3+\alpha;a}\lesssim a^2D_0+a^2U+\mathbf{1}_{\mathrm{initial}}|v(t_i)-\mathfrak{l}|^{\mathrm{spatial}}_{3+\alpha;a}\lesssim a^2D_0.
\end{gather*}
Here $t_i=-t_0$ and $\mathfrak{l}(z)=v(z_c,t_c)+v_z(z_c,t_c)(z-z_c)$, with $t_c$ chosen on the initial face for the
second estimate whenever it is met. For the first initial term $\delta$ is bounded below by a constant
depending on $t_0$ on every such enlarged cylinder. For the second, spatial Taylor's theorem at $t_i$
bounds the value error by $Ca^2\lambda^{\nu/N}$ and the derivative error by $Ca\lambda^{\nu/N}$. At orders two and three
the spatial scaling itself supplies the required powers. The polynomial has zero heat operator.
Derivatives of order two of $v-\mathfrak{l}$ therefore give exactly the derivatives sought in \eqref{eq:6.4}.
\end{proof}

\Needspace{4\baselineskip}
\begin{lemma}[Enlargement and time differences]\label{res:enlargement-and-time-differences}
\resultmark{Lemma}{Enlargement and time differences}
For $a\le r\le4B$ put $\|\cdot\|_{\ast}=|\cdot|_{1+\alpha;r}$ and
$T_r=s^{-\kappa}(r/a)^{1+\alpha}$. Then
\[
  \| v\|_{\ast}+\| v_z\|_{\ast}\lesssim V,\qquad\| v_{zz}\|_{\ast}+\| v_t\|_{\ast}\lesssim VT_r.\tag{6.5}\label{eq:6.5}
\]
The positive-order part of $\| v_z\|_{\ast}$ costs $CD_0r(r/a)^{\alpha}$.
\end{lemma}
\begin{proof}
Enlarge the last estimate in \eqref{eq:6.4} as in Lemma~\ref{res:change-of-scale}. For time separation $h>0$, replace $v_z$
at both times by the same spatial difference quotient of step $\sqrt{h}$. The two errors cost $CD_0\sqrt{h}$ by
$v_{zz}$ and the quotient difference has the same bound by $v_t$. At $h\le c^2a^2$ also use $CD_0h/a$ from $v_{zt}$.
Dividing these two bounds in their respective ranges by $h^{(1+\alpha)/2}$ gives $CD_0a^{-\alpha}$. Spatial gradients
use $v_{zz}$ and enlargement by $(r/a)^{\alpha}$. Since $(r/a)^{\alpha}\lesssim s^{-\kappa}$, the positive part is $O(Vs^{g_{\ast}-2\kappa})$. For $v$
use $v_z$ in space and $v_t$ in time. Explicitly, let $D_{\eta}v(z,t)=(v(z+\eta,t)-v(z,t))/\eta$. Taylor's formula
at either time gives $|D_{\eta}v-v_z|\le C|\eta|D_0$, and $|D_{\eta}v(z,t+h)-D_{\eta}v(z,t)|\le2ChD_0/|\eta|$. Choose
$\eta=\sqrt{h}$ on an enlarged cylinder. The normalized estimate on the two time ranges becomes
\[
  \frac{|v_z(z,t+h)-v_z(z,t)|}{h^{(1+\alpha)/2}}\le CD_0\begin{cases}h^{(1-\alpha)/2}/a,&h\le c^2a^2,\\ h^{-\alpha/2},&h>c^2a^2.\end{cases}
\]
The maximum is $O(D_0a^{-\alpha})$. Multiplication by $r^{1+\alpha}$ gives the positive-order bound stated in the
lemma. For the gradient seminorm, the same bound follows from $r^{1+\alpha}[v_{zz}]_{\alpha;\mathrm{par}}\lesssim r^{1+\alpha}D_0a^{-\alpha}$. For
$v$ itself the pure time difference is at most $CD_0h$, and its scaled contribution is $O(D_0r^2)$.
\end{proof}

\Needspace{8\baselineskip}
\subsection{Smoothing only the inputs to the correction}\label{sec:6.3}
Let $\psi$ be smooth, compactly supported in nonnegative elapsed times, even in space and of mass
one. Average $v(z',t')$ with the periodized kernel
\[
  B(z,t)^{-3}\psi(\frac{z-z'}{B(z,t)},\frac{t-t'}{B(z,t)^2})
\]
to define $\widetilde{v}$. Before $t_i=-t_0$ set $v(t_i-h)=3v(t_i+h)-2v(t_i+2h)$. The value matches since
$3-2=1$ and the time derivative since $-3+4=1$. Only a fixed initial portion is used for small $\lambda$.
Put $\widehat{p}+\ii\widehat{w}=\partial_z\log(\zeta_0+\widetilde{v})$ and $p_0+\ii w_0=\partial_z\log\zeta_0$.

\Needspace{4\baselineskip}
\begin{lemma}[Smoothing and logarithmic derivatives]\label{res:smoothing-and-logarithmic-derivatives}
\resultmark{Lemma}{Smoothing and logarithmic derivatives}
Writing $d_v=v-\widetilde{v}$ in the preceding range
of $r$, we have
\begin{gather*}
  \| d_v\|_{\ast}+B\|\partial_zd_v\|_{\ast}\lesssim VB^2s^{-2\kappa},\tag{6.6}\label{eq:6.6}\\
  \|(p,w)-(\widehat{p},\widehat{w})\|_{\ast}\lesssim\Theta s^{g_{\ast}-2\kappa},\tag{6.7}\label{eq:6.7}\\
  \| d_1\|_{\ast}+L^{-1}\|\partial_zd_1\|_{\ast}\lesssim\Theta,\quad\|(\partial^2_zd_1,\partial_td_1)\|_{\ast}\lesssim\Theta(L^2+T_r),\tag{6.8}\label{eq:6.8}\\
  \|\partial^{[j]}(\widehat{p}-p_0,\widehat{w}-w_0)\|_{\ast}\lesssim_j\Theta LB^{-j} (0\le j\le2).\tag{6.9}\label{eq:6.9}
\end{gather*}
\end{lemma}
\begin{proof}
Write $K_B$ for the kernel at a fixed center. In a lift of the small supporting arc, a change of
variables gives
\[
  \int K_B(z',t')\dd z'\dd t'=1,\qquad\int(z'-z)K_B(z',t')\dd z'\dd t'=0.
\]
The first identity uses the Jacobian $B^3$, and the second uses evenness. They remain exact for
a radius chosen separately at each center. When the supporting interval crosses the bottom,
the extension agrees with any spatial affine function independent of time. The spatial second
derivatives and the first time derivative on the reflected interval are bounded by the corresponding
linear combinations on a slightly longer initial interval. The latter lies in the original strip for all
sufficiently small $\lambda$, since $\sup B^2=o(t_0)$.

The kernel reproduces every spatial affine function even though $B$ varies. Hold the affine
polynomial at the center fixed while differentiating the kernel. Since $|\partial^{[j]}B|\lesssim_jB\delta^{-j}$, differentiated
kernels have $L^1$ cost $C_jB^{-j}$. The supporting set has affine remainder $O(D_0B^2)$ as above. Hence
\[
  |d_v|+B|\partial_zd_v|\lesssim D_0B^2,\qquad|\partial^{[j]}\widetilde{v}|\lesssim_jD_0B^{2-j} (j\ge2).
\]
For example a derivative hitting the factor $B^{-3}$ gives $-3B^{-3}(\partial_zB/B)$. A derivative hitting
$(z-z')/B$ gives $B^{-1}-(z-z')\partial_zB/B^2$. On the support both coefficients after removing $B^{-3}$ are
$O(B^{-1})$. A time derivative costs $O(B^{-2})$. Repeating the chain rule and using $B\ll\delta$ proves the
differentiated kernel bound at every fixed order. Fix a spatial affine function that agrees with $v,v_z$
at the observation point before differentiating. Since smoothing reproduces that fixed function at
nearby centers, all derivatives of order at least two can be estimated on the affine remainder. The
first derivative of the difference is estimated in the same way.

To obtain the positive-order part of $\|\partial_zd_v\|_{\ast}$ combine $CD_0r(r/a)^{\alpha}$ for $v_z$ and $CD_0B$ for the
smooth term. For $d_v$ the gradient and its $\alpha$ quotient are then bounded after multiplication by an
additional $r$. Its pure time part costs $CD_0r^2$. Since $r\le4B$, the bounds become $CVBs^{-2\kappa}$ and
$CVB^2s^{-2\kappa}$ for the two norms, respectively.

For $\partial_zd_v$ use Lemma~\ref{res:enlargement-and-time-differences} and the smooth bounds at scale $B$, and for $d_v$ use its gradient
and $|\partial_td_v|\lesssim D_0$. This proves \eqref{eq:6.6}. Both ratios $v/\zeta_0,\widetilde{v}/\zeta_0$ have norm $O(\Theta)$, since $rL\lesssim1$, so
denominators are comparable to $a^2$ and the small branch exists. With $f=v/\zeta_0$,
\[
  (d_1)_{zz}=\frac{f_{zz}}{1+f}-\frac{f^2_z}{(1+f)^2},\qquad(d_1)_t=\frac{f_t}{1+f}.
\]
Lemma~\ref{res:enlargement-and-time-differences} gives \eqref{eq:6.8}. The complex hatted difference is $(\widetilde{v}_z-(p_0+\ii w_0)\widetilde{v})/(\zeta_0+\widetilde{v})$. At scale
$B$ all fixed derivatives in scaled units of $\widetilde{v},\widetilde{v}_z$ cost $O(V)$ since $Bs^{-\kappa}\ll1$. Use $BL\ll1$ to get
\eqref{eq:6.9}. Finally the difference in \eqref{eq:6.7} equals $(\partial_zd_v-(\widehat{p}+\ii\widehat{w})d_v)/\zeta$ in complex notation. This costs
$C\Theta s^{-2\kappa}(B+LB^2)$. The second power of $B$ in the value error is needed here. In particular,
$|\zeta|/a^2$ and $|\zeta_0+\widetilde{v}|/a^2$ are bounded above and below by positive constants on all these cylinders.
Shrinking $\lambda$ once makes both perturbation quotients smaller than $1/2$ in absolute value. This fixes
a single-valued logarithm of the quotient even though $\arg \zeta_0$ can have winding. The unsmoothed $v$
continues to solve the original forced heat equation, as required in \eqref{eq:4.5}. Substituting the smoothed
function in that identity would introduce a new heat commutator.
\end{proof}

\Needspace{9\baselineskip}
\section{An interval-independent estimate on the frozen product}\label{sec:7}
After dilation by the transverse scale, a fixed interval of time can have arbitrarily large length.
The issue is therefore to bound the solution on $E\times\R$ independently of this length. We remove
the three kernel components on every slice and use an ancient solution argument to obtain the
estimate in Proposition~\ref{res:uniform-product-solver}.
\Needspace{8\baselineskip}
\subsection{Spaces and components used in the estimates}\label{sec:7.1}
For Sections~\ref{sec:7}--\ref{sec:10} the reference projection is $\pi$ and $\mathcal{V}=\ker\dd\pi\oplus\R$ as in Section~\ref{sec:3}. The notation
$G_0$ means the uncorrected product at the actual parameter in lifted components. The notation
$G(0)$ means the corrected and interpolated background at $e=0$. The two have different roles
in the calculation. In particular $\PP=\PP_0$ differentiates the equation at $G(0)$, whereas the trace
cancellation in Section~\ref{sec:11} will first be computed at $G_0$.

The identification $I_e(X,c)=X+cD_z(e)$ holds the reference point and vertical arguments
fixed. For any two lifted vectors the tensor represented by $h$ obeys
\[
  ((I^{-1}_e )^{\ast}h)(I_e(X,c),I_e(Y,d))=h((X,c),(Y,d)).
\]
The right side has no additional pullback of $h$ by \eqref{eq:3.3}. A variation of the source changes the
geometric interpretation of the arguments on the left. This is why derivatives of a composed
unknown do not enter the estimates of Section~\ref{sec:9}.
\begin{center}
\begin{tabular}{@{}llcl@{}}
\toprule
Space & Data & Length scale & Local norm with weight \\
\midrule
$X$ & Metric variation $h$ & $r$ & $W^{-1}|h|_{3+\alpha;r}$ \\
$Y$ & Geometric residual $F$ & $r$ & $r^2W^{-1}|F|_{1+\alpha;r}$ \\
$Z$ & Common circle source $e$ & $a$ & $U^{-1}|e|_{1+\alpha;a}$ \\
\bottomrule
\end{tabular}
\end{center}
Each global norm is the supremum of the corresponding last column. All cutoffs, length units and
weights are functions of the reference solution and the fixed parameters. In $X',Y',Z'$ only the
exponent in the local regularity norm changes. In particular $\kappa$ stays equal to $1/16$. The sums of
the two input norms are used in the fixed point argument.

On the unscaled product we use the following source and solution norms.
\[
  \| f\|_{\mathrm{src}}=\sup R^{2+\sigma}|f|_{1+\alpha;R},\qquad\| H\|_{\mathrm{sol}}=\sup R^{\sigma}|H|_{3+\alpha;R}.
\]
All derivatives in $|\cdot|_{k+\alpha;R}$ include the line coordinate. At $R$ bounded use finitely many smooth
charts for the disk region with their fixed enlargements. At $R$ large use Euclidean covering charts
of radius $cR$, with time scaled by $R^2$. The coframe formula implies bounds for every fixed number
of derivatives of the scaled metric and its inverse there. The fixed unit product in this section has
no dependence on $\lambda$ or on a choice of patch.
\Needspace{8\baselineskip}
\subsection{The projection and the finite-time problem}\label{sec:7.2}
On $E\times\R_y$, $R=(1+\rho^4)^{1/4}$. The product $\Delta_L$ splits into the vertical Lichnerowicz, mixed rough
one-form and axial scalar Laplacians, each plus $\partial^2_y$. At each $(y,t)$ define
\[
  m_i=\int_E|O_i|^2\dd\mu_E,\qquad c_i(f)=m^{-1}_i \int_E\langle f,O_i\rangle\dd\mu_E,\qquad\Pi f=\sum^3_{i=1}c_i(f)O_i.
\]

\Needspace{4\baselineskip}
\begin{lemma}[Bounded projection on the source space]\label{res:projector}
\resultmark{Lemma}{Bounded projection on the source space}
The Gram matrix of the modes is $\pi^2\Id$. For $\|f\|_{\mathrm{src}}\le1$ the operator $\Pi$ is a projection and satisfies
\[
  |c_i(f)|_{1+\alpha;1}\lesssim1,\qquad|\Pi f|_{1+\alpha;R}\lesssim R^{-3+\alpha}\lesssim R^{-2-\sigma}.\tag{7.1}\label{eq:7.1}
\]
\end{lemma}
\begin{proof}
Only the vertical block enters. The link has volume $\pi^2$ and $\rho^3\dd\rho=R^3\dd R$, hence $m_i = 4\pi^2\int^{\infty}_1 R^{-5}\dd R=\pi^2$. The tensors are pointwise orthogonal. For $|f|_{1+\alpha;R}\le R^{-2-\sigma}$ the projection
integrals and their unit-scale base differences have radial majorant $CR^{-3-\sigma}$. Since $|\nabla^jO_i|\lesssim_jR^{-4-j}$
on the end, enlargement gives \eqref{eq:7.1}.
The cost $R^{1+\alpha}$ is harmless precisely because $\sigma+\alpha<1$. More explicitly, with $f$ in the unit source
ball, only the vertical component of $f$ pairs with $O_i$. On $R\ge2$ the four-dimensional radial density
times its pointwise majorant is
\[
  CR^3R^{-2-\sigma}R^{-4}=CR^{-3-\sigma}.
\]
A $y$ derivative of $f$ has an extra $R^{-1}$, and its unit-scale gradient differences cost at most this
same majorant. For time differences of $f$ at fixed $y$ the factor $R^{-1-\alpha}$ is also harmless. Integration
therefore commutes with the first $y$ derivative and bounds the two required difference quotients.
Since $O_i$ has bounded scaled derivatives with decay $R^{-4}$, on an $R$-chart
\[
  |c_i(f)O_i|_{1+\alpha;R}\lesssim R^{1+\alpha}R^{-4}\| f\|_{\mathrm{src}}.
\]
For $R$ bounded use smoothness at the bolt. Together these show that the normalized projection is
bounded on this source space. The matrix of the three pairings is $\pi^2\Id$, giving $\Pi^2=\Pi$ pointwise
in the two base variables.
\end{proof}

\Needspace{4\baselineskip}
\begin{proposition}[Uniform product solver]\label{res:uniform-product-solver}
\resultmark{Proposition}{Uniform product solver}
On every bounded interval $[t_{-},t_{+}]$ each $f$ with $\|f\|_{\mathrm{src}}\le1$ has a linear
solution
\[
  (\partial_t-\Delta_L)H=(1-\Pi)f,\quad H(t_{-})=0,\quad\Pi H=0,\qquad|H|_{3+\alpha;R}\le CR^{-\sigma}.\tag{7.2}\label{eq:7.2}
\]
It is unique among bounded solutions with these initial data. The constant is independent of the
interval.
\end{proposition}
We prove existence, propagation of orthogonality and the uniform weighted bound separately.
The first step alone produces a constant depending on the length of the interval. It is the final
contradiction argument, after Lemmas~\ref{res:product-liouville-theorem} and~\ref{res:flat-limit}, that removes this dependence.

\Needspace{4\baselineskip}
\begin{lemma}[The initial value problem on a fixed interval]\label{res:preliminary}
\resultmark{Lemma}{The initial value problem on a fixed interval}
For each bounded $I=[t_-,t_+]$ and $\|f\|_{\mathrm{src}}\le1$, the equation and initial condition in \eqref{eq:7.2} have a unique bounded solution. It depends linearly on $f$ and satisfies $|H|\le C_I R^{-\sigma}$.
\end{lemma}
\begin{proof}
Double $\{ R\le3D\}$ after making a product collar beyond
$2D$ and use an axial circle of length $8D$, $D\ge4$. Keep the metric on $R\le2D$. Use the resulting
rough Laplacian and cut the curvature potential off from $D$ to $2D$. Cut the projected forcing to
zero outside $R,|y|<2D$ while leaving it unchanged through $D$. On this closed manifold solve by
\cite[Thm. 2.4]{r5}. Take $w_D=R^{-\sigma}$ through $D$, flattened by $2D$ to a constant comparable to $D^{-\sigma}$
elsewhere. Scaling gives $|\Delta w_D|\lesssim w_D$. Kato's inequality obtained by regularizing the norm gives
\[
  (\partial_t-\Delta)|H_D|\le C|H_D|+Cw_D.
\]
A multiple of $e^{C'(t-t_{-})}w_D$ dominates for $C'$ large. Local estimates through the initial surface and a
diagonal subsequence with a lower exponent yield $|H|\le C_IR^{-\sigma}$ with zero trace. For uniqueness the
difference has homogeneous forcing. Compare its norm with $\eta e^{C'(t-t_{-})}(1+R^2+y^2)$ on exhausting
domains, using $\Delta(R^2+y^2)=10$. First let the boundary recede, then $\eta\downarrow0$. Uniqueness gives
linearity.

For the details of the comparison, the preliminary equation is of the form $\partial_tH_D=\nabla^i\nabla_iH_D+ \mathcal{V}_DH_D+f_D$. The compactified curvature potential satisfies $|\mathcal{V}_D|\le C$ and $|f_D|\le Cw_D$. One
may take the cutoff supported on the original half of the double, vanishing on the collar. The
rough Laplacian is that of a smooth metric on the double. On the part where $w_D$ is constant
its Laplacian is zero, so no estimates from the artificial geometry enter the comparison. For
$v_{\eta}=(|H_D|^2+\eta^2)^{1/2}$,
\[
  (\partial_t-\Delta)v_{\eta}=\frac{\langle H_D,\mathcal{V}_DH_D+f_D\rangle}{v_{\eta}}-\frac{|\nabla H_D|^2}{v_{\eta}}+\frac{|\langle H_D,\nabla H_D\rangle|^2}{v^3_{\eta}}\le Cv_{\eta}+Cw_D.
\]
Let $\eta$ decrease to zero, or add $\eta e^{C(t-t_{-})}$ to the comparison function before taking the limit. Since
$|\Delta w_D|\le C_1w_D$, the operator $\partial_t-\Delta-C$ applied to $Ae^{C'(t-t_{-})}w_D$ dominates $Cw_D$ as soon as
$C'>C+C_1+1$ and $A$ is large. This gives the preliminary bound uniformly in $D$.

On each fixed compact product cylinder the domains and original coefficients eventually agree.
The source has bounded order $1+\alpha$ norm there by \eqref{eq:7.1}. The local estimate through the initial
surface provides compactness in order $3+\alpha'$ and lower semicontinuity gives order $3+\alpha$. A diagonal
limit has the prescribed zero initial trace. For the uniqueness comparison one can take $C'\ge C+10$,
since $\Delta(1+R^2+y^2)=10$ and $1+R^2+y^2\ge1$. The comparison grows quadratically on the
artificial boundary while a bounded difference is uniformly bounded on the interval.
\end{proof}

\Needspace{4\baselineskip}
\begin{lemma}[Propagation of the zero moments]\label{res:orthogonality}
\resultmark{Lemma}{Propagation of the zero moments}
The solution of Lemma~\ref{res:preliminary} satisfies $c_i(H)(y,t)=0$ for $i=1,2,3$ on every slice. In particular $\Pi H=0$ throughout $I$.
\end{lemma}
\begin{proof}
For a radial cutoff $\chi_D$ equal to 1 through $D$ and zero
after $2D$, set $M_D=\int_E\langle H,\chi_DO_i\rangle$. Self-adjointness, $\Delta_{L,E}O_i=0$ and $\Pi(1-\Pi)=0$ give
\begin{gather*}
  (\partial_t-\partial^2_y)M_D=\int_E\langle(1-\Pi)f,(\chi_D-1)O_i\rangle\\
  +\int_E\langle H,(\Delta\chi_D)O_i+2\nabla_{\nabla\chi_D}O_i\rangle.
\end{gather*}
The terms cost $C\int^{\infty}_DR^{-3-\sigma}\dd R$ and $C_ID^4D^{-\sigma}(D^{-2}D^{-4}+D^{-1}D^{-5})$. Both tend to zero, while
$|M_D-m_ic_i(H)|\lesssim_ID^{-\sigma}$. Extend by zero before the initial time. The finite cutoffs have zero trace
and create no time delta. Passing distributionally gives a bounded line heat solution zero in the
past. Regularity and uniqueness imply $c_i(H)=0$.

In particular the bound on the commutator integral is $O_I(D^{-2-\sigma})$. The majorant of the tail of
the moment itself is $C_IR^{-1-\sigma}$, which is integrable because $\sigma>0$. To pass through the lower time
boundary test against a compactly supported $\varphi(y,t)$ vanishing near the upper time. Integration
by parts for $M_D$ extended by zero gives
\[
  \int M_D(-\varphi_t-\varphi_{yy})\dd y\dd t=\int((\partial_t-\partial^2_y)M_D)\varphi\dd y\dd t.
\]
There is no trace term. Both sides now pass to the limit by the preceding bounds. The bounded
line solution is zero by comparison with arbitrarily small multiples of $e^{2(t-t_{-})}(1+y^2)$ on the part
after $t_{-}$. This argument does not require differentiating the infinite integral twice.
\end{proof}

\Needspace{8\baselineskip}
\subsection{Ancient solutions and the uniform bound}\label{sec:7.3}

\Needspace{4\baselineskip}
\begin{lemma}[Product Liouville theorem]\label{res:product-liouville-theorem}
\resultmark{Lemma}{Product Liouville theorem}
An ancient homogeneous solution on $E\times\R$ with
$|H|\lesssim R^{-\sigma}$ and $\Pi H=0$ at every $(y,t)$ vanishes.
\end{lemma}
\begin{proof}
\textit{The product energy inequality.}\enspace
For compactly supported $J$, apply \cite[Prop. 5.1(ii)]{r2} on each vertical slice. The remaining
vertical Dirichlet energies are nonnegative. Thus $-\int\langle\Delta_LJ,J\rangle\ge\int|\partial_yJ|^2$. Apply this to $J=\psi H$.
Integration by parts in the equation, using
\[
  \langle\nabla H,\nabla(\psi^2H)\rangle=|\nabla(\psi H)|^2-|\nabla\psi|^2|H|^2,
\]
and the fact that the potential commutes with $\psi$, yields
\[
  \frac{1}{2}\frac{\dd}{\dd t}\int\psi^2|H|^2+\int|\partial_y(\psi H)|^2\le\int(|\nabla\psi|^2+|\psi\psi_t|)|H|^2.
\]
The stability input here is only the quadratic form inequality for compact tests in \cite[Prop. 5.1(ii)]{r2}.
In fact, for the splitting $J=V+2\omega\odot\dd y+f\dd y^2$, where $\odot$ denotes the half-symmetrized product,
the vertical part of the form equals
\[
  \int_{\R}(-\int_E\langle\Delta_{L,E}V,V\rangle+2\int_E|\nabla\omega|^2+\int_E|\nabla f|^2)\dd y.
\]
It is nonnegative. The horizontal part is exactly $\int|\partial_yJ|^2$. The curvature potential is self-adjoint,
so its two occurrences agree when one moves the cutoff to the tensor itself. This explains why the
cutoff error contains only derivatives of $\psi$ even without coercivity in the four transverse variables.
\step{Independence of the line coordinate}
For $Q_b=\{ R\le b,|y|\le b,-b^2\le t\le0\}$ choose $\psi=1$ on $Q_b$, supported in $Q_{2b}$, vanishing at its
bottom, with derivative costs $C/b,C/b^2$. Integrating gives $\int_{Q_b}|\partial_yH|^2\le Cb^{-2}\int_{Q_{2b}}|H|^2$. All axial
derivatives solve the same equation. Four iterations give
\[
  \int_{Q_b}|\partial^4_yH|^2\le Cb^{-8}\int_{Q_{16b}}|H|^2\le Cb^{-8}b^{4+1+2}=Cb^{-1}.
\]
Consequently $H$ is polynomial in $y$ of degree at most three and boundedness makes it constant. The
vertical block now satisfies exactly the decay and three time-slice orthogonalities in \cite[Prop. 5.2]{r2},
since $R\asymp1+\rho$. Hence it vanishes. Lemma~\ref{res:stationary} gives a second proof of this step.
\step{The mixed and scalar blocks}
The other norms are scalar heat subsolutions. For $A=R^2+t-t'$ and $p_{\ast}=\sigma/2$,
\[
  (\partial_t-\Delta)A^{-p_{\ast}}\ge p_{\ast}A^{-p_{\ast}-1}(7-4(1+p_{\ast}))>0
\]
by $\Delta R^2=8$ and $|\nabla R^2|^2\le4R^2$. Compare on $R\le D$ with $C(A^{-p_{\ast}}+D^{-\sigma})$ and let $D\to\infty$,
then $t'\to-\infty$. At the initial time $A^{-p_{\ast}}=R^{-\sigma}$, and at the spatial boundary the summand $D^{-\sigma}$
supplies the prescribed bound. The scalar inequality follows by writing
\[
  (\partial_t-\Delta)A^{-p_{\ast}}=p_{\ast}A^{-p_{\ast}-1}(\Delta R^2-1)-p_{\ast}(1+p_{\ast})A^{-p_{\ast}-2}|\nabla R^2|^2.
\]
Since $A\ge R^2$ and $7-4(1+\sigma/2)>0$ for $\sigma=1/4$, the comparison works for the mixed one-form
by the norm inequality and for the absolute value of the axial scalar. Sending the initial time to
$-\infty$ after exhaustion forces both to vanish.
\end{proof}

\Needspace{4\baselineskip}
\begin{lemma}[A second proof of vertical vanishing by energy estimates]\label{res:stationary}
\resultmark{Lemma}{A second proof of vertical vanishing by energy estimates}
Let $V$ solve $V_t=\Delta_{L,E}V$ for all $t\le0$ with $|V|\le CR^{-\sigma}$. Then $V$ is stationary. If $\int_E\langle V,O_i\rangle=0$ for all three modes at every time, $V=0$.
\end{lemma}
\begin{proof}
This supplies the vertical step in Lemma~\ref{res:product-liouville-theorem} directly from the stability and kernel statements of \cite[Prop. 5.1]{r2}.
Write $L_0=\Delta_{L,E}$, $Q^E_b =\{ R\le b,-b^2\le t\le0\}$ and
$\mathcal{E}(J)=-\int_E\langle L_0J,J\rangle\ge0$ for compactly supported $J$. Use a cutoff $\chi$ equal to one on $Q^E_b$, supported
in $Q^E_{2b}$, zero near its bottom, with $|\nabla\chi|\lesssim b^{-1}$ and $|\Delta\chi|+|\chi_t|\lesssim b^{-2}$. Such radial cutoffs exist by
the formula for $\Delta$ in Section~\ref{sec:4}. The compactly supported tensor $J=\chi V$ solves
\[
  J_t-L_0J=F_{\chi}=(\chi_t-\Delta\chi)V-2\nabla_{\nabla\chi}V.
\]
Test by $J_t$. The metric and operator are stationary and self-adjoint, so
\[
  \int_E|J_t|^2+\frac{1}{2}\frac{\dd}{\dd t}\mathcal{E}(J)=\int_E\langle F_{\chi},J_t\rangle\le\frac{1}{2}\int_E(|F_{\chi}|^2+|J_t|^2).
\]
The lower endpoint energy vanishes and the upper endpoint energy is nonnegative. Testing
$V_t=L_0V$ separately against $\psi^2V$ with $\psi=1$ on $Q^E_{2b}$ and supported in $Q^E_{4b}$ gives
\[
  \int_{Q^E_{2b}}|\nabla V|^2\lesssim(1+b^{-2})\int_{Q^E_{4b}}|V|^2.
\]
Here the potential is bounded and the cross term is absorbed using $2|\psi||\nabla\psi||V||\nabla V|\le\psi^2|\nabla V|^2/2+ 2|\nabla\psi|^2|V|^2$. Combining the estimates for $b\ge2$ yields $\int_{Q^E_b}|V_t|^2\lesssim b^{-2}\int_{Q^E_{4b}}|V|^2$. Every time
derivative solves the same equation. Four iterations give $\int_{Q^E_b}|\partial^4_tV|^2\lesssim b^{-8}b^6=O(b^{-2})$ by
boundedness and four-dimensional volume growth. Thus $V$ is polynomial in time and bounded
on the entire past, hence stationary. By \cite[Prop. 5.1(i)]{r2} and its decay it belongs to the span of
the three $O_i$. Under the three orthogonality conditions this forces $V=0$. This argument only applies stability to
compactly supported tests.
\end{proof}

\Needspace{4\baselineskip}
\begin{lemma}[Flat limit]\label{res:flat-limit}
\resultmark{Lemma}{Flat limit}
An ancient caloric function on $(\R^4\setminus\{0\})\times\R$ bounded by $C|x|^{-\sigma}$,
$0<\sigma<2$, vanishes.
\end{lemma}
\begin{proof}
Test away from the axis with a cutoff restored between $\eta$ and $2\eta$. Moving derivatives to
the test costs at most $C\eta^{-2}$ times transverse mass $O(\eta^{4-\sigma})$ on compact axial and time sets. The
distributional equation extends, hence is smooth. The mean-value estimate at a fixed point on a
large backward cylinder gives $Cb^{-7}b^2b\int^{2b}_0 v^{3-\sigma}\dd v=O(b^{-\sigma})$. For the removable-axis argument in
detail, let $\chi_{\eta}$ vanish for $|x|\le\eta$ and equal one for $|x|\ge2\eta$. In testing against $\chi_{\eta}\varphi$ the omitted
interior term is $O(\eta^{4-\sigma})$, the gradient error is $O(\eta^{3-\sigma})$ and the Laplacian error is $O(\eta^{2-\sigma})$. These
estimates hold on each compact support of the test in the other two coordinates. All tend to zero
for $0<\sigma<2$. The extended function is locally integrable and caloric in distributions, so interior
heat regularity applies. The large-cylinder bound uses the space-time dimension $5+2=7$ and is
valid at any fixed center, after enlarging the radial integration range by a fixed factor.
\end{proof}

\Needspace{4\baselineskip}
\begin{proof}[Proof of Proposition~\ref{res:uniform-product-solver}]
Lemmas~\ref{res:preliminary} and~\ref{res:orthogonality} leave only uniformity in the length of $I$ to prove.\par\smallskip\noindent If the asserted weighted supremum failed, choose normalized data
and $M_i=\sup R^{\sigma}|H_i|\to\infty$. Put $U_i=H_i/M_i$ and choose $(x_i,y_i,t_i)$ with $R^{\sigma}_i|U_i|\ge1/2$. Translate
$y_i,t_i$ to zero. Pass either to bounded $R_i$ with length unit $l_i=1$, or to $R_i\to\infty$ with $l_i=R_i$. In
the latter case rescale space and time by $l_i,l^2_i$ and multiply unit-frame components by $l^{\sigma}_i$. On
compact sets off the axis the end converges to $(\R^4\setminus\{0\})/\{\pm1\}\times\R$ by \eqref{eq:3.1}. In both cases the
scaled forcing tends to zero locally by \eqref{eq:7.1}, with multiplier $l^{2+\sigma}_i /M_i$.

For clarity, in the escaping case the end coordinate after dilation is $X=x/l_i$. In these
coordinates
\[
  (R/l_i)^4=|X|^4+l^{-4}_i ,\qquad l^{\sigma}_i|U_i|\le(|X|^4+l^{-4}_i )^{-\sigma/4}.
\]
The central radii $|X_i|$ tend to one. On a compact subset off the axis, the source bound in the
rescaled equation is $CM^{-1}_i (|X|^4+l^{-4}_i )^{-(2+\sigma)/4}$ with the corresponding local order $1+\alpha$ estimate.
The metric converges there with all fixed spatial derivatives. For bounded $R_i$, pass to a convergent
subsequence in the compact disk region or a compact annulus. The lower bound for the norm
at the center is then at least $1/(2\sup_iR^{\sigma}_i)$. In both cases the source tends to zero and a nonzero
limit must be excluded.
\step{The initial face and the two limiting geometries}
Set $T_i=(t_i-t_{-,i})/l^2_i$. If $T_i\to0$, the uniform initial estimate bounds the time derivative at the
center, so its value is $O(T_i)$, a contradiction. If $T_i\to T\in(0,\infty)$, the same estimate gives a local
bound $C(t+T_i)$ near the initial face. The limit has zero trace and extends by zero through $-T$
as an ancient solution in distributions, then smoothly. If $T_i\to\infty$, interior compactness directly
produces an ancient solution. In both cases the limiting value at the center is nonzero. For
bounded scales pass the projection by first restricting to $R\le D$ and then using the uniform tail
$C\int^{\infty}_DR^{-1-\sigma}\dd R$. Lemma~\ref{res:product-liouville-theorem} gives a contradiction. For escaping scales lift to the double cover and
use Lemma~\ref{res:flat-limit} on each component. This proves the supremum bound. The local scaled estimates
and zero initial trace give the claimed $3+\alpha$ norm. For the finite positive limit of the backward
time length, the zero extension is justified on each compact spatial set by $|U_{\lim}(t)|\le C_K(t+T)$
near $-T$. Integrating the homogeneous equation against a test on $[-T+\eta,0)$ gives a boundary
term $O_K(\eta)$, which tends to zero. In the escaping case this is first done off the axis. The argument
of Lemma~\ref{res:flat-limit} then applies on the punctured space for the entire ancient interval. For the bounded
case the projection has passed to the limit by the uniform tail, including the zero-extended part.
Thus neither limiting geometry admits the required nonzero value.
\step{Recovery of the full norm}
Once $\sup R^{\sigma}|H|\le C$ is known, an enlarged chart satisfies $R'\asymp R$ by $|\nabla R|\le1$. In these units
the forcing and supremum terms are both $O(R^{-\sigma})$, and the initial contribution is zero whenever
present. The local estimate of Section~\ref{sec:5} therefore supplies the uniform bound for every derivative
and difference quotient of \eqref{eq:7.2}. This finishes the interval-independent estimate.
\end{proof}

\Needspace{9\baselineskip}
\section{Construction of an approximate right inverse}\label{sec:8}
We now combine the two heat problems. Away from the exceptional spheres we use the flat metric.
Near a sphere we freeze the transverse metric on a short arc of the circle. The component discarded
by the projection of Section~\ref{sec:7} determines the source $e$ for the circle equation. Proposition~\ref{res:uniform-approximate-right-inverse}
estimates the error after the local solutions have been joined.
\Needspace{8\baselineskip}
\subsection{Comparisons on common charts}\label{sec:8.1}
Fix $\| F\|_Y\le1$. In inner angles freeze $\zeta_0$ at $(z_j,t_j)$ to $\zeta_j$, with $a^2_j=|\zeta_j|$. Write $\PP_j=\partial_t-\Delta_{L,j}$
on the product of $g_{|\zeta_j|}$ with a line, using no velocities. In exterior angles let $\PP_{\mathrm{fl}}=\partial_t-\Delta$ act
componentwise.

\Needspace{4\baselineskip}
\begin{lemma}[Common charts]\label{res:common-charts}
\resultmark{Lemma}{Common charts}
On a fixed enlargement of the base patch of radius $P_j$, for $\rho\le B/2$,
and in exterior angles for $2D_{\mathrm{in}}\le\rho\le2B$, respectively,
\[
  \| r^2(\PP-\PP_j)\|_{3+\alpha\to1+\alpha}\lesssim P_jL_j+rL,\qquad\| r^2(\PP-\PP_{\mathrm{fl}})\|_{3+\alpha\to1+\alpha}\lesssim(a/r)^4.
\]
\end{lemma}
\begin{proof}
At $e=0$ let $S$ be the column matrix of the vertical coordinate basis and scaled spatial lift,
$\mathcal{C}H=S^{-T}HS^{-1}$, $g_c=\mathcal{C}G(0)$ and $\partial_{\widehat{t}}+C'$ the scaled time lift. Then
\[
  r^2\PP H=\mathcal{C}^{-1}[(\partial_{\widehat{t}}+\LL_{C'})(\mathcal{C}H)-\Delta_{L,g_c}(\mathcal{C}H)].
\]
The comparison has $S=I$, $C'=0$ and metric $g_{\mathrm{ref}}$. Expanding the two spatial derivatives, one
time derivative or one derivative of $C'$ bounds the difference by
\[
  C(|S-I|_{3+\alpha;1}+|g_c-g_{\mathrm{ref}}|_{3+\alpha;1}+|C'|_{2+\alpha;1}).
\]
This calculation uses smooth reference coefficients only. In disk charts $m_0/a^2_j-1=O(P_jL_j)$ and
positive scaled base derivatives cost $O(rL)$. Use $m_0/r^2$ as a bounded end variable. Lift sizes are
$O(rL)$ and $O((rL)^2)$, and the correction costs $O((rL)^2)$. In the exterior, the rotationally invariant
Euclidean part drops out. The metric deviation and $l-1=-u/(1+l)$ retain $(a/r)^4$ through
scaled derivatives. Velocities and correction retain the same factor times $rL$ or $(rL)^2$. On the
transition $r\asymp B$ the cutoff has bounded scaled derivatives. Differentiating once more bounds the
seminorms. To expand the comparison estimate let $T$ denote the coefficient map $\mathcal{C}$. The identities
\begin{gather*}
  \partial_{ij}(TH)=T\partial_{ij}H+(\partial_iT)\partial_jH+(\partial_jT)\partial_iH+(\partial_{ij}T)H,\\
  \partial_{\widehat{t}}(TH)=T\partial_{\widehat{t}}H+(\partial_{\widehat{t}}T)H
\end{gather*}
show that conjugation leaves the principal symbol scalar. The rough Laplacian adds terms with
$\Gamma\partial(TH)$ and $(\partial\Gamma+\Gamma\Gamma)TH$ contracted against the inverse metric. Its curvature action uses two
metric derivatives. The Lie term in coordinates is $C^{\prime i}\partial_i(TH)+(\partial C')^TTH+(TH)\partial C'$ with the
matrix notation understood componentwise. Taking one more spatial derivative and the two order
$1+\alpha$ seminorms requires the three indicated coefficient norms. In this argument $T$ is smooth at
the fixed reference, so its derivatives are available. For the variable parameter we instead use the
order count of Lemma~\ref{res:order-of-the-unsmoothed-parameter}.

For the disk comparison the zeroth order coefficient bound follows by the mean value theorem
on the compact interval of $m_0/a^2_j$ containing one. On the end the scaled parameter is $m_0/r^2$, so
\[
  |m_0-|\zeta_j||/r^2\lesssim(a/r)^2P_jL_j.
\]
For positive orders $k$, the bound for the scaled derivatives of the log parameter is $C_k(rL)^k$. In
the outer comparison $m^2_0/\rho^4\lesssim(a/r)^4$ and $\rho\asymp r$. Logarithmic differentiation preserves this factor.
The rotation preserves the Euclidean metric at the level of vertical arguments. Finally $rL\le CBL$
in the region of nonflat coefficients, so no base derivative enlarges the cost on the exterior charts.
\end{proof}

\Needspace{8\baselineskip}
\subsection{Exterior solution and logarithmic cutoffs}\label{sec:8.2}
Set $F_{\mathrm{in}}=\xi(\rho/B^2)F$ in the tubes, zero elsewhere, and $F_{\mathrm{out}}=F-F_{\mathrm{in}}$. The exterior lift extends by
zero near the axes for fixed $\varepsilon$. On its support $r\asymp\rho$, $D\asymp\delta+\rho$. At the cutoff $r\asymp B^2$ and the
scaled derivatives are bounded. Thus Proposition~\ref{res:exterior-heat-equation-with-terminal-matching} applies up to a constant, giving $\PP_{\mathrm{fl}}H=F_{\mathrm{out}}$
with the stated weighted norm. Average over inversion and the lifted symmetry group.

For $\gamma$ smooth, zero through 0 and one from 1 on, define
\[
  \gamma_o=\gamma(\frac{\log(\rho/(2D_{\mathrm{in}}))}{\log(B^2/(2D_{\mathrm{in}}))}),\qquad\gamma_{\mathrm{in}}=1-\gamma(\frac{\log(\rho/(2B^2))}{\log(B/(4B^2))}).\tag{8.1}\label{eq:8.1}
\]

\Needspace{4\baselineskip}
\begin{lemma}[Logarithmic cutoffs and the exterior error]\label{res:outer}
\resultmark{Lemma}{Logarithmic cutoffs and the exterior error}
Every positive scaled derivative of either function in \eqref{eq:8.1} is $O(|\log\lambda|^{-1})$ on its transition, with the corresponding local H\"older estimates. If $h_o=\gamma_oH$ is extended by zero, then $\|h_o\|_X\lesssim1$ and
\[
  \|\PP h_o-F_{\mathrm{out}}\|_Y\lesssim|\log\lambda|^{-1}+\sup(a/D_{\mathrm{in}})^4\lesssim|\log\lambda|^{-1}+s^2_{+}.\tag{8.3}\label{eq:8.3}
\]
\end{lemma}
\begin{proof}
Extend by constants. The transitions lie in $[2D_{\mathrm{in}},B^2]$ and $[2B^2,B/2]$. Denominators are $\gtrsim|\log\lambda|$
since $11/2-2g_{\ast}=3/4>0$. Each numerator is bounded by its denominator on the transition. Every
positive scaled derivative of each logarithm is bounded, using $|\partial^{[j]}\log s|\lesssim_j\delta^{-j}$ and $r\asymp\rho\ll\delta$.
Differentiating the fractions gives $O(|\log\lambda|^{-1})$ for every positive scaled derivative, including the
needed seminorms.

For either logarithmic quotient $q=N_1/D_1$, on the transition one has $0\le N_1\le D_1$ and
\[
  \partial q=D^{-1}_1 (\partial N_1-q\partial D_1).
\]
Thus $r|\partial_{\mathrm{space}}q|+r^2|\partial_tq|\lesssim D^{-1}_1$. Apply another scaled derivative to this identity and induct, using
the bounded positive derivatives of $N_1,D_1$. Each term retains at least one inverse denominator.
For the outer quotient $D_1=(3/4)|\log s|-\log2$, and for the inner one $D_1=(19/8)|\log s|-\log4$.
Since $s\le C\lambda^{1/N}$ these are bounded below by $c_N|\log\lambda|$. Flatness of the constant pieces of $\gamma$ at
their endpoints gives the same bounds after extension and for difference quotients that cross an
endpoint.

Put $h_o=\gamma_oH$ extended by zero. For a scaled operator $P'=\partial_{\widehat{t}}-a^{kl}\partial_{kl}+b^k\partial_k+c$ we have
\[
  [P',\psi]H=(\partial_{\widehat{t}}\psi-a^{kl}\partial_{kl}\psi)H+b^k(\partial_k\psi)H-2a^{kl}(\partial_k\psi)\partial_lH.\tag{8.2}\label{eq:8.2}
\]
Since $\gamma_o F_{\mathrm{out}}=F_{\mathrm{out}}$, \eqref{eq:8.2} and Lemma~\ref{res:common-charts} give the asserted norm bound.

The exact decomposition used in \eqref{eq:8.3} is
\[
  \PP h_o-F_{\mathrm{out}}=\gamma_o(\PP-\PP_{\mathrm{fl}})H+[\PP,\gamma_o]H+(\gamma_o-1)F_{\mathrm{out}}.
\]
The last term vanishes because the source is zero for $\rho\le B^2$ while $\gamma_o=1$ on $\rho\ge B^2$. In the
first term the operator difference vanishes beyond $2B$. On its remaining support $\rho\ge2D_{\mathrm{in}}$, so
$(a/r)^4\lesssim s^{4N-22}\le s^2$. In the second term every summand of \eqref{eq:8.2} has a differentiated cutoff and
$H$ or its first derivative, all in scaled units. The $1+\alpha$ estimate follows by the product rule above.
This proves the claimed estimate also on charts touching either boundary of the radial transition.
\end{proof}

\Needspace{8\baselineskip}
\subsection{Base cover and projection in physical units}\label{sec:8.3}

\Needspace{4\baselineskip}
\begin{lemma}[Bounded overlap and localization of the source]\label{res:packing}
\resultmark{Lemma}{Bounded overlap and localization of the source}
There is a partition of unity $\psi_j$ on the base strip with larger cutoffs $\widehat\psi_j=1$ on $\operatorname{supp}\psi_j$. Their supports lie in fixed enlargements of $P_j$-patches, have uniformly bounded overlap and admit scaled derivative bounds of every fixed order. In frozen units the localized data satisfy \eqref{eq:8.4}.
\end{lemma}
\begin{proof}
Choose a maximal disjoint collection of ambient parabolic balls of radii $\eta_0P_j$ centered on the
time strip, with small fixed $\eta_0$. When two fixed enlargements meet, Lipschitz continuity of $\delta$
and $P/\delta=o(1)$ give comparable radii with ratio tending uniformly to one. Maximality gives
coverage after a fixed enlargement. Ambient volume is comparable to radius cubed, so packing
gives bounded overlap even near both time faces. Normalize plateau bumps to a partition $\psi_j$ and
take larger $\widehat{\psi}_j=1$ on $\operatorname{supp}\psi_j$ supported inside lifted axial arcs. Rescaling gives derivative bounds
$C_kP^{-k}_j$ for both families. All choices are independent of the inputs.

One concrete choice is to put a bump of height one on the first enlargement and zero outside
a second, with both spatial and temporal sides measured in $P_j,P^2_j$ units. Denote the bumps by
$\theta_j$. The family is finite for a fixed truncated strip. Since $\sum_i\theta_i\ge1$ there and at most a fixed
number of terms occur locally, $\psi_j=\theta_j/\sum_i\theta_i$ has derivatives $|\partial^{[k]}\psi_j|\le C_kP^{-k}_j$. A third, larger
bump gives $\widehat{\psi}_j$. Ambient balls were used in the disjointness argument because a time face can
otherwise remove most of the volume of a ball. Lifting the supporting arc to the line is possible
since $\sup P\to0$.

Extend $F_j=\psi_jF_{\mathrm{in}}$ by zero to the frozen product in inner charts on the full time interval. With
$r_j=(\rho^4+a^4_j)^{1/4}$,
\[
  |F_j|_{1+\alpha;r_j}\lesssim U_j(a_j/r_j)^{\sigma}r^{-2}_j .\tag{8.4}\label{eq:8.4}
\]
Indeed $r_j\lesssim B^2_j\ll P_j$ on the support. For a cylinder merely touching the support the frozen
bound $|\nabla r_j|\le1$ gives $(1-c)r_j\lesssim B^2_j$ at its center. Thus $r\asymp r_j$ and $U\asymp U_j$ throughout. Base
cutoff derivatives cost $C_k(r_j/P_j)^k$, radial ones are bounded at the transition, and the data vanish
before the arc ends.
\end{proof}

\Needspace{4\baselineskip}
\begin{lemma}[Projection in physical units]\label{res:projection-in-physical-units}
\resultmark{Lemma}{Projection in physical units}
There exist linear choices with $K_je_j=\OO_{\zeta_j}(e_j/\zeta_j)$ and
\[
  \PP_jh_j+K_je_j=F_j,\qquad|h_j|_{3+\alpha;r_j}\lesssim U_j(a_j/r_j)^{\sigma},\qquad|e_j|_{1+\alpha;a_j}\lesssim U_j.\tag{8.5}\label{eq:8.5}
\]
The support of $e_j$ lies in the base projection of $\operatorname{supp}F_j$.
\end{lemma}
\begin{proof}
Use units $a_j,a^2_j$ and scale the source to $a^2_jF_j/U_j$ in unit-frame components. Its bound is
$CR^{-2-\sigma}$ with $R=r_j/a_j$. Proposition~\ref{res:uniform-product-solver} gives the metric solution after multiplying back by $U_j$.
Physical projection coefficients $c^{(j)}_i$ cost $CU_j/a^2_j$, since the common volume factor $a^4_j$ cancels. By
Proposition~\ref{res:topology-and-symmetry} the third coefficient is zero. Set $e_j=\zeta_j(c^{(j)}_1(F_j)+\ii c^{(j)}_2(F_j))$. This realizes exactly
the missing projection. It integrates only transverse variables. Bounded uniqueness makes the
construction equivariant. In formulas, if $\widehat{F}_j$ is the source in these units, then
\[
  c^{(j)}_i (F_j)=\frac{U_j}{a^2_j}\frac{\int_E\langle\widehat{F}_j,O_i\rangle\dd\mu_E}{\int_E|O_i|^2\dd\mu_E}.
\]
The cancellation of the volume factor is essential here. The numerator for $i=3$ changes sign under
the stabilizer while the value of the integral is invariant under that change of variables. Thus it is
zero. Multiplication by $\zeta_j$ simultaneously puts the two remaining coefficients in the correct real
directions and cancels the factor $a^{-2}_j$. The scale of the axial variable is also $a_j$, so the unit-scale
regularity in \eqref{eq:7.1} gives exactly the last bound in \eqref{eq:8.5}. There is no averaging along the axial
variable or time in this formula.
\end{proof}

\Needspace{8\baselineskip}
\subsection{Gluing and the full operator error}\label{sec:8.4}
The two inner contributions have different support properties. We set
\[
  \gamma_j=\gamma_{\mathrm{in}}\widehat{\psi}_j,\qquad h_{\mathrm{in}}=\sum_j \gamma_jh_j,\qquad e_{\mathrm{in}}=\sum_j e_j.
\]
On the metric side extend the product $\gamma_jh_j$ by zero from the lifted arc. On the parameter
side extend $e_j$ itself because it already vanishes near the ends of that arc. Repeat the metric
construction on translated copies of one tube. Only one copy of the scalar sum $e_{\mathrm{in}}$ is used for all
tubes. Summing the scalar equation sixteen times would give the wrong projection in each tube.

\Needspace{4\baselineskip}
\begin{lemma}[Summation and extension of the local solutions]\label{res:assembly}
\resultmark{Lemma}{Summation and extension of the local solutions}
With the extension convention above and $\|F\|_Y\le1$, the sums obey
\[
  \Bigl|\sum_j\gamma_j h_j\Bigr|_{3+\alpha;r}\lesssim W,\qquad \Bigl|\sum_j e_j\Bigr|_{1+\alpha;a}\lesssim U.
\]
The constants are independent of the number of patches.
\end{lemma}
\begin{proof}
For the metric use the cutoff $\gamma_j=\gamma_{\mathrm{in}}\widehat\psi_j$ in each
tube. The heat solution can propagate past its base support, so multiply before extending it.
Only $e_j$ extends directly. A chart meeting a metric summand has $r\lesssim B\ll P_j$ and lies in a fixed
enlargement of the patch. The same holds for $a$-charts meeting a source summand. Packing
therefore bounds the norm of the sums including both difference quotients.

For example a pair of points in one $r$-chart has nonzero contributions only from the union
of the indices meeting the chart. Indeed a point in the support of an inner metric summand
has $r\lesssim B$ there. Comparability on a chart gives the same bound at the center, using $\delta'\asymp\delta$ in
this case. Its whole base diameter is then $O(B)\ll P_j$. Thus every contributing patch belongs
to a fixed enlargement about the chart center. The packing bound controls their number, and a
differentiated cutoff does not enlarge its support. For the parameter the same argument uses $a$ in
place of $r$. These arguments bound both sums uniformly.
The constant thus depends only on the overlap bound of Lemma~\ref{res:packing}.
\end{proof}

\Needspace{4\baselineskip}
\begin{lemma}[The six contributions to the operator error]\label{res:glue-error}
\resultmark{Lemma}{The six contributions to the operator error}
Set $J_\ast F=(h_o+h_{\mathrm{in}},e_{\mathrm{in}})$. For $\|F\|_Y\le1$, $(\AAop J_\ast-\Id)F$ is the sum of two exterior terms and four families of inner terms. Each has the support and local $Y$ bound recorded in the table below.
\end{lemma}
\begin{proof}
The exterior terms are the first two in the decomposition following \eqref{eq:8.3}. The remaining exterior source term vanishes by Lemma~\ref{res:outer}.
Since $\gamma_jF_j=F_j$, each inner error is
\[
  \gamma_j(\PP-\PP_j)h_j+[\PP,\gamma_j]h_j+\gamma_j(K_0-K_j)e_j+(1-\gamma_{\mathrm{in}})K_0e_j.
\]
Here $\widehat{\psi}_je_j=e_j$. The first two costs are $C(P_jL_j+BL)$ and $C(|\log\lambda|^{-1}+B/P)$. For the third,
smooth dependence on the normalized modulus and phase and the factor $u$ on the end give
\[
  |K_0-K_j|_{1+\alpha;r}\lesssim P_jL_j(a/r)^4/a^2
\]
on $\operatorname{supp}\gamma_j$. This is a coefficient estimate, including the reciprocal parameter. By the change of scale in Lemma~\ref{res:change-of-scale}
the weighted cost is $CP_jL_j(a/r)^{\gamma_{\ast}}$. The last term starts at $\rho=2B^2$, costing $C(a/B^2)^{\gamma_{\ast}}$.
The table records the bounds for the individual terms
after division by the weight.
\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Contribution & Region & Bound up to a constant \\
\midrule
$\gamma_o(\PP-\PP_{\mathrm{fl}})H$ & $2D_{\mathrm{in}}\le\rho\le2B$ & $s^2_{+}$ \\
$[\PP,\gamma_o]H$ & $2D_{\mathrm{in}}\le\rho\le B^2$ & $|\log\lambda|^{-1}$ \\
$\gamma_j(\PP-\PP_j)h_j$ & $\rho\le B/2$ & $P_jL_j+BL$ \\
$[\PP,\gamma_j]h_j$ & Radial or base transition & $|\log\lambda|^{-1}+B/P$ \\
$\gamma_j(K_0-K_j)e_j$ & $\rho\le B/2$ & $P_jL_j(a/r)^{\gamma_{\ast}}$ \\
$(1-\gamma_{\mathrm{in}})K_0e_j$ & $2B^2\le\rho\le2B$ & $(a/B^2)^{\gamma_{\ast}}$ \\
\bottomrule
\end{tabular}
\end{center}
The bounds are evaluated on a fixed enlargement when a chart intersects a boundary. In the
fourth row a scaled derivative of $\widehat{\psi}_j$ costs $r/P_j$ in space or $(r/P_j)^2$ in time. A mixed product with
a derivative of the radial cutoff has both small factors. Since $\gamma_j$ equals one on the support of $F_j$,
no undifferentiated localization error remains. In the fifth row the reciprocal parameter satisfies
\[
  |1/\zeta_0-1/\zeta_j|\le\frac{|\zeta_0-\zeta_j|}{|\zeta_0||\zeta_j|}\lesssim a^{-2}P_jL_j.
\]
Its scaled derivatives satisfy the same bound because $r\ll P_j$. In the last row $\gamma_{\mathrm{in}}=1$ up to $2B^2$
while $K_0$ vanishes beyond $2B$. Therefore the frozen kernel itself never has to be transported
beyond its patch.
\end{proof}

\Needspace{4\baselineskip}
\begin{proposition}[Uniform approximate right inverse]\label{res:uniform-approximate-right-inverse}
\resultmark{Proposition}{Uniform approximate right inverse}
There is a linear $J_{\ast}:Y\to X\times Z$ such
that
\[
  \| J_{\ast}\|\le C_J,\qquad E_{\ast}=\AAop J_{\ast}-\Id,\qquad\| E_{\ast}\|_{Y\to Y}\lesssim|\log\lambda|^{-1}+s^{3/16}_{+} .\tag{8.6}\label{eq:8.6}
\]
The same choices work on primed spaces and agree on their common domain.
\end{proposition}
\begin{proof}
Use the linear map of Lemma~\ref{res:glue-error}. Its norm bound follows from Lemmas~\ref{res:outer} and~\ref{res:assembly}. Bounded overlap from Lemma~\ref{res:packing} permits summation of the table on each chart before taking the supremum. By \eqref{eq:2.7}, $P_jL_j+B/P+BL\lesssim s_+^{3/16}$. For the last row,
\[
 (a/B^2)^{\gamma_\ast}\lesssim s^{(N-19/4)\gamma_\ast}\le s_+^{3/16}
\]
since $(N-19/4)\gamma_\ast>3/16$. This proves \eqref{eq:8.6}. Lowering $\alpha$ reduces the enlargement losses. The fixed Fourier interpolation and uniqueness of the frozen solutions give agreement on the common domain.
\end{proof}

\Needspace{4\baselineskip}
\begin{corollary}[An exact right inverse]\label{res:neumann}
\resultmark{Corollary}{An exact right inverse}
If $\|E_\ast\|\le1/2$, then $J_\ast(\Id+E_\ast)^{-1}$ is a right inverse of $\AAop$ with norm at most $2C_J$.
\end{corollary}
\begin{proof}
The finite geometric sum gives
\[
  \AAop J_{\ast}\sum^m_{k=0}(-E_{\ast})^k=\Id-(-E_{\ast})^{m+1}.
\]
The right side tends to $\Id$ in operator norm when $\| E_{\ast}\|<1$. The Neumann series has norm at most $\sum_{k\ge0}2^{-k}=2$, hence the right inverse has norm at most $2C_J$.
\end{proof}

\Needspace{9\baselineskip}
\section{Nonlinear estimates at the limiting exponents}\label{sec:9}
We estimate the remainder $\RR(h,e)$ from \eqref{eq:5.3} and its variation with respect to both arguments. At
$N=6$ it is important to retain the dependence on $r/a$ until after division by the source weight. We
first treat the background $G(e)$ and then introduce the metric perturbation $h$ in Proposition~\ref{res:nonlinear-estimate}.

Work on $\| h\|_X+\|e\|_Z\le1$. On $a\le r\le4B$ put
\[
  b=rL,\quad c_1=b\Theta,\quad T_r=s^{-\kappa}(r/a)^{1+\alpha},\quad\mathfrak{t}=r^2\Theta T_r,\quad u_0=(a/r)^4,\quad d=r/B.\tag{9.1}\label{eq:9.1}
\]
Here $c_1$ is unrelated to projection. Since $(r/a)^{\alpha}\lesssim s^{-\kappa}$,
\[
  b\lesssim s^{3/8},\quad c_1\lesssim bs^{1/4},\quad\mathfrak{t}\lesssim r^3s^{\nu-2\kappa}a^{-3}\lesssim s^{3g_{\ast}+\nu-2\kappa-3(N+1/2)}=s^{3/4}.\tag{9.2}\label{eq:9.2}
\]
The two potentially expensive factors are $a^{-1}$ and $r/a$. In the last estimate of \eqref{eq:9.2} we used
\[
  r^2\frac{s^{\nu}}{a^2}s^{-\kappa}(r/a)^{1+\alpha}\le Cr^3s^{\nu-2\kappa}a^{-3},\qquad3\cdot\frac{19}{8}-\frac{19}{4}-\frac{1}{8}-\frac{3}{2}=\frac{3}{4}.
\]
In particular $T_r$ need not be bounded. We keep its prefactor whenever a second derivative of the
actual parameter appears. The quantity $b$ measures one derivative of the smooth reference on the
observation scale. The loss in differentiating the smoothed perturbation is governed instead by $d$.

For two distinct inputs join them by an affine segment indexed by $\ell\in[0,1]$. Put $M= \|\dot{h}\|_X+\|\dot{e}\|_Z$, a dot denoting the segment derivative, and
\[
  |F|^{\dagger}=\sup_{\ell} (\| F_{\ell}\|_{\ast}+M^{-1}\|\dot{F}_{\ell}\|_{\ast}),\qquad\| F\|_{\ast}=|F|_{1+\alpha;r}.
\]
For equal inputs keep the first term. Write $O^{\dagger}(q)$ for a bound $Cq$ in this norm. All weights and
input charts stay fixed. Hölder products give $|FG|^{\dagger}\lesssim|F|^{\dagger}|G|^{\dagger}$. For smooth functions of bounded
normalized variables use the chain rule and the integral of the differential to retain any small
difference. For inverses use $\frac{\dd}{\dd\ell}A^{-1}=-A^{-1}\dot A A^{-1}$ on a uniformly positive range.
\step{Composition in the segment norm}
For the parabolic gradient quotient use
\[
  \nabla(fg)(X)-\nabla(fg)(Y)=g(X)(\nabla f(X)-\nabla f(Y))+\nabla f(Y)(g(X)-g(Y))+(f\leftrightarrow g).
\]
Here the last symbol means the two terms with $f,g$ interchanged. The order-zero parabolic $\alpha$
quotient is controlled by the spatial gradient and the pure time quotient. For the time quotient of
the product itself use the two-term difference formula at fixed spatial position. In central units
these estimates have no radius factor. Differentiating the product along the segment proves the
stated rule also for the normalized variation.

If $X_0$ is independent of $\ell$ and $X-X_0=O^{\dagger}(\varepsilon_0)$, write
\[
  H(X)-H(X_0)=\int^1_0DH(X_0+\theta(X-X_0))(X-X_0)\dd\theta.
\]
On a compact neighborhood where the derivatives of $H$ through order three are bounded, the
integrand and its normalized variation are $O(\varepsilon_0)$ in the local norm. In the few applications to
derivatives of $H$ we take correspondingly higher finite derivatives of the smooth coefficient function.
This argument requires control of the variation of each argument. A small range of values alone
would give no such conclusion.
\Needspace{8\baselineskip}
\subsection{The unsmoothed parameter and one variation}\label{sec:9.1}

\Needspace{4\baselineskip}
\begin{lemma}[Order of the unsmoothed parameter]\label{res:order-of-the-unsmoothed-parameter}
\resultmark{Lemma}{Order of the unsmoothed parameter}
The unsmoothed perturbation $d_1$ in \eqref{eq:5.3}
occurs through parabolic order at most two, including both cutoff regions. A scaled $1+\alpha$ estimate
therefore needs at most order $3+\alpha$ of $v$.
\end{lemma}
\begin{proof}
Let $E_i$ be vertical coordinate vectors, $E_5=\partial_z+A$ and $D_t=\partial_t+C$. If $[E_a,E_b]=f^d_{ab}E_d$
and $\Gamma_{abc}=g(\nabla_{E_a}E_b,E_c)$, then
\begin{gather*}
  2\Gamma_{abc}=E_ag_{bc}+E_bg_{ac}-E_cg_{ab}-g_{ad}f^d_{bc}+g_{bd}f^d_{ca}+g_{cd}f^d_{ab},\\
  R^d_{cab}=E_a\Gamma^d_{bc}-E_b\Gamma^d_{ac}+\Gamma^k_{bc}\Gamma^d_{ak}-\Gamma^k_{ac}\Gamma^d_{bk}-f^k_{ab}\Gamma^d_{kc}.
\end{gather*}
The only new spatial brackets are $[E_i,E_5]=\partial_iA$. On a scalar $f$,
\[
  E^2_5f=f_{zz}+2A^if_{zi}+A^iA^jf_{ij}+(\partial_zA^j+A^i\partial_iA^j)f_j.
\]
Hence the highest derivatives of $A$ are $\partial_z\partial_iA$ or two vertical derivatives. The DeTurck field uses a
connection difference differentiated once. The time part is
\[
  (\LL_{D_t}g)_{ab}=D_tg_{ab}-g([D_t,E_a],E_b)-g(E_a,[D_t,E_b]).\tag{9.3}\label{eq:9.3}
\]
Here $[D_t,E_i]=-\partial_iC$. In \eqref{eq:3.5} the coefficients of $V_2$ are constant on its orbits, so $[C,A]=0$.
Combining the two base derivatives before estimating gives
\[
  [D_t,E_5]=((\partial_t\lambda_1)\theta_z-(\partial_z\lambda_1)\theta_t)V_2.
\]
Both mixed derivatives of $\theta$ and both of $\Phi$ cancel by commutation in distributions and continuity.
At the bolt use Lemma~\ref{res:lifts}. In the lifted metric the map of Section~\ref{sec:3} occurs via values and vertical
derivatives only, and $h$ has fixed argument. Thus the unsmoothed base derivatives stop at
$(d_1)_{zz},(d_1)_t$. This is the reason for combining the bracket before taking a norm.
\step{Derivative orders in coordinates}
Let $S$ denote the change from lifted arguments to coordinate
arguments, with columns $E_a$. Then a lifted tensor $h$ has ordinary components
\[
  h^c_{ij}=h_{ij},\qquad h^c_{i5}=h_{i5}-h_{ij}A^j,\qquad h^c_{55}=h_{55}-2h_{i5}A^i+h_{ij}A^iA^j.
\]
Differentiating $h^c_{55}$ twice in $z$ separately would expose $\partial^2_zA$. The curvature formula instead uses
one derivative of a connection in the $E$ frame. In that frame $\Gamma$ depends on $Eg$ and $\partial_iA$, so $E\Gamma$
involves $EEg$ and $E\partial_iA$. These contain $\partial_zA$ and $\partial_z\partial_iA$ but never $\partial^2_zA$. For time differentiation,
writing $A=\mathfrak{a}V_2$, $C=\mathfrak{c}V_2$ on the punctured chart gives
\begin{gather*}
  \partial_t\mathfrak{a}-\partial_z\mathfrak{c}=(\partial_t\lambda_1)\theta_z-(\partial_z\lambda_1)\theta_t\\
  +\lambda_1(\theta_{zt}-\theta_{tz})-(\Phi_{zt}-\Phi_{tz}).
\end{gather*}
The last line is zero even where the cutoff in $\Phi$ changes. This cancellation eliminates the need for
an order $1+\alpha$ estimate on a third-order derivative.
\end{proof}

\Needspace{4\baselineskip}
\begin{lemma}[Stability of the parameter bounds under one variation]\label{res:variation}
\resultmark{Lemma}{Stability of the parameter bounds under one variation}
On the affine segment in the unit ball, \eqref{eq:6.6}--\eqref{eq:6.9} hold with the local norm replaced by $|\cdot|^\dagger$. In particular the variation of the smoothing error has the same power of $B$ as its value.
\end{lemma}
\begin{proof}
The maps $e\mapsto v,\widetilde{v},d_v$ are linear with fixed interpolation,
extension and smoothing. Consequently their estimates hold also for dotted versions divided
by $M$. For $f=v/\zeta_0$, Lemma~\ref{res:enlargement-and-time-differences} gives $|f|^{\dagger}\lesssim\Theta$, $|f_z|^{\dagger}\lesssim\Theta L$, $|(f_{zz},f_t)|^{\dagger}\lesssim\Theta(L^2+T_r)$. Apply
$\dot{d}_1=\dot{f}/(1+f)$ and the displayed identities of Lemma~\ref{res:smoothing-and-logarithmic-derivatives}. In the hatted quotient divide numerator
and denominator by $\zeta_0$. At scale $B$ the same smooth bounds apply to the variations. This proves
\eqref{eq:6.6}--\eqref{eq:6.9} with $|\cdot|^{\dagger}$, retaining $B^2$ in the value error.

For example, put $D=1+f$ just in the next display. The two most demanding differentiated
quotients are
\begin{gather*}
  \dot{d}_{1,zz}=D^{-1}\dot{f}_{zz}-D^{-2}\dot{f}f_{zz}-2D^{-2}f_z\dot{f}_z+2D^{-3}\dot{f}f^2_z,\\
  \dot{d}_{1,t}=D^{-1}\dot{f}_t-D^{-2}\dot{f}f_t.
\end{gather*}
After division by $M$ the first row costs at most $C(\Theta(L^2+T_r)+\Theta^2(L^2+T_r)+\Theta^2L^2+\Theta^3L^2)$.
In the smoothed-minus-actual difference it is useful to set $\widehat{Z}=\widehat{p}+\ii\widehat{w}$. Differentiating the exact
quotient in Lemma~\ref{res:smoothing-and-logarithmic-derivatives} gives
\[
  \frac{\partial_z\dot{d}_v-\dot{\widehat{Z}}d_v-\widehat{Z}\dot{d}_v}{\zeta}-\frac{(\partial_zd_v-\widehat{Z}d_v)\dot{v}}{\zeta^2}.
\]
After division by $M$ the terms have combined bound $C\Theta s^{-2\kappa}(B+\Theta LB^2+LB^2)(1+\Theta)$. Thus a
coefficient containing $L$ always has two powers of $B$ available. This proves the same small power
for differences as for the residual itself.
\end{proof}

\Needspace{8\baselineskip}
\subsection{Derivatives of the correction}\label{sec:9.2}
Write $P'=(p,w)$, $\widehat{P}=(\widehat{p},\widehat{w})$ here. On fixed disk charts $m/a^2$ stays in a compact positive interval.
On the end $g_m-g_{\mathrm{fl}}$, $O_i$ and $V_0/r^2$ have size $O(u_0)$ through any fixed number of scaled vertical and
logarithmic modulus derivatives. In fact $m^2/R^4\asymp u_0$ and $\partial_{\log m}u=2u(1-u)$. Use the smooth
combinations involving $\chi$ at the bolt. The angular pullback is trivial through $a$. At $\rho\asymp a$ its
vertical Jacobian and inverse differ from the identity by $O^{\dagger}(\Theta)$ in normalized charts. Farther out
a pure rotation preserves the Euclidean term. Thus these profile bounds survive pullback.

\Needspace{4\baselineskip}
\begin{lemma}[Differentiating the correction]\label{res:differentiating-the-correction}
\resultmark{Lemma}{Differentiating the correction}
The scaled inputs obey
\begin{gather*}
  |rP'|^{\dagger}+|r\widehat{P}|^{\dagger}\lesssim b,\qquad|r^2(p_z,w_z,q,\omega)|^{\dagger}\lesssim b^2+\mathfrak{t},\\
  |r^{1+j}\partial^{[j]}\widehat{P}|^{\dagger}\lesssim b^{1+j}+c_1d^j (j=1,2).\tag{9.4}\label{eq:9.4}
\end{gather*}
For $H=H_2(\widehat{P})$ let $J_1$ denote its scaled first axial derivative and $J_2$ its scaled second axial or first
time derivative, using vertical Lie derivatives and scalar derivatives of $H_{55}$, with the horizontal
commutator separate. Then
\begin{gather*}
  |H|^{\dagger}\lesssim A'_0=u_0b^2,\quad|J_1|^{\dagger}\lesssim A'_1=u_0(b^3+bc_1d),\\
  |J_2|^{\dagger}\lesssim A'_2=u_0(b^4+b^2\mathfrak{t}+bc_1d).\tag{9.5}\label{eq:9.5}
\end{gather*}
The last estimates allow any fixed number of additional scaled vertical derivatives.
\end{lemma}
\begin{proof}
Lemma~\ref{res:variation} gives \eqref{eq:6.8}--\eqref{eq:6.9} in $r$ units, with $r^2\Theta L^2\lesssim b^2$. Factor each term of \eqref{eq:4.4}
into a profile of size $u_0$ and two factors $r\widehat{P}$. A first derivative of a profile costs $b$ relative to its size
and a second costs $b^2+\mathfrak{t}$, by the explicit lifts in actual angles. The first product derivative costs
$Cu_0(b^3+b(b^2+c_1d))$. The second is bounded by $Cu_0$ times
\[
  b^2(b^2+\mathfrak{t})+b(b^3+c_1d^2)+(b^2+c_1d)^2+b^2(b^2+c_1d).
\]
These terms differentiate the profile twice, one factor twice, both factors once, or the profile and
one factor. The time derivative needs only the first two cases. Use $d\le4$, $c_1\lesssim b\ll1$. The
calculation is tensorial before pullback, so differentiating an unknown coordinate transport is
unnecessary.
\step{Reduction of the products}
The individual estimates used here are
\begin{gather*}
  bc_1d^2\le4bc_1d,\qquad(c_1d)^2\le4\Theta bc_1d,\\
  b^2c_1d\le bbc_1d,\qquad b^2(b^2+\mathfrak{t})=b^4+b^2\mathfrak{t}.
\end{gather*}
The term $c_1d$ in the first derivative of $r\widehat{P}$ follows from $r^2\Theta LB^{-1}=b\Theta d$. The analogous second
derivative gives $c_1d^2$. To justify the profile estimates explicitly on the end, write a profile with
decay as $uF(m/R^2,\rho/r,\Omega)$ in an annular chart with bounded smooth $F$. The derivative of $u$ in
central axial units is $2rpu(1-u)$. A second axial derivative contains factors $r^2p_z$ or $(rp)^2$ and a
time derivative contains $r^2q$. The angular Lie derivatives have the same costs because they act by
smooth vector fields with coefficients $rw$ and $r^2\omega$ in the scaled chart. At the bolt use the disk
expressions with $m/a^2$ in a compact positive interval and $u_0\asymp1$. The same calculations can be
performed after any fixed number of vertical derivatives.
\end{proof}

\Needspace{8\baselineskip}
\subsection{The three spatial Ricci blocks}\label{sec:9.3}

\Needspace{4\baselineskip}
\begin{lemma}[Spatial error]\label{res:spatial-error}
\resultmark{Lemma}{Spatial error}
In the uncut region put $E_{\mathrm{sp}}=2\Ric(G_0+H)-2\Ric(G_0)-\QQ(\widehat{P})$.
In lifted arguments,
\[
  |r^2(E_{\mathrm{sp}})_{5i}|^{\dagger}\lesssim A'_1,\qquad|r^2(E_{\mathrm{sp}})_{ij}|^{\dagger}+|r^2(E_{\mathrm{sp}})_{55}|^{\dagger}\lesssim A'_2.\tag{9.6}\label{eq:9.6}
\]
\end{lemma}

We first compute the three blocks with a variable lapse. This separates the terms that already occur in the product linearization from those carrying axial derivatives.
\Needspace{4\baselineskip}
\begin{lemma}[Ricci tensor with variable lapse]\label{res:lapse}
\resultmark{Lemma}{Ricci tensor with variable lapse}
In coordinates transported by $D_z$ let the metric be $\gamma+n^2\dd z^2$ with $n>0$. Put $K=(2n)^{-1}\DD\gamma$ and $\HH=\tr_\gamma K$. With index $5$ denoting the unnormalized lift, the Ricci tensor has blocks
\begin{gather*}
  \Ric_{ij}=\Ric(\gamma)_{ij}-n^{-1}\nabla^2_{ij}n-n^{-1}\DD K_{ij}-\HH K_{ij}+2K_{ik}K^k_j,\\
  \Ric_{5i}=n(\nabla^jK_{ji}-\partial_i\HH),\tag{9.7}\label{eq:9.7}\\
  \Ric_{55}=-n\Delta_{\gamma}n-nD_z\HH-n^2|K|^2_{\gamma}.
\end{gather*}
\end{lemma}
\begin{proof}
Besides the slice connection the only possibly nonzero Christoffel symbols, up to symmetry, are
\[
  \Gamma^5_{ij}=-K_{ij}/n,\quad\Gamma^i_{5j}=nK^i_j,\quad\Gamma^5_{5i}=\partial_i\log n,\quad\Gamma^i_{55}=-n\nabla^in,\quad\Gamma^5_{55}=n^{-1}D_zn.
\]
In the first row the derivative of $-K_{ij}/n$ produces $(D_zn)K_{ij}/n^2$, canceled by the $\Gamma^5_{55}$ trace. In the
last row use $\DD\gamma^{-1}=-2n\gamma^{-1}K\gamma^{-1}$. The index 5 here is the unnormalized lift.
For details choose slice normal coordinates at the point of
the calculation. Put $n_i=\partial_in$, $\dot{n}_z=D_zn$ (the subscript here distinguishes this quantity from a
segment derivative). The two traces of the full connection are
\[
  \Gamma^a_{ai}=\Gamma(\gamma)^k_{ki}+n_i/n,\qquad\Gamma^a_{a5}=n\HH+\dot{n}_z/n.
\]
In the vertical equation, subtract $\Ric(\gamma)$. The derivative terms in these coordinates are $-\DD K_{ij}/n+ K_{ij}\dot{n}_z/n^2-n_{ij}/n+n_in_j/n^2$. The trace product contributes $-\HH K_{ij}-K_{ij}\dot{n}_z/n^2$. The reversed
connection product contributes $2K_{ik}K^k_j-n_in_j/n^2$. The two cancellations give the first row of
\eqref{eq:9.7}.
For $\Ric_{5i}$ one can use the derivative combination $\partial_a\Gamma^a_{5i}-\partial_i\Gamma^a_{5a}$. The terms in $\partial_i(\dot{n}_z/n)$ cancel.
Expanding the remaining derivatives of $nK^j_i$ and $n\HH$ leaves $n(\nabla_jK^j_i-\partial_i\HH)+n_jK^j_i-n_i\HH$. The
connection products contribute the opposite two gradient terms. For the axial row the derivative
terms are
\[
  -n\Delta_{\gamma}n-|\nabla n|^2-\dot{n}_z\HH-nD_z\HH.
\]
The trace product adds $-|\nabla n|^2+\dot{n}_z\HH+(\dot{n}_z/n)^2$ and the reversed product adds $-n^2|K|^2+2|\nabla n|^2- (\dot{n}_z/n)^2$. These identities are tensorial on the slice. Transported coordinates serve only to derive
them.
\end{proof}

\Needspace{4\baselineskip}
\begin{proof}[Proof of Lemma~\ref{res:spatial-error}]
At fixed time transport by $D_z$ for the identities only. Set $\gamma=g_m+H_{\mathrm{vert}}$, $n^2=1+H_{55}$,
$K=(2n)^{-1}\DD\gamma$ and $\HH=\tr_{\gamma}K$. Use Lemma~\ref{res:lapse} for the three blocks.
\step{Terms independent of $K$}
Write $\xi_2=H_{55}$. The expansion $n=1+\xi_2/2+O^{\dagger}((A'_0)^2)$ holds through
scaled vertical derivatives. The linear contributions to twice the diagonal Ricci blocks are
\[
  2D\Ric_{g_m}[H_{\mathrm{vert}}]-\nabla^2_{g_m}\xi_2,\qquad-\Delta_{g_m}\xi_2.
\]
By Lemma~\ref{res:slice-correction}, $\BB_{g_m}H_{\mathrm{vert}}=\dd_{\mathrm{vert}}\xi_2/2$. Thus the Bianchi Lie derivative equals the displayed Hessian,
leaving precisely $\QQ(\widehat{P})$. Every remaining term contains two factors of $H$ or its vertical derivatives
after using $\gamma^{-1}-g^{-1}_m =-\gamma^{-1}H_{\mathrm{vert}}g^{-1}_m$. Their scaled cost is $O^{\dagger}((A'_0)^2)$.

For the error claim, let $P_v=H_{\mathrm{vert}}$ and write $\nabla^m$ for the slice connection. The tensor
$D_{\gamma}=\nabla^{\gamma}-\nabla^m$ is the contraction of $\gamma^{-1}/2$ with the two symmetrized derivatives of $P_v$ minus its
remaining derivative. In scaled units,
\[
  r|D_{\gamma}|^{\dagger}+r^2|\nabla^mD_{\gamma}|^{\dagger}\lesssim A'_0,\qquad r^2|\nabla^m(D_{\gamma}-D^{\mathrm{lin}}_{\gamma})|^{\dagger}\lesssim(A'_0)^2,
\]
where $D^{\mathrm{lin}}_{\gamma}$ uses $g^{-1}_m$ in place of $\gamma^{-1}$. This follows by the inverse difference and one more product
derivative. The quadratic curvature term $D_{\gamma}D_{\gamma}$ has the latter bound as well. For $\nabla^2_{\gamma}n$ the
connection error is $D_{\gamma}\dd n$, and for $\Delta_{\gamma}n$ there is also one inverse difference times the Hessian. The
second derivative of $n-1-\xi_2/2$ contains $\xi_2\nabla^2\xi_2$ or $\dd\xi_2\otimes\dd\xi_2$ with bounded coefficients. These
exhaust the vertical nonlinear terms.
Terms containing $K$. The uncorrected $K^0$ satisfies $|rK^0|^{\dagger}\lesssim u_0b$ and $|r^2\DD K^0|^{\dagger}\lesssim u_0(b^2+\mathfrak{t})$. Use
the exact differences
\begin{gather*}
  K-K^0=(n^{-1}-1)K^0+(2n)^{-1}\DD H_{\mathrm{vert}},\\
  \HH=\tr_{\gamma}(K-K^0)+\langle\gamma^{-1}-g^{-1}_m,K^0\rangle.
\end{gather*}
The bounds for $n^{-1}-1$ and its two scaled derivatives are $CA'_0,CA'_1,C(A'_2+(A'_1)^2)$. Differentiating
the inverse difference once costs $C(A'_1+A'_0u_0b)$. Product differentiation therefore gives
\begin{gather*}
  |r(K-K^0)|^{\dagger}+|r\HH|^{\dagger}\lesssim A'_1+A'_0u_0b\lesssim A'_1,\\
  |r^2\DD(K-K^0)|^{\dagger}+|r^2D_z\HH|^{\dagger}\lesssim A'_2+A'_1(u_0b+A'_1)+A'_0u_0(b^2+\mathfrak{t})\lesssim A'_2.
\end{gather*}
The first line permits a vertical derivative. In the mixed equation the change in connection times
$K^0$ costs $CA'_0u_0b$, and $\operatorname{div}_{g_m}K^0=0$. The diagonal prefactor changes cost $CA'_0u_0(b^2+\mathfrak{t})$ and
quadratic changes at most $C(A'_1u_0b+(A'_1)^2+A'_0(u_0b)^2)$. These and $(A'_0)^2$ are bounded by $CA'_2$
by \eqref{eq:9.2}. All norms are taken back in the fixed charts. In more detail, the trace derivative contains
\[
  \tr_{\gamma}\DD(K-K^0)+(\DD\gamma^{-1}):(K-K^0)+(\gamma^{-1}-g^{-1}_m):\DD K^0+\DD(\gamma^{-1}-g^{-1}_m):K^0,
\]
where the colon denotes full contraction. This keeps the cancellation $\tr_{g_m}K^0=0$ after differentiation.
The size comparisons used to finish the proof are
\[
  (A'_0)^2\le u_0b^4,\quad A'_0u_0b\le u_0b^3,\quad bA'_1\lesssim A'_2,\qquad(A'_1)^2\lesssim A'_2.
\]
For the last one expand the square, use $u_0\le1$, $b\le1$, and $bc_1d\lesssim b^2$. The mixed equation thus
has a term of size $u_0b^3$ even when all diagonal errors are smaller. This is why a cubic estimate is
needed.
\end{proof}

\Needspace{8\baselineskip}
\subsection{Residual before division by the weight}\label{sec:9.4}
Extend $\OO_{\zeta}$ by zero on the mixed and axial components. Let $\BB_t$ have only mixed
components, given by $(\BB_t)_{5i}=-g_m([D_t,D_z],E_i)$.

\Needspace{4\baselineskip}
\begin{lemma}[Spatial and evolution errors in the core]\label{res:core-error}
\resultmark{Lemma}{Spatial and evolution errors in the core}
On $\rho\le B/2$ the following two identities hold in the same lifted frame.
\begin{gather*}
  2\Ric(G(e))+\OO_{\zeta}(\zeta_{zz}/\zeta)=E_{\mathrm{sp}}+\QQ(\widehat{P})-\QQ(P'),\\
  \NN(e,0)-K_{\zeta}e=E_{\mathrm{sp}}+\QQ(\widehat{P})-\QQ(P')+\BB_t+\LL_{D_t}H.
\end{gather*}
Their right sides satisfy \eqref{eq:9.8}, and replacing $K_\zeta$ by $K_0$ costs at most the quantity in \eqref{eq:9.9}.
\end{lemma}
\begin{proof}
For the first identity insert \eqref{eq:4.3} in the definition of $E_{\mathrm{sp}}$ in Lemma~\ref{res:spatial-error}. For the second, add the Lie derivative of $G_0+H$ and use $\WW(e,0)=0$. The vertical part of $\LL_{D_t}G_0$ combines with $-\OO_\zeta(\zeta_{zz}/\zeta)$ to give $K_\zeta e$. Its mixed part equals $\BB_t$ by \eqref{eq:3.4}.
The Lie derivative in the last term includes the bracket acting on the arguments of $H$. On
the mixed component its size after scaling is at most $CA'_0u_0b(b^2+\mathfrak{t})$. Indeed the length of the
normalized bracket is bounded by
\[
  r^2|[D_t,D_z]|\lesssim u_0((r^2|q|)(r|w|)+(r|p|)(r^2|\omega|)),
\]
which gives $r^2|[D_t,D_z]|\lesssim u_0b(b^2+\mathfrak{t})$. Here the length of $Z_m$ is at most $Cr$. The same product
estimates apply to the scaled derivatives and the normalized first variation.

Polarization and \eqref{eq:6.7} give $|\QQ(\widehat{P})-\QQ(P')|^{\dagger}\lesssim u_0L\Theta s^{g_{\ast}-2\kappa}$. For the spatial tensor combine \eqref{eq:4.3}
and Lemma~\ref{res:spatial-error}. For the equation add the vertical time term and \eqref{eq:3.4}, whose mixed contribution
costs $Cu_0b(b^2+\mathfrak{t})$ in scaled units since $Z_m/r$ is bounded. Time derivatives of $H$ cost $CA'_2$ plus
products with the commutator. As $\WW(e,0)=0$, on $\rho\le B/2$ this yields
\begin{gather*}
  r^2|\NN(e,0)-K_{\zeta}e|^{\dagger}+r^2|2\Ric(G(e))+\OO_{\zeta}(\zeta_{zz}/\zeta)|^{\dagger}\\
  \lesssim u_0(b^3+b\mathfrak{t}+bc_1d+r^2L\Theta s^{g_{\ast}-2\kappa}).\tag{9.8}\label{eq:9.8}
\end{gather*}
The spatial estimate used no time cancellation. On this core $K_{\zeta}-K_0$ has coefficient cost $C\Theta u_0/a^2$
by $\zeta_0/\zeta-1=O^{\dagger}(\Theta)$ and the pulled-back profiles. Lemma~\ref{res:change-of-scale}, including the normalized source
variation, gives
\[
  r^2|(K_{\zeta}-K_0)e|^{\dagger}\lesssim W\Theta(a/r)^{\gamma_{\ast}}.\tag{9.9}\label{eq:9.9}
\]
\end{proof}

\Needspace{8\baselineskip}
\subsection{The endpoint inequalities}\label{sec:9.5}

\Needspace{4\baselineskip}
\begin{lemma}[Endpoint powers]\label{res:endpoint-powers}
\resultmark{Lemma}{Endpoint powers}
After division by $W$ the four terms of \eqref{eq:9.8} are bounded
respectively by constants times
\[
  s^{1/4},\qquad s^{3N/4-37/32},\qquad s^{N-47/8},\qquad s^{1/4}.
\]
\end{lemma}
\begin{proof}
Use $W\asymp s^{\beta}r^{-\sigma}$, $L=s^{2N-1}/a^2$ and $T_r\lesssim s^{-2\kappa}r/a$. The first term is $(a/r)^{1-\sigma}a^3L^3/U$ up
to constants, so \eqref{eq:2.10} applies. The second has positive radial power and uses $r\le4B$. The other
two use $r\ge a$. Before inserting $a\gtrsim s^{N+1/2}$ we obtain
\begin{gather*}
  \frac{u_0b\mathfrak{t}}{W}\lesssim s^{2N-1+\nu-\beta-2\kappa}a^{-1}r^{\sigma}\lesssim s^{2N-1+\nu-\beta-2\kappa+\sigma g_{\ast}}a^{-1},\\
  \frac{u_0bc_1d}{W}\lesssim s^{4N-2+\nu-\beta-g_{\ast}}a^{-2}r^{-1+\sigma}\le s^{4N-2+\nu-\beta-g_{\ast}}a^{-3+\sigma},\\
  \frac{u_0r^2L\Theta s^{g_{\ast}-2\kappa}}{W}\lesssim s^{2N-1+\nu-\beta+g_{\ast}-2\kappa}r^{-2+\sigma}\le s^{2N-1+\nu-\beta+g_{\ast}-2\kappa}a^{-2+\sigma}.
\end{gather*}
The respective powers become $3N/4-37/32$, $N-7/2-g_{\ast}$ and $g_{\ast}-2-2\kappa$ after using $\beta-\nu= \sigma(N+1/2)$. In particular the third term in \eqref{eq:9.8} limits the common gain to $1/8$ at $N=6$.
\step{Maximization in the radial variable}
Write $z_0=N+1/2$ only in this calculation. The radial
powers before maximization and the remaining powers of $a$ are as follows.
\begin{center}
\begin{tabular}{@{}lccc@{}}
\toprule
Factor after $u_0$ & Power of $r$ & Endpoint & Power of $a$ \\
\midrule
$b^3$ & $-1+\sigma$ & $a$ & $-3+\sigma$ \\
$b\mathfrak{t}$ & $\sigma$ & $4B$ & $-1$ \\
$bc_1d$ & $-1+\sigma$ & $a$ & $-3+\sigma$ \\
$r^2L\Theta s^{g_{\ast}-2\kappa}$ & $-2+\sigma$ & $a$ & $-2+\sigma$ \\
\bottomrule
\end{tabular}
\end{center}
All four final exponents of $a$ are negative. Substituting its lower bound, and only now collecting
powers of $s$, gives
\begin{gather*}
  6N-3-\beta-(3-\sigma)z_0=3N-\frac{9}{2}-\nu,\\
  2N-1-\sigma z_0-2\kappa+\sigma g_{\ast}-z_0=\frac{3}{4}N-\frac{37}{32},\\
  4N-2-\sigma z_0-g_{\ast}-(3-\sigma)z_0=N-\frac{7}{2}-g_{\ast},\\
  2N-1-\sigma z_0+g_{\ast}-2\kappa-(2-\sigma)z_0=g_{\ast}-2-2\kappa.
\end{gather*}
For example, allowing the smoothing exponent to vary while holding the other parameters fixed,
the last two inequalities require $2+2\kappa<g_{\ast}<N-7/2$. At $N=6$ this is $17/8<g_{\ast}<5/2$. The
annular calculation below gives the additional restriction $g_{\ast}<(4N-\beta)/(4-\sigma)$. These are checks
on the stated choices, without a claim of optimality.
\end{proof}

\Needspace{8\baselineskip}
\subsection{Estimates on the transition annulus}\label{sec:9.6}

\Needspace{4\baselineskip}
\begin{lemma}[Error on the transition annulus]\label{res:annulus}
\resultmark{Lemma}{Error on the transition annulus}
In exterior charts with $B/2\le\rho\le3B$, uniformly for one normalized variation,
\[
  r^2(|\Ric(G(e))|^{\dagger}+|\LL_{D_t}G(e)|^{\dagger})\lesssim u_0,\quad u_0/W\lesssim s^{4N-(4-\sigma)g_{\ast}-\beta}=s^{3N/4-137/32}.\tag{9.10}\label{eq:9.10}
\]
In particular the weighted exponent is positive even for $N=6$.
\end{lemma}
\begin{proof}
On $B/2\le\rho\le3B$ use exterior angles. The angular change acts only on the deviation from the
rotation-invariant Euclidean part. The correction costs $O^{\dagger}(u_0b^2)$, while $l-1=-u/(1+l)$ and its
scaled derivatives retain $u_0$. In particular the two extra commutator terms
\[
  \frac{1}{2}(\partial_t\xi)(l-1)\theta_z,\qquad-\frac{1}{2}(\partial_z\xi)(l-1)\theta_t
\]
carry this factor. Cutoff derivatives are bounded in scaled units. We subtract the flat expressions
of Lemma~\ref{res:order-of-the-unsmoothed-parameter} after localizing each coefficient.

To check that a moving cutoff retains the small factor, let $\upsilon=\rho/B$ and $T$ denote an uncut
tensor minus its flat part. At fixed vertical coordinates,
\begin{gather*}
  r\partial_z(\xi T)=\xi r\partial_zT-\xi'\upsilon(r\partial_z\log B)T,\\
  r^2\partial_{zz}(\xi T)=\xi r^2\partial_{zz}T+2\xi'(r\partial_z\upsilon)(r\partial_zT)+(\xi''(r\partial_z\upsilon)^2+\xi'r^2\partial_{zz}\upsilon)T.
\end{gather*}
Here $\xi,\xi',\xi''$ are evaluated at $\upsilon$. Every term contains $T$ or a derivative of $T$. The time derivative
obeys the same first product rule with $r^2\partial_t$ in place of $r\partial_z$. Vertical derivatives of $\xi$ may have
order one in scaled units. Each is still paired with a decaying quantity. Since $\ell$-variation does not
move $\upsilon$, the same conclusion holds after taking differences. The inequality $u_0/W\lesssim s^{-\beta}a^4B^{-4+\sigma}$
now uses the upper bound on $a$, yielding \eqref{eq:9.10}.
The cutoff kernel costs $C(a/B)^{\gamma_{\ast}}$ after weighting. Outside the transition the exterior background
is flat.
\end{proof}

\Needspace{4\baselineskip}
\begin{corollary}[The two weighted background estimates]\label{res:background}
\resultmark{Corollary}{The two weighted background estimates}
On the unit ball we have the global evolution bound and the spatial core bound
\begin{gather*}
  \sup\frac{r^2}{W}|\NN(e,0)-K_0e|^{\dagger}\lesssim s^{1/8}_{+},\tag{9.11}\label{eq:9.11}\\
  r^2|2\Ric(G(e))+\OO_{\zeta}(\zeta_{zz}/\zeta)|^{\dagger}\lesssim s^{1/8}W\qquad(\rho\le B/2).\tag{9.12}\label{eq:9.12}
\end{gather*}
\end{corollary}
\begin{proof}
In the core combine Lemma~\ref{res:core-error} with Lemma~\ref{res:endpoint-powers}. In \eqref{eq:9.9} use $\Theta\lesssim s^{1/4}$ and $a/r\le1$. On the annulus apply Lemma~\ref{res:annulus} and \eqref{eq:5.2}. The change of scale gives $(a/B)^{\gamma_\ast}\lesssim s^{(N-g_\ast)\gamma_\ast}$ with exponent greater than $1/8$. Outside the cutoff the background is flat. For pairs crossing the interface use the same estimates on overlapping enlargements, through $3B/4$ for the core and from $B/3$ for the annulus. The minimum exponent is $1/8$ at $N=6$ and at least $1/8$ for every $N\ge6$.
\end{proof}

\Needspace{6\baselineskip}\par The following table lists the exponents at $N=6$ in the order of \eqref{eq:9.8}.
\begin{center}
\begin{tabular}{@{}lccccccc@{}}
\toprule
Power of $s$ & $\Theta$ & $\mathfrak{t}$ & Term 1 & Term 2 & Term 3 & Term 4 & Annulus \\
\midrule
$N=6$ & $1/4$ & $3/4$ & $1/4$ & $107/32$ & $1/8$ & $1/4$ & $7/32$ \\
\bottomrule
\end{tabular}
\end{center}
\Needspace{8\baselineskip}
\subsection{The metric variable and the difference estimate}\label{sec:9.7}

\Needspace{4\baselineskip}
\begin{proposition}[Nonlinear estimate]\label{res:nonlinear-estimate}
\resultmark{Proposition}{Nonlinear estimate}
On the unit ball $\GG$ is positive for small $\lambda$. With the
product sum norm,
\begin{gather*}
  \|\PP_e-\PP\|_{X\to Y}\lesssim s^{1/4}_{+},\tag{9.13}\label{eq:9.13}\\
  \|\NN(e,h)-\NN(e,0)-\PP_eh\|_Y\lesssim(\sup W)\| h\|^2_X,\tag{9.14}\label{eq:9.14}\\
  \sup_{\| h\|_X+\|e\|_Z\le1}\|\RR(h,e)\|_Y\le C_Rs^{1/8}_{+}.\tag{9.15}\label{eq:9.15}
\end{gather*}
The Lipschitz estimate \eqref{eq:9.17} holds for every pair in this ball.
\end{proposition}
\begin{proof}
Lemma~\ref{res:linear} identifies the linear term $\PP_e h$. To estimate its coefficients in scaled charts, form the following list $\LL_e$.
\begin{enumerate}
\item The lifted background and inverse, with two spatial derivatives or one time derivative.
\item The spatial velocity $A$ through two vertical derivatives, and $\partial_zA$ through one vertical derivative.
\item The time velocity $C$, its first vertical derivatives and the combined bracket $[D_t,D_z]$.
\end{enumerate}
These entries are bounded in $|\cdot|^{\dagger}$. For the difference from the reference, the zeroth-order profiles
change by $O^{\dagger}(\Theta)$. For positive base derivatives use the bounds on both values and their normalized
variations in Lemma~\ref{res:differentiating-the-correction}. On $\rho\asymp a$, scaled vertical derivatives of $\eta(\rho/a)$ are bounded and scaled
base derivatives of order one and two cost $O(b)$ and $O(b^2)$. Thus the terms $-\Phi_z,-\Phi_t$ in the
scaled velocities cost $Cb,C(b^2+\mathfrak{t})$ including the required vertical derivatives. The bracket uses
Lemma~\ref{res:order-of-the-unsmoothed-parameter}. On the annulus use $u_0\lesssim s^{4(N-g_{\ast})}$ and outside there is no change. Consequently on
the core and then globally,
\[
  |\LL_e-\LL_0|^{\dagger}\lesssim\Theta+b+b^2+\mathfrak{t}+c_1\lesssim s^{1/4}_{+}\tag{9.16}\label{eq:9.16}
\]
with the annulus and exterior bounds understood separately. Uniform positivity follows by
comparison with the slice product or flat metric, since $|H|^{\dagger}\lesssim u_0b^2$ and $|h|_{3+\alpha;r}\le W$.

For example, on the support of $\eta'$ put $\upsilon_a=\rho/a$. Then
\[
  r\Phi_z=\frac{1}{2}\eta r\Im(d_1)_z-\frac{1}{2}\upsilon_a\eta'(r\partial_z\log a)\Im d_1.
\]
Taking another scaled derivative costs at most $C(\Theta b^2+\mathfrak{t}+b\Theta b+b^2\Theta)$. The time derivative costs
$C(\Theta b^2+\mathfrak{t})$. These bounds hold with vertical derivatives, since derivatives of $\upsilon_a$ are bounded on
this annulus. They also hold off it, where $\eta$ is constant. This gives the requisite estimates for the
angular change without differentiating any unknown tensor with respect to a parameter-dependent
argument.
\step{Dependence on the metric jet}
To see that no coefficient is missing, write $\nabla^0$ for the background connection, $D'=\nabla^{\GG}-\nabla^0$.
Then
\[
  (D')^k_{ij}=\frac{1}{2}\GG^{kl}(\nabla^0_ih_{jl}+\nabla^0_jh_{il}-\nabla^0_lh_{ij}),\qquad\WW^k=\GG^{ij}(D')^k_{ij}.
\]
The curvature difference uses antisymmetrized $\nabla^0D'$ and $D'D'$. Differentiating $\WW$ costs at most
one derivative of a background connection. The time term is linear in $h$ and uses the combined
bracket directly. Therefore $r^2\NN=\Psi(\LL_e,Jh)$ for a smooth finite-dimensional function of these
coefficients and the scaled jet $Jh$ through order two. Its required derivatives are uniformly bounded
on the allowed range. The jet has norm $\le CW\| h\|_X$ and $|Jh|^{\dagger}\lesssim W$.
\step{Taylor remainder and its variation}
Write $B_e=D_2\Psi(\LL_e,0)$. Smooth composition gives $|B_e-B_0|^{\dagger}\lesssim s^{1/4}_{+}$. The exact remainder
\[
  Q_e(h)=\int^1_0(1-v')D_{22}\Psi(\LL_e,v'Jh)[Jh,Jh]\dd v'
\]
has norm $\lesssim W^2\| h\|^2_X$. Its normalized variation costs $CW^2$ since a derivative hits one jet or the
coefficient. Now
\[
  r^2\RR(h,e)=r^2(\NN(e,0)-K_0e)+(B_e-B_0)Jh+Q_e(h).
\]
Divide by $W$, apply Corollary~\ref{res:background} and use $\sup W\lesssim s^{1/4}_{+}$. Integrating the variation on each fixed chart and
then taking the supremum gives the Lipschitz assertion in \eqref{eq:9.17}. For completeness, let $J=Jh$,
$A=\LL_e$ and $D^2_J\Psi$ denote differentiation in the second slot. Inside the integral for $Q_e$ the derivative
of its quadratic expression along the segment is
\begin{gather*}
  D_AD^2_J\Psi(A,v'J)[\dot{A},J,J]+v'D^3_J\Psi(A,v'J)[\dot{J},J,J]\\
  +2D^2_J\Psi(A,v'J)[\dot{J},J].
\end{gather*}
Use $\|\dot{A}\|_{\ast}\lesssim M$, $\|\dot{J}\|_{\ast}\lesssim WM$ and $\| J\|_{\ast}\lesssim W$. The three bounds are $CMW^2$, $CMW^3$, $CMW^2$,
respectively. The linear difference contributes
\[
  \|\dot{B}_eJ+(B_e-B_0)\dot{J}\|_{\ast}\lesssim MWs^{1/4}_{+}.
\]
The first term in the splitting of $r^2\RR$ contributes $CMWs^{1/8}_{+}$ by \eqref{eq:9.11}. For fixed chart and fixed
pair in a difference quotient, take the segment integral first. Each quotient is bounded by the
integral of the corresponding bounds. The supremum over all centers therefore gives
\[
  \|\RR(h_1,e_1)-\RR(h_2,e_2)\|_Y\le C_Ds^{1/8}_{+}(\| h_1-h_2\|_X+\| e_1-e_2\|_Z).\tag{9.17}\label{eq:9.17}
\]
All operators used to select the heat data were fixed before the segment was chosen. This avoids
any differentiability assumption on an inverse acting on a varying space.
\end{proof}

\Needspace{9\baselineskip}
\section{Existence and regularity of the Ricci flow}\label{sec:10}
There are two ways to reach the negative half-open interval. The first uses the equation on compact
time strips and a limit of solutions. It permits either a contraction or a compact fixed point
argument on each strip. The second defines the linear selections on the full interval and uses the
difference bound directly. Both yield a metric with a drift. The final change of gauge is common
to them.
\Needspace{8\baselineskip}
\subsection{Uniform solvability on truncated intervals}\label{sec:10.1}

\Needspace{4\baselineskip}
\begin{proposition}[Truncated equation]\label{res:truncated-equation}
\resultmark{Proposition}{Truncated equation}
A single $\lambda_0>0$ works for every $0<\varepsilon<t_0/4$. For
$0<\lambda<\lambda_0$ there is a solution of $\NN(e,h)=0$ on $I_{\varepsilon}$ with $\| h\|_X+\|e\|_Z\le1/2$.
\end{proposition}
\begin{proof}
Use $d_0=(2+2C_J)^{-1}$ and $\KK=\{ F\in Y:\| F\|_Y\le d_0\}$. For $(h,e)=J_{\ast}F$ we have $C_Jd_0<1/2$.
Set
\[
  \mathcal{T}(F)=F-\NN(e,h)=-E_{\ast}F-\RR(J_{\ast}F).
\]
As $s_{+}\lesssim\lambda^{1/N}$, choose $\lambda_0$ after all geometric smallness conditions so that
\[
  \| E_{\ast}\|\le1/4,\qquad C_Rs^{1/8}_{+} \le d_0/2,\qquad C_JC_Ds^{1/8}_{+} \le1/4.
\]
By \eqref{eq:8.6}, \eqref{eq:9.15} and \eqref{eq:9.17} the image has norm $\le3d_0/4$ and the Lipschitz constant is at most $1/2$.
Completeness gives a fixed point by iteration, which solves the equation by the defining identity.
Uniqueness refers only to $F$ for these auxiliary choices on this interval. For explicit bounds set
$F_0=0$, $F_{k+1}=\mathcal{T}(F_k)$. Invariance of the ball follows from
\[
  \|\mathcal{T}F\|_Y\le\frac{1}{4}\| F\|_Y+C_Rs^{1/8}_{+}.
\]
In the difference estimate the constant $C_J$ occurs only once, since the arguments of $\RR$ differ by
$J_{\ast}(F-G)$. Consequently
\begin{gather*}
  \| F_{k+1}-F_k\|_Y\le2^{-k}\|\RR(0,0)\|_Y,\\
  \| F_{\infty}-F_k\|_Y\le2^{1-k}C_Rs^{1/8}_{+},\qquad\| J_{\ast}F_{\infty}\|_{X\times Z}\le2C_JC_Rs^{1/8}_{+}.
\end{gather*}
The identity $\NN(e,h)=F+E_{\ast}F+\RR(J_{\ast}F)$ at $(h,e)=J_{\ast}F$ proves the equation at the limit. No
free initial condition for $h$ was prescribed. The exterior heat solver has already used this freedom.
Imposing zero data on the entire glued tensor would require another argument.
\end{proof}

\Needspace{4\baselineskip}
\begin{proof}[Alternative proof of Proposition~\ref{res:truncated-equation} by compactness]
Keep the first two smallness conditions in the preceding proof and omit the condition involving $C_D$. At
fixed $\lambda,\varepsilon$ the ball $\KK$ is compact in $Y'$ by Arzelà--Ascoli and interpolation, with closedness following
by lower semicontinuity of the strong seminorms on every chart. It is convex and nonempty.
Convergence in $Y'$ gives convergence under $J_{\ast}$ in $X'\times Z'$. All terminal heat integrals have elapsed
time at least $\varepsilon$ here, so the finite Fourier correction is continuous in the uniform norm. The
linear Cauchy estimate then gives convergence of $v$ in $C^{3+\alpha'}$. The smoothing kernel has positive
minimum scale, giving convergence of the smoothed functions in every fixed order. Lemma~\ref{res:order-of-the-unsmoothed-parameter}
and positivity give continuity of $\mathcal{T}$ in $Y'$. The Schauder fixed point theorem on $\KK$ proves the same
existence assertion without the variation estimate.

Here are the topological details of the compact argument. On a fixed strip there is a finite atlas
with positive lower scale. A bounded sequence in $\KK$ has a subsequence for which the functions and
all first spatial derivatives converge uniformly. For a difference $w$ of two members, interpolation
gives
\[
  [\nabla w]_{\alpha';\mathrm{par}}\le(2\|\nabla w\|_{\infty})^{1-\alpha'/\alpha}[\nabla w]^{\alpha'/\alpha}_{\alpha;\mathrm{par}}.
\]
The same estimate for $w$ in time uses the ratio $(1+\alpha')/(1+\alpha)$. This proves convergence in $Y'$.
On each fixed chart the supremum of each limiting quotient is at most the lower limit of the
suprema. Apply this to the finite sum defining the norm and then take the supremum over centers.
The limit belongs to $\KK$. The size bound and the first two choices of small constants make $\mathcal{T}$ a
self-map. The compactness just proved concerns the strong ball in the weaker topology. Uniform
compactness as $\varepsilon\to0$ is unnecessary.
\end{proof}

\Needspace{8\baselineskip}
\subsection{Terminal matching and removal of the cutoff}\label{sec:10.2}

\Needspace{4\baselineskip}
\begin{lemma}[Uniform decay of terminal moments]\label{res:tails}
\resultmark{Lemma}{Uniform decay of terminal moments}
Let $j_1=3N-3$, $\mu=\beta-\sigma$ and $j_0=\lfloor\mu\rfloor$. For unit data in the circle and exterior source norms, respectively, the absolute tails over $0<\tau<q'\le\min(t_0,1)$ are bounded by
\[
 C_j\lambda^{\nu/N}(q')^{1/8}\quad(j\le j_1),\qquad
 C_j\lambda^{\beta/N}(q')^{1/16}\quad(j\le j_0).
\]
The constants are independent of the upper time cutoff. These estimates also hold for the full half-open interval.
\end{lemma}
\begin{proof}
Use the flat torus heat kernels of Section~\ref{sec:6}. A terminal coefficient of the circle potential for
$0\le j\le j_1=3N-3$ is
\[
  J_j(e_{\varepsilon})=\int^{t_0}_0 \int_{S^1}\partial^j_zK^{(1)}_{\tau} (-z)e_{\varepsilon}(z,-\tau)\dd z\dd\tau.
\]
Here $\partial^j_zK^{(1)}_{\tau} (-z)$ means the derivative of the kernel in its argument evaluated at $-z$. Use the
zero extension for this integral. For $d_z=\operatorname{dist}(z,0)$ the Gaussian derivative bound and the source
estimate are
\[
  |\partial^j_zK^{(1)}_{\tau} (-z)|\lesssim_j\tau^{-(1+j)/2}e^{-d^2_z/(C_j\tau)},\qquad|e_{\varepsilon}|\lesssim\lambda^{\nu/N}(\sqrt{\tau}+d_z)^{\nu}.
\]
For $0<q'\le\min(t_0,1)$, scaling $z=\sqrt{\tau}w$ bounds the absolute tail by
\[
  C_j\lambda^{\nu/N}\int^{q'}_0 \tau^{(\nu-j)/2}\dd\tau\lesssim_j\lambda^{\nu/N}(q')^{(\nu+2-j)/2}\le C'_j\lambda^{\nu/N}(q')^{1/8}.\tag{10.a}\label{eq:10.a}
\]
The gap at $j_1$ is $1/4$. For the exterior source at a vertex the corresponding absolute tail for any
spatial multi-index of order $j\le j_0$ is
\[
  C_j\lambda^{\beta/N}\int^{q'}_0 \tau^{(\beta-2-\sigma-j)/2}\dd\tau\lesssim_j\lambda^{\beta/N}(q')^{(\mu-j)/2}.\tag{10.b}\label{eq:10.b}
\]
Indeed the five-dimensional kernel costs $\tau^{-(5+j)/2}$, the volume gives $\tau^{5/2}$, and $|w_{\mathrm{vert}}|^{-2-\sigma}$ is
integrable in four transverse dimensions. Other axes are exponentially suppressed against bounded
spatial mass. The fractional part of $\mu$ is at least $1/8$, so the uniform worst exponent here is $1/16$,
distinct from the circle exponent. These coefficients are defined by moments. Smooth terminal
extension is unnecessary.
\step{Absolute convergence of the moments}
For a vertex $(x_b,0)$ write $X=(x-x_b,z)$ in a disjoint
Euclidean neighborhood, $\omega=X/\sqrt{\tau}$ and $\omega'=(x-x_b)/\sqrt{\tau}$. The exterior moment of order $j$ is
the convolution with $D^IK^{(5)}_{\tau} (-X)$ at this vertex, where $|I|=j$. An upper bound for its absolute
spatial integral at time $-\tau$ is
\[
  C\lambda^{\beta/N}\tau^{(\beta-2-\sigma-j)/2}\int_{\R^5}e^{-|\omega|^2/C}(1+|\omega|)^{\beta}|\omega'|^{-2-\sigma}\dd\omega.
\]
The integral near $\omega'=0$ is bounded by a constant times $\int^1_0v^{1-\sigma}\dd v$, and its complement has an
integrable Gaussian majorant. Outside the chosen neighborhood the heat kernel derivative is
$O_M(\tau^M)$ for every fixed $M$ and the forcing has uniformly bounded spatial mass. For the circle the
corresponding integral contains only $e^{-w^2/C}(1+|w|)^{\nu}$. Integrating the powers of $\tau$ yields \eqref{eq:10.a}
and \eqref{eq:10.b}. The estimates justify summing the dyadic moments by absolute convergence, also for
a source on the full interval.
\end{proof}

At $N=6$ one has $\nu=53/4$, $j_1=15$, $\mu=117/8$ and $j_0=14$. The circle tail then has power
$1/8$ and the exterior tail has power $5/16$. The smaller uniform exterior power $1/16$ is needed when
$N$ varies. For instance $N=8$ gives $\mu=169/8$.

\Needspace{4\baselineskip}
\begin{corollary}[Limit with matched initial data]\label{res:limit-with-matched-initial-data}
\resultmark{Corollary}{Limit with matched initial data}
For fixed $\lambda$ as above there are $h,e,v$ on $[-t_0,0)$ satisfying $\NN(e,h)=0$, $v_t-v_{zz}=e$
and the same local weighted bounds. The limiting initial correction is selected by the moments of $e$.
\end{corollary}
\begin{proof}
Choose $\varepsilon_i\downarrow0$. On every compact strip $[-t_0,T']$, $T'<0$, all reference scales have positive
minima. The ordinary parabolic bounds for $h_i,e_i,v_i$ have orders $3+\alpha,1+\alpha,3+\alpha$ by \eqref{eq:5.1} and
\eqref{eq:6.3}--\eqref{eq:6.4}. Extract a diagonal subsequence with $\alpha'$ in place of $\alpha$ and retain strong bounds by
lower semicontinuity. For fixed $q'>0$ the moments over $[q',t_0]$ converge by uniform convergence.
The two remaining tails have combined size $\le2C_j\lambda^{\nu/N}(q')^{1/8}$ by \eqref{eq:10.a} in Lemma~\ref{res:tails}. Let $q'\downarrow0$ to identify all
circle moments. If $\mathcal{I}$ is the fixed interpolation map, the initial data converge in every spatial norm
to
\[
  -e^{-t_0\partial^2_z}\mathcal{I}((J_j(e))_{j\le j_1}),
\]
since the backward multipliers are bounded on the fixed frequency set. Forward uniqueness
identifies $v$. On each compact strip the smoothing kernels have positive minimum scale. Include
the short initial extension interval in the compactness argument when needed. Differentiating the
kernel gives convergence of $\widetilde{v}_i$ in every fixed order. The component formulas of Lemma~\ref{res:order-of-the-unsmoothed-parameter} pass to
the limit. This argument requires no convergence of the coverings or right inverses. More explicitly,
on an individual compact cylinder every input to the connection formula converges in absolute
value with its required spatial derivatives. The $\partial_t$ derivatives of the lifted variables converge by
compactness in the lower parabolic class. In the time bracket use the combined expression in
Lemma~\ref{res:order-of-the-unsmoothed-parameter}. The bound below on the denominators on this strip lets one pass through matrix
inverses and the logarithm. This proves the equation as an identity of continuous components. A
further use of lower semicontinuity, now over all centers with $t<0$, gives the original weighted
bounds. Passing to the limit in the differential equation alone would leave the Fourier correction
undetermined. It is the moment estimate that fixes that correction.
\end{proof}

\Needspace{8\baselineskip}
\subsection{A direct construction on the half-open interval}\label{sec:10.3}
Assume the estimate \eqref{eq:9.17}. We give the construction without taking a limit of the nonlinear fixed
points. Let $I_0=[-t_0,0)$ and let $X_0,Y_0,Z_0$ be the spaces of locally regular sections with finite
norms \eqref{eq:5.1} over centers in $I_0$. All initial traces at $-t_0$ are included. We verify each domain issue
because the infimum of $a$ on $I_0$ is zero.

\Needspace{4\baselineskip}
\begin{lemma}[Completeness on the half-open interval]\label{res:complete}
\resultmark{Lemma}{Completeness on the half-open interval}
The invariant spaces $X_0,Y_0,Z_0$ are Banach spaces for the respective supremum norms in \eqref{eq:5.1}.
\end{lemma}
\begin{proof}
A Cauchy sequence $F_k$ in $Y_0$ is Cauchy in the ordinary parabolic
norm on each compact strip. The limits agree by uniqueness on overlaps. If $\| F_k-F_l\|_{Y_0}\le\eta$ for
all $k,l\ge k_0$, fix $k$ and a cylinder centered at any $t<0$. This entire backward cylinder is contained
in a compact strip. Thus
\[
  \frac{r^2}{W}|F_k-F|_{1+\alpha;r}=\lim_{l\to\infty}\frac{r^2}{W}|F_k-F_l|_{1+\alpha;r}\le\eta.
\]
Now take the supremum. This proves convergence in $Y_0$. The argument with the other weights
proves completeness of $X_0$ and $Z_0$. Invariance under the finite group is a closed condition.
\end{proof}

\Needspace{4\baselineskip}
\begin{lemma}[The two terminal selections on the full interval]\label{res:selection}
\resultmark{Lemma}{The two terminal selections on the full interval}
The linear solution operators of Propositions~\ref{res:exterior-heat-equation-with-terminal-matching} and~\ref{res:circle-heat-equation-with-terminal-matching} extend to $I_0$ with the same estimates. For restrictions of a fixed source, the selected solutions converge locally as $\varepsilon\downarrow0$.
\end{lemma}
\begin{proof}
For an input on $I_0$ define the two terminal arrays by the full
integrals of Lemma~\ref{res:tails}. Write $D(f)$ for the forward potential starting at $-t_0$ and $\mathcal{I}$
for the interpolation appropriate to that array. The selected solution is
\[
  \mathcal{S}(f)(t)=D(f)(t)-e^{t\Delta}\mathcal{I}(J(f)),\qquad t<0.
\]
The second operator acts on a fixed finite spectrum. If $f^{(\varepsilon)}$ is the same input restricted to a
shorter interval, then on $[-t_0,T']$ with $T'<-\varepsilon$, the two forward potentials agree. For every fixed
parabolic order $k$ the difference of the homogeneous terms there is bounded by
\[
  C_k|J(f^{(\varepsilon)})-J(f)|\lesssim_k\begin{cases}\lambda^{\nu/N}\varepsilon^{1/8}\|e\|_{Z_0},&\text{circle},\\ \lambda^{\beta/N}\varepsilon^{1/16}\|F\|_{Y_0},&\text{exterior}.\end{cases}
\]
This proves convergence in every fixed chart. Taking suprema after passage to the limit preserves
the constants of Section~\ref{sec:6}. The exterior datum needs to vanish on a tube of positive width only
on the individual compact strips. The limiting construction uses no fixed positive tube width at
time zero.
\end{proof}

\Needspace{4\baselineskip}
\begin{lemma}[Local finiteness and compatibility of the product problems]\label{res:compatibility}
\resultmark{Lemma}{Local finiteness and compatibility of the product problems}
There is a single locally finite cover of $I_0\times S^1$ with the uniform overlap and derivative bounds of Lemma~\ref{res:packing}. For each fixed patch the product solutions $h_j$ and coefficients $e_j$ agree under restriction to shorter time intervals.
\end{lemma}
\begin{proof}
Take the balls of Section~\ref{sec:8} with centers in $I_0$, keeping the ambient
balls untruncated for the disjointness test. The union of a chain ordered by inclusion is again a
family of pairwise disjoint balls. Maximality under inclusion provides a covering after enlargement.
Separability makes the original family countable. If an enlarged ball meets $t\le T'<0$, its center
satisfies
\[
  \sqrt{-T'}\le\delta_{\mathrm{meet}}\le\delta_j+CP_j\le2\delta_j
\]
for small $\lambda$. At fixed $\lambda$ the relevant radii are therefore bounded below. Packing in the bounded
ambient strip proves local finiteness. On every single chart the overlap bound is still the uniform
one, independent of $T'$. The partition and both cutoffs are defined once for all negative times.
\step{Compatibility of the frozen solutions}
Restrict one fixed patch datum $F_j$ to longer and longer
time intervals and solve \eqref{eq:7.2} in the $a_j$ units of Lemma~\ref{res:projection-in-physical-units}. On an overlap the projected forcing is
identical because the projection is pointwise in the base variables. The difference has zero initial
data and is bounded there. Uniqueness from Proposition~\ref{res:uniform-product-solver} makes it zero. Thus the solutions
define one forward solution on the entire half-open interval with the original uniform estimate.
The coefficients $e_j$ are compatible for the same reason. Multiplication by $\gamma_j$ precedes extension as
before.
\end{proof}

\Needspace{4\baselineskip}
\begin{proposition}[Direct solution on the half-open interval]\label{res:direct}
\resultmark{Proposition}{Direct solution on the half-open interval}
Under \eqref{eq:9.17}, for sufficiently small $\lambda$ the equation $\NN(e,h)=0$ has a solution on $I_0$ with $\|h\|_{X_0}+\|e\|_{Z_0}\le1/2$ and the full terminal selection for $v$.
\end{proposition}
\begin{proof}
Use the selections of Lemma~\ref{res:selection} and the cover of Lemma~\ref{res:compatibility}.
The sums for $J_{\ast}$ are locally finite. Their local estimates
and the bound on $\AAop J_{\ast}-\Id$ pass to the global supremum by the same overlap argument as in
Section~\ref{sec:8}. Smoothing uses past values and the fixed short extension at $-t_0$. There is no terminal
smoothing boundary. Section~\ref{sec:9} applies on each chart to the resulting global selections, so the
contraction of Proposition~\ref{res:truncated-equation} acts on the closed $d_0$-ball of $Y_0$, which is complete by Lemma~\ref{res:complete}. Its fixed point proves Corollary~\ref{res:limit-with-matched-initial-data}
directly.
\end{proof}

\step{Dependence on the choices}
Only the frozen forward part was asserted to agree under restriction. The terminal interpolants
depend on the time range of the source. Likewise the direct construction and the compactness
construction may select different solutions, since the coverings and the admissible initial data need
not coincide.
\Needspace{8\baselineskip}
\subsection{Regularity and removal of the drift}\label{sec:10.4}

\Needspace{4\baselineskip}
\begin{proposition}[Smooth Ricci flow on the fixed manifold]\label{res:smooth-ricci-flow-on-the-fixed-manifold}
\resultmark{Proposition}{Smooth Ricci flow on the fixed manifold}
For $T=t_0/2$ there is a smooth Ricci flow on a fixed $\mathrm{K3}\times S^1$, $-T\le t<0$,
slice-wise isometric to $\GG$ of Corollary~\ref{res:limit-with-matched-initial-data}.
\end{proposition}

\Needspace{4\baselineskip}
\begin{lemma}[Regularity in fixed coordinates]\label{res:drift}
\resultmark{Lemma}{Regularity in fixed coordinates}
In a smooth time trivialization $D_t=\partial_t+C$, the solution of Corollary~\ref{res:limit-with-matched-initial-data} has $\GG\in C^{2+\alpha}$ and $Y=\WW-C\in C^{1+\alpha}$ on compact interior strips, in parabolic notation. It satisfies
\[
  \partial_t\GG=-2\Ric(\GG)+\LL_Y\GG,\qquad Y=\WW-C.
\]
\end{lemma}
\begin{proof}
In ordinary coordinates the spatial lift uses $v_z$,
so $\GG$ has parabolic order $2+\alpha$. Both $C$ (which uses $v_t$) and $\WW$ have order $1+\alpha$. Expanding $\LL_{D_t}$ in \eqref{eq:5.3} gives the stated equation.
In a fixed trivialization, the inverse triangular change of
arguments uses one spatial derivative of $v$. Thus second spatial derivatives of the metric can use
three derivatives of $v$. Its first time derivative uses $v_{zt}$. Both have the requisite $\alpha$ regularity on
compact strips. In the time lift the worst term is $v_t$ of order $1+\alpha$, and taking the spatial derivative
of this lift in a Lie derivative is allowed. This checks the regularity required by the map equation below without
increasing the regularity assumed in \eqref{eq:5.1}. In particular a purely first-order coordinate change
would have no mechanism here to recover derivatives.
\end{proof}

A direct ODE for this drift alone would not justify smoothness of the pulled-back metric. Fix a
smooth target metric $\bar{g}$ and start at an interior $t_1$. Solve for a map $F$ by
\[
  \partial_tF=\tau_{\GG,\bar{g}}(F)+\dd F(Y),\qquad F(t_1)=\Id.\tag{10.1}\label{eq:10.1}
\]
The tension field in target coordinates is
\[
  \tau^{\alpha}=\GG^{ij}(\partial_{ij}F^{\alpha}-\Gamma(\GG)^k_{ij}\partial_kF^{\alpha}+\bar{\Gamma}^{\alpha}_{\beta\gamma}(F)\partial_iF^{\beta}\partial_jF^{\gamma}).
\]

\Needspace{4\baselineskip}
\begin{lemma}[Short-time change of coordinates]\label{res:harmonic}
\resultmark{Lemma}{Short-time change of coordinates}
For any interior $t_1$, equation \eqref{eq:10.1} admits a $C^{3+\alpha}$ solution by diffeomorphisms on a short forward interval. Its lifespan can be chosen uniformly for $t_1$ in a compact interior strip.
\end{lemma}
\begin{proof}
Write $F(x,t)=\exp^{\bar{g}}_xU(x,t)$. The same invertible fiber derivative of the
exponential multiplies both leading terms. With a fixed smooth connection this gives
\[
  (\partial_t-\GG^{ij}\bar{\nabla}_i\bar{\nabla}_j)U=f(x,t,U,\bar{\nabla}U),\qquad U(t_1)=0.
\]
The lower terms are smooth in the last variables with coefficients of order $1+\alpha$. The zero-initial
linear inverse $C^{\alpha}\to C^{2+\alpha}$ is uniformly bounded on shortening the interval by \cite[Thms. 2.3--2.4]{r5}.
For example extend a forcing constantly past the upper face to a common longer interval with
fixed coefficients, solve, and restrict by uniqueness. For a zero-initial difference $V'$ on a time length
$h_0\le1$,
\[
  \| V'\|_{\infty}\le h_0\| V'\|_{2+\alpha},\qquad\|\bar{\nabla}V'\|_{\infty}\lesssim h^{(1+\alpha)/2}_0 \| V'\|_{2+\alpha}.
\]
The parabolic Lipschitz norms of this pair are controlled by $C\| V'\|_{2+\alpha}$. Interpolation using
$[f]_{\alpha}\le(2\| f\|_{\infty})^{1-\alpha}[f]^{\alpha}_1$ gives a bound $Ch^{(1-\alpha)/2}_0 \| V'\|_{2+\alpha}$ for their $C^{\alpha}$ norm. Choose a ball of
radius $2C_{\mathrm{lin}}\| f(\cdot,\cdot,0,0)\|_{\alpha}+1$. For small $h_0$ its elements stay in the chart and evaluating $f$ then
applying the inverse has Lipschitz constant below $1/2$. Its value at zero has norm below half
the radius. The fixed point has order $2+\alpha$. Now the forcing has order $1+\alpha$. Reapply the
linear result and uniqueness to get $F\in C^{3+\alpha}$. Uniform $C^1$ closeness to the identity gives a local
diffeomorphism. It is a covering by compactness, with one sheet by orientation and homotopy to
the identity. On compact interior time strips the bounds give a common positive local lifespan.

For clarity, if $\mathcal{E}(x,U)=\exp^{\bar{g}}_xU$, the leading terms in local coordinates are
\[
  \partial_tF=\mathcal{E}_UU_t,\quad\partial_iF=\mathcal{E}_i+\mathcal{E}_U\partial_iU,\quad\partial_{ij}F=\mathcal{E}_U\partial_{ij}U+\mathcal{E}_{ij}+\mathcal{E}_{iU}\partial_jU+\mathcal{E}_{jU}\partial_iU+\mathcal{E}_{UU}[\partial_iU,\partial_jU].
\]
Multiplication by $\mathcal{E}^{-1}_U$ produces the scalar principal symbol $\GG^{ij}\xi_i\xi_j$ times the identity on the bundle.
The first-order terms from changing to $\bar{\nabla}$ enter $f$. On a bounded ball, write the difference of two
evaluations of $f$ as the integral of its derivative along the segment joining $(U,\bar{\nabla}U)$ to $(V,\bar{\nabla}V)$.
The coefficient in that integral has uniformly bounded $C^{\alpha}$ norm. It follows that the Lipschitz
constant after the linear inverse is bounded by $C_{\mathrm{lin}}C_{\mathrm{ball}}h^{(1-\alpha)/2}_0$. This is the power used in the
short-time choice. The second application of the linear theorem is to the already evaluated right
side $f(x,t,U,\bar{\nabla}U)$ with zero initial value for the unknown.
\end{proof}

\Needspace{4\baselineskip}
\begin{lemma}[Interior smoothing in the new coordinates]\label{res:smoothing}
\resultmark{Lemma}{Interior smoothing in the new coordinates}
For the maps of Lemma~\ref{res:harmonic}, the pushed-forward metric $g'=F_*\GG$ solves the Ricci--DeTurck equation with target $\bar g$. It is smooth for $t>t_1$ on its interval of definition. A further pullback on each interior subinterval yields a smooth Ricci flow slice-wise isometric to $\GG$.
\end{lemma}
\begin{proof}
Put $g'=F_{\ast}\GG=(F^{-1})^{\ast}\GG$ and $Z=\partial_tF\circ F^{-1}$. Naturality of the
tension field under the domain isometry and the tension of the identity give
\[
  Z=F_{\ast}Y-\WW(g',\bar{g}),\qquad\WW(g',\bar{g})^k=(g')^{ij}(\Gamma(g')^k_{ij}-\Gamma(\bar{g})^k_{ij}).
\]
Differentiate $F^{\ast}g'=\GG$, using the spatial derivative of $\partial_tF$ now available. Then
\[
  \partial_tg'=F_{\ast}(\partial_t\GG)-\LL_Zg'=-2\Ric(g')+\LL_{\WW(g',\bar{g})}g'.
\]
The inverse maps have order $3+\alpha$ by differentiating the inverse identity on compact subintervals.
The metric $g'$ has order $2+\alpha$ and the principal part is $(g')^{ij}\partial_{ij}g'$. The lower terms are smooth
in $x,g',\partial g'$. Interior estimates, first by spatial difference quotients and the equation for time
derivatives, improve the order to $3+\alpha$ and then to all orders away from $t_1$. Start inside the
smooth interval and pull back by $-\WW(g',\bar{g})$ to get a smooth Ricci flow.

To make the gain in the first interior step explicit, write the coordinate equation as $\partial_tg'= a^{ij}\partial_{ij}g'+F_0(x,g',\partial g')$. For a spatial difference quotient $\delta_h$ in a smaller chart,
\[
  (\partial_t-a^{ij}(x+h)\partial_{ij})\delta_hg'=(\delta_ha^{ij})\partial_{ij}g'+\delta_hF_0.
\]
Both terms on the right have bounded $C^{\alpha}$ norm uniformly for small $h$, by the $1+\alpha$ control of $a$
and $F_0$. The interior estimate bounds $\delta_hg'$ in $2+\alpha$ on a smaller cylinder. Pass to the derivative
by compactness and recover its full seminorm by lower semicontinuity. The equation supplies the
corresponding regularity of $\partial_tg'$. Iteration gives all spatial derivatives on interior subcylinders and
then all time derivatives by the equation. If $\Psi_t$ is the flow of $-\WW(g',\bar{g})$ based at a smooth interior
time, differentiation now gives
\[
  \frac{\dd}{\dd t}\Psi^{\ast}_tg'=\Psi^{\ast}_t(\partial_tg'-\LL_{\WW(g',\bar{g})}g')=-2\Ric(\Psi^{\ast}_tg').
\]
\end{proof}

\Needspace{4\baselineskip}
\begin{proof}[Proof of Proposition~\ref{res:smooth-ricci-flow-on-the-fixed-manifold}]
Lemmas~\ref{res:drift}, \ref{res:harmonic} and~\ref{res:smoothing} supply the local flows. We identify them using only forward uniqueness.
For overlapping local flows choose an interior time $t_{\ast}$.
Their isometries to the common slice give a $C^2$ isometry between smooth metrics, hence a smooth
map by geodesic normal coordinates. Pull back the second flow by that fixed map. Forward
uniqueness for closed smooth Ricci flows \cite{r4} gives agreement later in the overlap. Switch strictly
after $t_{\ast}$ so that agreement holds on an open interval about the switch. Use finite chains on compact
strips, starting before $-t_0/2$, and successive strips with upper endpoints tending to zero. This
preserves all previously chosen earlier pieces and proves the assertion without backward uniqueness.
Concretely, for local flows $g_1,g_2$ and slice isometries $\iota_{\ell}$ from their domains to $(M,\GG(t_{\ast}))$, use
$A=\iota^{-1}_2 \iota_1$. The new representative is $A^{\ast}g_2(t)$ throughout the second interval. The map $A$ is held
fixed during differentiation. If the intervals overlap on $(a,b)$, choose $a<t_{\ast}<t_{\mathrm{sw}}<b$. Then
$g_1=A^{\ast}g_2$ on $[t_{\ast},b)$ by forward uniqueness. Both choices define the same smooth tensor near
$t_{\mathrm{sw}}$. The local construction can start slightly before any prescribed compact interior interval,
so the first switch also supplies a smooth neighborhood of the lower time $-T$. Continuing on
strips with endpoints $-T/2^j$ involves only finitely many switches on any compact subinterval.
The resulting flow has the required slice isometries even though the choices of isometries need not
depend smoothly on $t$.
\end{proof}

\Needspace{9\baselineskip}
\section{Curvature estimates and the location of the maxima}\label{sec:11}
We return to the spatial curvature of the constructed flow. The trace of its leading Ricci term
vanishes. Its norm, however, depends on the second derivative of the complex parameter along the
circle. We use this dependence to distinguish the points of largest Ricci curvature from those of
largest full curvature.
\Needspace{8\baselineskip}
\subsection{The spatial Ricci tensor and its trace}\label{sec:11.1}
Fix $\lambda$ and use the isometries of Proposition~\ref{res:smooth-ricci-flow-on-the-fixed-manifold} separately on each slice.

\Needspace{4\baselineskip}
\begin{lemma}[Spatial trace and leading Ricci tensor]\label{res:spatial-trace-and-leading-ricci-tensor}
\resultmark{Lemma}{Spatial trace and leading Ricci tensor}
Globally $|\Rm(\GG)|\lesssim r^{-2}$ and $|\Scal(\GG)|\lesssim W/r^2$. For $F_{\zeta}=\zeta_{zz}/\zeta$ we have on
$\rho\le B/2$ the estimates
\[
  2\Ric(\GG)=-\OO_{\zeta}(F_{\zeta})+O(W/r^2),\qquad\bigl|\,|\Ric(\GG)|_{\GG}-u|F_{\zeta}|\,\bigr|\lesssim W/r^2.\tag{11.1}\label{eq:11.1}
\]
Elsewhere $|\Ric(\GG)|\lesssim W/r^2$.
\end{lemma}
\begin{proof}
The scaled connection and first spatial derivatives in the lifted curvature formula are
bounded by the coefficient list in Proposition~\ref{res:nonlinear-estimate}. Every change caused by $h$ contains a scaled
jet of $h$ or an inverse change, costing $CW$. Apply \eqref{eq:9.12} in the core and \eqref{eq:9.10} elsewhere, using
exterior flatness beyond the cutoff. The leading tensor has $G_0$-trace zero and norm $2u|F_{\zeta}|$ by
orthogonality. The actual trace and norm require one more estimate. In scaled units its size is
$\lesssim u_0(b^2+\mathfrak{t})$ and the metric changes by $O(u_0b^2+W)$. The error in either contraction is bounded
by
\[
  C(u_0b^2+W)u_0(b^2+\mathfrak{t})\lesssim W+u_0(b^3+b\mathfrak{t})\lesssim W
\]
by Lemma~\ref{res:endpoint-powers}. Dividing by $r^2$ proves the bounds, including the uniform scalar bound from \eqref{eq:2.8}.
The contraction estimate can be seen directly by setting $A=\OO_{\zeta}(F_{\zeta})$, $G_{\ast}=G_0$ and $P_{\ast}=\GG-G_{\ast}$.
The formula for the inverse difference gives
\[
  \tr_{\GG}A=(\GG^{-1}-G^{-1}_{\ast} ):A=-(\GG^{-1}P_{\ast}G^{-1}_{\ast} ):A.
\]
Similarly, changing the two inverse metrics in $|A|^2$ one at a time bounds the change of the square
by $C|P_{\ast}|_{G_{\ast}}|A|^2_{G_{\ast}}$. Divide by the sum of the norms if $A\ne0$. For $A=0$ the assertion is immediate.
Finally,
\[
  |A|^2_{G_{\ast}}=4u^2((\Re F_{\zeta})^2+(\Im F_{\zeta})^2),\qquad r^2|F_{\zeta}|\lesssim b^2+\mathfrak{t}.
\]
The last inequality follows by writing $F_{\zeta}=p_z+\ii w_z+(p+\ii w)^2$ and using \eqref{eq:9.4}. In particular,
the smallness of $|P_{\ast}|$ must be used together with the spatial weight on $A$ to bound the scalar
contraction. A qualitative estimate $P_{\ast}=o(1)$ would not by itself suffice because $|F_{\zeta}|$ is unbounded.
\end{proof}

\Needspace{4\baselineskip}
\begin{lemma}[Spatial blow-up]\label{res:spatial-blow-up}
\resultmark{Lemma}{Spatial blow-up}
At centers with $\delta\to0$ and bounded $\rho/a$, use the central $a$ as
length unit and $z=z_c+ay$. On fixed compact sets the metrics converge in spatial $C^2$ to $g_E+\dd y^2$.
In particular
\[
  a^2|\Rm(\GG)|=\Lambda(1+(\rho/a)^4)^{-3/2}+o(1).\tag{11.a}\label{eq:11.a}
\]
\end{lemma}
\begin{proof}
Here $r\asymp a$ on each fixed compact set, $B/a\to\infty$ and the log-modulus varies by $O(aL)$. The
actual profiles and pullback change by $O(\Theta)$, with scaled axial derivatives bounded by $C(b+b^2+\mathfrak{t})$.
In ordinary coordinates differentiating the lift twice requires a third derivative. The gradient term
of \eqref{eq:6.8} gives
\[
  r^3(|\partial^3_zd_1|_{\alpha;r}+|\partial_z\partial_td_1|_{\alpha;r})\lesssim\Theta b^2+\mathfrak{t}.
\]
The reference third derivatives cost $O(b^3)$. By \eqref{eq:9.2} all these errors vanish. So do $H,h$ and
their first two scaled derivatives by \eqref{eq:9.5} and \eqref{eq:5.1}. The transition in $\rho/a$ preserves small factors.
Use the disk and end charts, then Lemma~\ref{res:slice-curvature} for the norm. For an explicit description of the
convergence maps let $a_c$ be the central value of $a$. Dilate the vertical coordinates by $a_c$, the disk
normal complex coordinate by $a^2_c$, and set $z=z_c+a_cy$. On a set $|y|\le K$ and $R_E\le K$ in the
model, the pulled-back parameter obeys
\[
  \frac{m}{a^2_c}=\frac{m_0(z,t)}{m_0(z_c,t)}|1+v/\zeta_0|=1+O_K(a_cL_c+\Theta_c).
\]
Since $a_cL_c\lesssim s^{N-2}_c$, the right side tends to one. First and second derivatives in $y$ of its logarithm
tend to zero by the scaled input estimates. The correction from the spatial lift has the form of a
triangular change with off-diagonal entry tending to zero through two spatial derivatives by the
third derivative bound above. For $H$ the lifted axial derivative and the ordinary derivative differ
by a vertical Lie derivative whose normalized coefficients are $O_K(b)$. Differentiating once adds
coefficients of size $O_K(b^2+\mathfrak{t})$ or products of lower-order terms. Thus these derivatives tend to
zero in the same fixed charts. The model curvature is
\[
  |\Rm(g_E+\dd y^2)|=\Lambda R^{-6}_E,\qquad R_E=(1+(\rho/a_c)^4)^{1/4}.
\]
Spatial $C^2$ convergence is sufficient for the norm convergence. This step makes no assertion about
convergence of a time-dependent choice of charts.
\end{proof}

\Needspace{8\baselineskip}
\subsection{Resolving each simple root}\label{sec:11.2}

\Needspace{4\baselineskip}
\begin{lemma}[Simple-root expansion]\label{res:simple-root-expansion}
\resultmark{Lemma}{Simple-root expansion}
Uniformly on the circle $m\asymp m_0$, $|\zeta_{zz}|\lesssim\lambda^2\delta^{2N-2}$ and
$|F_{\zeta}|\lesssim\delta^{-3}$. For fixed large $K$ and $|y|=|z|/\sqrt{\tau}\le K$,
\[
  m\asymp\lambda^2\tau^N(\operatorname{dist}(y,\ZZ_k)+\sqrt{\tau}),\qquad|\zeta_{zz}|\lesssim\lambda^2\tau^{N-1}.\tag{11.2}\label{eq:11.2}
\]
If $z=y_{\ast}\sqrt{\tau}+\tau D_{\ast}$ with $y_{\ast}\in\ZZ_k$ and bounded $D_{\ast}$, then uniformly
\[
  \frac{\zeta}{\lambda^2\tau^{N+1/2}}=P'_k(y_{\ast})(D_{\ast}-2\ii)+o(1),\qquad\tau^{3/2}F_{\zeta}=\frac{y_{\ast}}{2(D_{\ast}-2\ii)}+o(1).\tag{11.3}\label{eq:11.3}
\]
\end{lemma}
\begin{proof}
By \eqref{eq:6.3}--\eqref{eq:6.4}, $|v|/m_0\lesssim\Theta\delta^2$ and $|v_{zz}|/(\lambda^2\delta^{2N-2})\lesssim s^{N-19/4-\kappa}\delta^2$. Both vanish at the
vertex, uniformly in root neighborhoods. Use Lemma~\ref{res:splitting-and-differentiation} for the global assertions. Around each
root $|P_k(y)|\asymp|y-y_{\ast}|$ and $|P_{k+1}|$ is bounded below. In \eqref{eq:2.5} use the imaginary part for distance
at most $\sqrt{\tau}$, and the real part above that scale since its error is $O(\tau)$. Off those neighborhoods
use compactness. This gives \eqref{eq:11.2}. Differentiating \eqref{eq:2.5} twice gives $\zeta_{zz}/(\lambda^2\tau^{N-1})=P''_k(y)+o(1)$.
At $y=y_{\ast}+\sqrt{\tau}D_{\ast}$ use $P_{k+1}(y_{\ast})=-2P'_k(y_{\ast})$ and $2P''_k-yP'_k+kP_k=0$ from the recurrence. The
denominator has $|D_{\ast}-2\ii|\ge2$, proving \eqref{eq:11.3}. To track the perturbation after the two different
normalizations, note that
\[
  \frac{|v_{zz}|}{\lambda^2\delta^{2N-2}}\lesssim\frac{s^{\nu-\kappa}\delta^2}{s^{2N}},\qquad\frac{|v|}{\lambda^2\tau^{N+1/2}}\lesssim_K\Theta\delta^2
\]
where the second inequality is restricted to bounded $D_{\ast}$. The exponent $\nu-\kappa-2N$ is positive
already at $N=6$. In this root layer put $h=\sqrt{\tau}$. Taylor expansion at $y_{\ast}$ gives
\begin{gather*}
  P_k(y_{\ast}+hD_{\ast})=hP'_k(y_{\ast})D_{\ast}+O(h^2),\\
  P_{k+1}(y_{\ast}+hD_{\ast})=-2P'_k(y_{\ast})+O(h),\\
  P''_k(y_{\ast}+hD_{\ast})=\frac{1}{2}y_{\ast}P'_k(y_{\ast})+O(h).
\end{gather*}
In the quotient of the last derivative by the parameter the powers are $\tau^{N-1}/\tau^{N+1/2}=\tau^{-3/2}$. The
nonzero first derivative cancels from the quotient, but its absolute value remains in the size of $m$.
This difference determines which root gives each global maximum.
\end{proof}

\Needspace{4\baselineskip}
\begin{proposition}[Full curvature peak]\label{res:full-curvature-peak}
\resultmark{Proposition}{Full curvature peak}
Every sequence with $t\uparrow0$, $|\Rm|/Q\to1$ satisfies
\[
  \rho/a\to0,\qquad\min_{\epsilon=\pm1}|z-\epsilon y_1\sqrt{\tau}|=o(\tau).\tag{11.4}\label{eq:11.4}
\]
Moreover $\tau^{N+1/2}Q\to\Lambda/(\lambda^2c_k)$.
\end{proposition}
\begin{proof}
If $m_0\le C\lambda^2\tau^{N+1/2}$, \eqref{eq:2.2} forces $\delta\lesssim\sqrt{\tau}$. On bounded $y$, \eqref{eq:11.2} then forces distance $O(\sqrt{\tau})$
from a root, so $D_{\ast}$ is bounded. Testing $D_{\ast}=0$ proves that minimizers have this property. By the
ODE,
\[
  \frac{\dd}{\dd y}((P'_k)^2+\frac{k}{2}P^2_k)=y(P'_k)^2.
\]
The even energy is strictly increasing on the positive half-line since the derivative has only isolated
zeros there. Hence the smallest $2|P'_k|$ among roots occurs exactly at $\pm y_1$. The factor $|D_{\ast}-2\ii|$ is
minimized only at zero. Applying Lemma~\ref{res:simple-root-expansion} to $\zeta_0$ gives $\min m_0\sim c_k\lambda^2\tau^{N+1/2}$.

The bolt above a minimizer supplies $Q\ge(\Lambda+o(1))/\min m_0$ by \eqref{eq:11.a}. From $|\Rm|\lesssim r^{-2}$
every asymptotic maximizer has $r\lesssim\min a$, hence bounded $\rho/a,D_{\ast}$. Take subsequential limits.
The radial factor of \eqref{eq:11.a} is at most one with equality only at $\rho/a\to0$. The quotient $\min m_0/m_0$
is at most one, with equality in the limit only at the indicated roots and $D_{\ast}\to0$. The lower
bound forces both equalities. This applies to every subsequence. In particular, for any sequence of
asymptotic maximizers, extract a subsequence with limiting root $y_{\ast}$, offset $D$ and radial variable
$x=\lim\rho/a$. Its limiting normalized curvature is
\[
  \lim\lambda^2\tau^{N+1/2}|\Rm|=\frac{\Lambda(1+x^4)^{-3/2}}{|P'_k(y_{\ast})|\sqrt{D^2+4}}\le\frac{\Lambda}{c_k}.
\]
The comparison point on the bolt gives the opposite lower bound for this sequence. The equality
conditions are independent of the tube index or of a choice between the two innermost roots. This
proves the minimum over signs in \eqref{eq:11.4} even if that sign changes infinitely often.
\end{proof}

\Needspace{4\baselineskip}
\begin{proposition}[Ricci peak and its location]\label{res:ricci-peak}
\resultmark{Proposition}{Ricci peak and its location}
One has $\tau^{3/2}A(-\tau)\to y_N/4$. Along every sequence with $|\Ric|/A\to1$,
\[
 \frac{\rho}{\sqrt m}\longrightarrow0,\qquad
 \min_{\epsilon=\pm1}|z-\epsilon y_N\sqrt\tau|=o(\tau).
\]
At a full curvature maximum, $\tau^{3/2}|\Ric|\to y_1/4$.
\end{proposition}
\begin{proof}
For bounded $D_\ast$ and $\xi_\ast=\rho/\sqrt m$, \eqref{eq:11.1} and \eqref{eq:11.3} yield
\[
  \tau^{3/2}|\Ric|=\frac{|y_{\ast}|}{2\sqrt{D^2_{\ast}+4}(1+\xi^4_{\ast})}+o(1).\tag{11.5}\label{eq:11.5}
\]
This gives $y_1/4$ at full curvature maxima, and the lower limit $y_N/4$ for the normalized Ricci
maximum by testing the bolt over $y_N\sqrt{\tau}$.

Conversely any sequence with $\tau^{3/2}|\Ric|\ge c>0$ must be in a core. By $|F_{\zeta}|\lesssim\delta^{-3}$ we have
$\delta\lesssim_c\sqrt{\tau}$. The numerator bound in \eqref{eq:11.2} forces $m\lesssim_c\lambda^2\tau^{N+1/2}$, so $D_{\ast}$ is bounded. Since
$\tau^{3/2}|F_{\zeta}|\lesssim1$, $u$ is bounded below and $\xi_{\ast}$ stays bounded. All limits in \eqref{eq:11.5} are at most $y_N/4$.
The lower bound and the subsequence upper bound prove the limit. For a sequence attaining that limit, equality requires $|y_\ast|=y_N$, $D_\ast\to0$ and $\xi_\ast\to0$ by \eqref{eq:11.5}. At a full curvature maximum, Proposition~\ref{res:full-curvature-peak} instead gives $|y_\ast|=y_1$, $D_\ast\to0$ and $\xi_\ast\to0$, which yields the last assertion.
\end{proof}

\Needspace{4\baselineskip}
\begin{proof}[Proof of Theorem~\ref{res:finite-time-singularity-in-dimension-five}]
Proposition~\ref{res:topology-and-symmetry} identifies the manifold. The linear and nonlinear bounds in Propositions~\ref{res:uniform-approximate-right-inverse} and~\ref{res:nonlinear-estimate} give the truncated solution of Proposition~\ref{res:truncated-equation}. Corollary~\ref{res:limit-with-matched-initial-data} and Proposition~\ref{res:smooth-ricci-flow-on-the-fixed-manifold} produce a smooth flow for $-T\le t<0$. Equivalently, Proposition~\ref{res:direct} supplies the half-open solution used in the gauge argument. By Lemma~\ref{res:spatial-trace-and-leading-ricci-tensor} and Lemma~\ref{res:weights}, the scalar curvature is bounded. Proposition~\ref{res:full-curvature-peak} and Proposition~\ref{res:ricci-peak} give \eqref{eq:1.1} and the stated limit at full curvature maxima. Unbounded $Q$ excludes
smooth extension on a closed manifold and $\tau Q\to\infty$ excludes Type I.
The
maxima of full and Ricci curvature thus cannot coincide for all sufficiently small $\tau$, since the
positive roots are distinct and the separation of the two pairs of centers has order $\sqrt{\tau}$ while the
location errors are $o(\tau)$. In particular
\[
  \frac{|\Ric|(x_t,t)}{A(t)}\longrightarrow\frac{y_1}{y_N}>0
\]
at every choice of full-curvature maximum. This positive ratio will be used in Section~\ref{sec:13}. The
construction needs no lower bound for the ratio at arbitrary points of the manifold.
\end{proof}

\Needspace{9\baselineskip}
\section{Concentration of Ricci curvature and time-slice integrals}\label{sec:12}
Let $I_j(t)=\int|\Ric|^j\dd\mu_t$. Near a maximum of $|\Ric|$, the circle interval has length of order $\tau$ and
the transverse region has volume of order $m^2$. Thus the contribution of this region to $I_j$ has order
$\lambda^4\tau^{2N+2-3j/2}$. To prove the endpoint bound in \eqref{eq:1.2} we must also integrate the tails of the profile.

\Needspace{4\baselineskip}
\begin{lemma}[Volume density in the tubes]\label{res:volume}
\resultmark{Lemma}{Volume density in the tubes}
The density of $\GG$ is uniformly comparable to $\rho^3\dd\rho\,\dd\Omega\,\dd z$ in every tube. The ratio tends to one on compact sets in the variables $D_\ast,\rho/\sqrt m$ at a fixed root. In particular the total volume stays bounded.
\end{lemma}
\begin{proof}
We first determine the volume form. Let $\dd\Omega$ be the measure of the unit link $S^3/\{\pm1\}$. On the
punctured product the coframe factors have product
\[
  (\rho/R)(\rho^2/R)RR=\rho^3.
\]
Changing from the last coordinate vector to $D_z$ has triangular matrix with ones on the diagonal.
The angle transformation preserves $\rho$ and $z$ and acts by an isometry on each link. Its derivatives
in $\rho,z$ affect only off-diagonal blocks of the Jacobian. The exceptional set has measure zero. In
the core the density ratio after adding the tensors equals
\[
  \det(\Id+G^{-1}_0 (H+h))^{1/2}=1+O(u_0b^2+W).
\]
It tends to one on every bounded normalized root and radial region. On the annulus and exterior,
uniform equivalence with the flat metric suffices for all upper bounds. In particular, the density is
comparable to $\rho^3\dd\rho\dd\Omega\dd z$ throughout each tube, and the total volume stays bounded.
\end{proof}

\Needspace{4\baselineskip}
\begin{lemma}[Reduction to a circle integral]\label{res:reduction-to-a-circle-integral}
\resultmark{Lemma}{Reduction to a circle integral}
For $j>1$ one has
\[
  I_j(t)\lesssim_j1+\int_{S^1}|\zeta_{zz}|^jm^{2-j}\dd z.\tag{12.1}\label{eq:12.1}
\]
Also $\sup_t\int|\Rm|^2\dd\mu_t<\infty$.
\end{lemma}
\begin{proof}
By Lemma~\ref{res:volume} we may enlarge the radial integral of the leading term in \eqref{eq:11.1} to the complete slice. With
$x=\rho^4/m^2$ it gives
\[
  \int u^j\dd\mu_{g_m}=\frac{\pi^2m^2}{4}\int^{\infty}_0 (1+x)^{-j}\dd x=\frac{\pi^2m^2}{4(j-1)}.\tag{12.2}\label{eq:12.2}
\]
The additive error is bounded. For full curvature use $|\Rm|^2\lesssim(\rho^4+a^4)^{-1}$ in the tube, giving
at most $C\int_{S^1}\log(1+\rho^4_0/a^4)\dd z$ after radial integration to $\rho_0$. By \eqref{eq:2.2} this is bounded by the
integral of $C_{\lambda}(1+|\log|z||)$ on $[-\pi,\pi]$. The complement has $r$ bounded below. As a check, \eqref{eq:4.1}
gives $384\pi^2m^4\int^{\infty}_{\sqrt{m}}R^{-9}\dd R=48\pi^2$ per complete slice. For the full curvature bound the radial
integration carried out with the reference radius is
\[
  \int^{\rho_0}_0 \frac{\rho^3}{\rho^4+a^4}\dd\rho=\frac{1}{4}\log(1+\rho^4_0/a^4).
\]
Here $a^4\gtrsim\lambda^4\delta^{4N+2}$. For $0<|z|\le r_0$ we have $\delta\gtrsim|z|$ and $\int^{r_0}_0\quad|\log z|\dd z=r_0(1-\log r_0)$ when
$r_0<1$. The apparent singularity at the single point $z=0$ does not affect the integral. The $L^2$
estimate is uniform in time at each fixed $\lambda$. The exact slice energy uses $|\Rm|^2=384m^4R^{-12}$ and
the radial density $\pi^2R^3\dd R$. Its invariance under dilation provides an independent check on the
power of $m$.
\end{proof}

\Needspace{4\baselineskip}
\begin{proposition}[Endpoint and concentration]\label{res:endpoint-and-concentration}
\resultmark{Proposition}{Endpoint and concentration}
For $0<\eta<y_N/4$ and $E_{\eta}=\{|\Ric|(\cdot,-\tau)\ge \eta\tau^{-3/2}\}$,
\[
  \mathrm{Vol}E_{\eta}\asymp_{\eta}\lambda^4\tau^{2N+2},\qquad\int_{E_{\eta}}|\Ric|^4\dd\mu_{-\tau}\asymp_{\eta}\lambda^4\tau^{2N-4}.
\]
The criterion \eqref{eq:1.2} holds in dimension five.
\end{proposition}
\begin{proof}
The localization in Proposition~\ref{res:ricci-peak} confines $E_{\eta}$ to finitely many intervals of width $O_{\eta}(\tau)$ and transverse
radii $O_{\eta}(\sqrt{m})$, with $m\asymp_{\eta}\lambda^2\tau^{N+1/2}$. The volume scale is therefore $m^2\tau$. At $y_N$, a fixed rectangle
$|D_{\ast}|\le d_0$, $0\le\xi_{\ast}\le b_0$ with sufficiently small positive sides lies in $E_{\eta}$ by \eqref{eq:11.5}, proving the reverse
inequality. Multiply by the two-sided fourth power bounds there.
\step{Matching the two integration scales}
On an interval $|D_{\ast}|\le d_0$ over a fixed root, \eqref{eq:11.3} gives
\[
  m^2=\lambda^4\tau^{2N+1}|P'_k(y_{\ast})|^2(D^2_{\ast}+4+o(1)).
\]
Since $\dd z=\tau\dd D_{\ast}$ and $\int^{b_0\sqrt{m}}_0 \rho^3\dd\rho=b^4_0m^2/4$, the rectangle has volume comparable to $\lambda^4\tau^{2N+2}$. An
upper bound is obtained by choosing a larger fixed rectangle for every root and every tube. The
lower bound needs only one rectangle where the limiting profile is strictly above $\eta$. Thus for finite
$j\ge1$ the integral restricted to $E_{\eta}$ is comparable to $\lambda^4\tau^{2N+2-3j/2}$. Its exponent vanishes exactly
at $j_{\ast}$. It remains to show that the complement introduces no extra divergence at that exponent.

At $j=j_{\ast}>3$, on $K\sqrt{\tau}\le|z|\le r_0$ the circle integrand in Lemma~\ref{res:reduction-to-a-circle-integral} costs $C_j\lambda^4|z|^{4N-2j}$. The
exponent equals $(4N-8)/3>-1$. Off this neighborhood it is bounded. For $|z|\le K\sqrt{\tau}$, \eqref{eq:11.2}
gives the upper bound
\[
  C_j\lambda^4\tau^{2N-j+1/2}\int^K_{-K}(\operatorname{dist}(y,\ZZ_k)+\sqrt{\tau})^{2-j}\dd y\lesssim_j\lambda^4\tau^{2N+2-3j/2}.
\]
Indeed a root contributes at most $2\int^{\infty}_0(x+\sqrt{\tau})^{2-j}\dd x=2\tau^{(3-j)/2}/(j-3)$. At the endpoint the
final exponent is zero, with no logarithmic loss. Lower powers follow by Hölder and bounded
volume, including $j=1$. For $j>j_{\ast}$ the superlevel lower bound gives $I_j\gtrsim_{\eta}\eta^j\lambda^4\tau^{2N+2-3j/2}\to\infty$.
More explicitly, on the intermediate region the exponent of $|z|$ comes from
\[
  (\lambda^2|z|^{2N-2})^j(\lambda^2|z|^{2N})^{2-j}=\lambda^4|z|^{4N-2j}.
\]
One uses the lower bound on $m$ in this calculation because $2-j<0$. On the central region
the two powers of $\tau$ before integration in $z$ give $j(N-1)+N(2-j)=2N-j$. The factor $\sqrt{\tau}$
comes from $\dd z=\sqrt{\tau}\dd y$. The root integral supplies the additional exponent $(3-j)/2$, resulting in
$2N+2-3j/2$. The possible logarithm in an integral of $(x+\sqrt{\tau})^{-1}$ would correspond to $j=3$,
well below $j_{\ast}$. For the lower powers the explicit interpolation is
\[
  I_j\le I^{j/j_{\ast}}_{j_{\ast}} \mathrm{Vol}(M,g(t))^{1-j/j_{\ast}}.
\]
In particular the divergence of the complete radial integral at $j=1$ in \eqref{eq:12.2} causes no difficulty.
\end{proof}

\Needspace{4\baselineskip}
\begin{corollary}[Supercritical coefficient]\label{res:supercritical-coefficient}
\resultmark{Corollary}{Supercritical coefficient}
For $j>j_{\ast}$,
\[
  \lim_{\tau\downarrow0}\frac{I_j(-\tau)}{\lambda^4\tau^{2N+2-3j/2}}=\frac{4\pi^2}{j-1} \sum_{y_{\ast}\in\ZZ_k}|P'_k(y_{\ast})|^2(\frac{|y_{\ast}|}{2})^j\int_{\R}(D^2+4)^{1-j/2}\dd D.\tag{12.3}\label{eq:12.3}
\]
\end{corollary}
\begin{proof}
Replace $|\Ric|$ by $u|F_{\zeta}|$ in the cores and zero outside. The $L^j$ difference is bounded by
Lemma~\ref{res:spatial-trace-and-leading-ricci-tensor}. Divide the reverse triangle inequality for norms by $(\lambda^4\tau^{2N+2-3j/2})^{1/j}\to\infty$ before
raising back to the $j$th power. In nearest-root cells set $z=y_{\ast}\sqrt{\tau}+\tau D$ and $\rho=\sqrt{m}\xi_{\ast}$. The density
contributes $m^2\tau\xi^3_{\ast}\dd\xi_{\ast}\dd D\dd\Omega$ times a ratio tending to one. Dependence of $m$ on $D$ produces only a
triangular Jacobian. By \eqref{eq:11.2} the normalized integrand is bounded by $C(1+|D|)^{2-j}\xi^3_{\ast}(1+\xi^4_{\ast})^{-j}$,
integrable for $j>3$. Every fixed bounded rectangle eventually belongs to its cell and the core.
Dominated convergence and \eqref{eq:11.3} now give \eqref{eq:12.3} with $16\pi^2/(4(j-1))$ from \eqref{eq:12.2}. The outer
contribution is $O_{\lambda}(1+|\log\tau|+\tau^{2N-j+1/2})$. The last power divided by the normalization has
exponent $(j-3)/2>0$, and the other terms also vanish. At $j=j_{\ast}$ the bounded error need not
vanish.
\step{Normalization of the coefficient}
On each cell let $D=(z-y_{\ast}\sqrt{\tau})/\tau$ and $x=\rho/\sqrt{m}$. Extend the
normalized core integrand by zero beyond the cell and the radial cutoff. For one tube its pointwise
limit with respect to $\dd D\dd x\dd\Omega$ is
\[
  |P'_k(y_{\ast})|^2(\frac{|y_{\ast}|}{2})^j(D^2+4)^{1-j/2}\frac{x^3}{(1+x^4)^j}.
\]
Indeed the volume contributes $D^2+4$ and the curvature power contributes $(D^2+4)^{-j/2}$. On
a bounded $y$ cell we have $m\asymp\lambda^2\tau^{N+1/2}(1+|D|)$ and $|F_{\zeta}|\lesssim\tau^{-3/2}/(1+|D|)$. These give the
integrable majorant used above. Integrating in $x$ gives $1/(4(j-1))$. The unit link contributes
$\pi^2$, and sixteen identical tubes give $4\pi^2/(j-1)$. Both signs of each root are included in $\ZZ_k$. The
one-dimensional integral has the optional expression
\[
  \int_{\R}(D^2+4)^{1-j/2}\dd D=2^{3-j}\mathrm{B}\Bigl(\frac{1}{2},\frac{j-3}{2}\Bigr)
\]
by setting $D=2w$ and then $v=w^2$ on each half-line.
\end{proof}

Let $C_{\mathrm{core}}(j)$ denote the right-hand side of \eqref{eq:12.3}, which is finite for $j>3$.
For $K>y_N+1$ let $\mathcal{U}_\tau$ be the union of the core regions over $|z|\le K\sqrt\tau$.

\Needspace{4\baselineskip}
\begin{corollary}[Mass in the shrinking cores at the endpoint]\label{res:critical}
\resultmark{Corollary}{Mass in the shrinking cores at the endpoint}
For $j=j_\ast$ the normalized integral over $\mathcal{U}_\tau$ satisfies
\[
  \lim_{\tau\downarrow0}\lambda^{-4}\int_{\mathcal{U}_{\tau}}|\Ric|^{j_{\ast}}\,\dd\mu_{-\tau}=C_{\mathrm{core}}(j_{\ast}).
\]
The integral over its complement remains bounded.
\end{corollary}
\begin{proof}
The volume of $\mathcal{U}_\tau$ is $O_\lambda(\sqrt\tau)$ by bounded cross-sectional
volume. The pointwise additive error of Lemma~\ref{res:spatial-trace-and-leading-ricci-tensor} has $L^{j_{\ast}}(\mathcal{U}_{\tau})$ norm at most $C_{\lambda}\mathrm{Vol}(\mathcal{U}_{\tau})^{1/j_{\ast}}$,
which tends to zero. The same dominated convergence argument as in Corollary~\ref{res:supercritical-coefficient} applies since $j_\ast>3$. This gives the displayed limit.
Outside these shrinking regions the estimates give a uniformly bounded contribution. They do not
show it tends to zero. This distinction is why the global limit in \eqref{eq:12.3} is stated for $j>j_{\ast}$.
\end{proof}

\Needspace{4\baselineskip}
\begin{proposition}[Independent scalar criterion]\label{res:independent-scalar-criterion}
\resultmark{Proposition}{Independent scalar criterion}
For a closed $n$-dimensional flow on $[-T,0)$, $n\ge 2$, a uniform time-slice $L^p$ Ricci bound for $p>n$ suffices to bound scalar curvature.
\end{proposition}
\begin{proof}
The initial scalar minimum gives a lower bound. For $s<t$ the pointed Nash entropy dominates
$\mu[g(s),t-s]$ by the comparison after \cite[(5.7)]{r1}. Perelman monotonicity \cite[Sec. 3]{r9} bounds this
below by $\mu[g(-T),t+T]$, uniformly bounded below by the finite-scale log-Sobolev inequality
on the initial closed metric. The kernel bound \cite[Thm. 7.1]{r1} and unit mass against $\dd\mu_s$ give
$\| K(x,t;\cdot,s)\|_{p/(p-2)}\le C(t-s)^{-n/p}$ by interpolation. Duhamel for $\Scal$ gives an upper bound
by $\sup\Scal(-T)+C\sup_s\|\Ric(s)\|^2_p\int^T_0v^{-n/p}\dd v$, finite since $n/p<1$. One can take $p=6$ here
in dimension five. The trace estimate of Lemma~\ref{res:spatial-trace-and-leading-ricci-tensor} is independent of this criterion. Here the
scalar evolution is $(\partial_t-\Delta)\Scal=2|\Ric|^2$. The maximum principle bounds its negative part
by the initial one, so the scalar lower bound entering the heat kernel theorem is uniform. With
$q=p/(p-2)$, the interpolation and time integration are explicitly
\begin{gather*}
  \| K\|_q\le\| K\|^{1/q}_1 \| K\|^{1-1/q}_{\infty} \le C(t-s)^{-(n/2)(2/p)},\\
  \int^t_{-T}\int K|\Ric|^2\dd\mu_s\dd s\le C\sup_s \|\Ric(s)\|^2_p\frac{(t+T)^{1-n/p}}{1-n/p}.
\end{gather*}
The norm $\| K\|_1=1$ holds because constants solve the forward heat equation. In dimension five,
$5<6<28/3\le j_{\ast}$, so Proposition~\ref{res:endpoint-and-concentration} supplies the required bound before any appeal to this
scalar criterion.
\end{proof}

\Needspace{9\baselineskip}
\section{Heat comparison in material coordinates}\label{sec:13}
For a fixed point of a closed Ricci flow put $S=\Scal_g$ and
\[
  D_{\mathrm{fr}}(x,t,\ell)=S(x,t)-(e^{\ell\Delta_{g(t-\ell)}}S(\cdot,t-\ell))(x).
\]
The Laplacian is frozen at the earlier metric. Both values refer to the same material point.

\Needspace{4\baselineskip}
\begin{theorem}[Short-time comparison]\label{res:short-time-comparison}
\resultmark{Theorem}{Short-time comparison}
Consider smooth closed Ricci flows of fixed dimension
on $[t-4\ell,t]$ with $\ell\downarrow0$. Assume $|S|\le M$, $|\Rm|\le C_0/\ell$, $B_{\ast}=\sup_{M_{\mathrm{sp}}\times[t-4\ell,t]}|\Ric|\to\infty$ and
$|\Ric|(x,t)\ge\kappa_{\ast}B_{\ast}$ with fixed $\kappa_{\ast}>0$. Then $\ell B_{\ast}\lesssim\sqrt{\ell}$ and eventually
\[
  c\ell B^2_{\ast}\le D_{\mathrm{fr}}(x,t,\ell)\le C\ell B^2_{\ast}.
\]
Constants depend only on the dimension, $M,C_0,\kappa_{\ast}$. The statement holds for any flow satisfying
these hypotheses.
\end{theorem}
We use the assumptions of Theorem~\ref{res:short-time-comparison} in the next two lemmas.
Use $\bar{g}(s)=\ell^{-1}g(t+\ell s)$, $-4\le s\le0$, and denote its scalar and Ricci tensors by $\bar{S},P$. Set
$d=\ell B_{\ast}$, $f_s=|P|^2_{\bar{g}(s)}$. Then $|\bar{S}|\le M\ell$, $|\Rm_{\bar{g}}|\le C_0$ and $|P|\le d$. Write $\Delta_s=\Delta_{\bar{g}(s)}$ and $U(b,a)$
for forward heat evolution from $a$ to $b$.

The scaling uses the covariant Ricci tensor, invariant under constant metric multiplication. Its
norm changes by the inverse scale of the metric. In particular
\[
  \bar{S}(s)=\ell S(t+\ell s),\quad|P(s)|_{\bar{g}(s)}=\ell|\Ric(g(t+\ell s))|_{g(t+\ell s)},\quad\Delta_s=\ell\Delta_{g(t+\ell s)}.
\]
The scalar equation is exactly $(\partial_s-\Delta_s)\bar{S}=2f_s$. The operator $U$ is positivity preserving, sends
$1$ to $1$ and contracts the supremum norm by comparison on a closed manifold. It need not be a
semigroup of a single fixed Laplacian.

\Needspace{4\baselineskip}
\begin{lemma}[Lower bound for the evolving heat operator]\label{res:duhamel}
\resultmark{Lemma}{Lower bound for the evolving heat operator}
For $-1\le s\le0$ one has $U(0,s)f_s\ge e^{Cs}f_0$, where $C=4C_0$. In particular \eqref{eq:13.1} holds and $d^2\le 2M\ell/(c_0\kappa_\ast^2)$, with $c_0=2\int_{-1}^0 e^{Cs}\dd s$.
\end{lemma}
\begin{proof}
The covariant equation $\partial_sP=\Delta_LP$ gives $(\partial_s-\Delta_s)f\le Cf$ using the curvature
bound. Applying comparison to $e^{-Cs}f_s$ gives $U(0,s)f_s\ge e^{Cs}f_0$. Duhamel for $\bar{S}$ yields
\[
  c_0f_0(x)\le\bar{S}(x,0)-(U(0,-1)\bar{S}(-1))(x)=2\int^0_{-1}(U(0,s)f_s)(x)\dd s\le2d^2,\tag{13.1}\label{eq:13.1}
\]
where $c_0=2\int^0_{-1}e^{Cs}\dd s>0$. Supremum contraction bounds the difference by $2M\ell$. Thus
$f_0\le2M\ell/c_0$ everywhere, and $d^2\le2M\ell/(c_0\kappa^2_{\ast})$ at the selected point.

For the tensor norm calculation, metric variation gives $\partial_s\bar{g}^{ij}=2P^{ij}$. The two differentiated
inverse metrics in $|P|^2$ contribute $4\tr(P^3)$, with one index raised in every factor. The two Ricci
terms in $\Delta_LP$ contribute $-4\tr(P^3)$ in the differentiated square. What remains is
\[
  (\partial_s-\Delta_s)|P|^2=-2|\nabla P|^2+4R_{ikjl}P^{ij}P^{kl}.
\]
This proves the differential inequality with $C=4C_0$ under the chosen tensor norm. For fixed
$s\le0$ compare the subsolution $e^{-Cv}f_v$ on $v\in[s,0]$ with its caloric replacement from $s$. Evaluating
at $0$ gives $f_0\le e^{-Cs}U(0,s)f_s$, the direction required for the lower bound. Up to this point the
argument bounding $f_0(x)$ has used no assumption that $x$ is close to a maximum.
\end{proof}

\Needspace{4\baselineskip}
\begin{lemma}[Error from freezing the Laplacian]\label{res:frozen-error}
\resultmark{Lemma}{Error from freezing the Laplacian}
Replacing $U(0,-1)\bar S(-1)$ by $e^{\Delta_{-1}}\bar S(-1)$ changes the value at any material point by at most $CM\ell d$. Consequently \eqref{eq:13.2} holds uniformly in the point.
\end{lemma}
\begin{proof}
Let $u(s)=e^{(s+1)\Delta_{-1}}\bar{S}(-1)$ and $a'=s+1$. Curvature and
its first covariant derivative at $-1$ are bounded by the interior curvature estimates \cite{r11,r4}. For
$H_j=|\nabla^j_{-1}u|^2$ the operator $L'=\partial_s-\Delta_{-1}$ satisfies
\[
  L'H_0=-2H_1,\quad L'H_1\le-2H_2+CH_1,\quad L'H_2\le-2H_3+C(H_1+H_2).
\]
For $H_0+\epsilon a'H_1+\epsilon^2(a')^2H_2$, the positive coefficients are bounded by $\epsilon(1+C)+C\epsilon^2$ on $H_1$ and
$(2+C)\epsilon^2a'$ on $H_2$. Choose $\epsilon$ small to absorb them. Comparison gives
\[
  |\nabla_{-1}u|\lesssim M\ell(a')^{-1/2},\qquad|\nabla^2_{-1}u|\lesssim M\ell(a')^{-1}.
\]
The last Bernstein inequality uses the commutation of two covariant derivatives with the static
Laplacian. The Hessian equation has terms of the types $\Rm\ast\nabla^2u$ and $\nabla\Ric\ast\nabla u$. After pairing
with the Hessian, bound the mixed product by $C(H_1+H_2)$. These are uniform constants because
the frozen slice is separated by three units from the initial time in the scaled flow. The Bernstein
quantity at $s=-1$ is exactly $|\bar{S}(-1)|^2$. Thus no initial derivative of scalar curvature needs to be
bounded by $M\ell$.

Metric equivalence and the bound for $\partial_s\Gamma=\bar{g}^{-1}\ast\nabla P$ give bounded connection differences.
Thus for fixed $u(s)$ we also have $|\nabla^2_vu(s)|\lesssim M\ell/a'$ for $-1\le v\le s$. The variation at a fixed
function satisfies
\[
  \partial_v(\Delta_vu(s))=2\langle P(v),\nabla^2_vu(s)\rangle_v,
\]
since $\bar{g}^{ij}\partial_v\Gamma^k_{ij}=-\bar{g}^{kl}(2\operatorname{div}P-\dd\bar{S})_l=0$. Integration over length $a'$ cancels the inverse power and
gives $\|(\Delta_s-\Delta_{-1})u(s)\|_{\infty}\lesssim M\ell d$. The difference $U(s,-1)\bar{S}(-1)-u(s)$ has this forcing and zero
initial value. Duhamel and $\Delta_{-1}=\ell\Delta_{g(t-\ell)}$ give
\[
  \ell D_{\mathrm{fr}}(x,t,\ell)=2\int^0_{-1}(U(0,s)f_s)(x)\dd s+O(M\ell d).\tag{13.2}\label{eq:13.2}
\]
One may make the cancellation in the freezing estimate explicit by writing, for $s>-1$,
\[
  (\Delta_s-\Delta_{-1})u(s)=2\int^s_{-1}\langle P(v),\nabla^2_vu(s)\rangle_{\bar{g}(v)}\dd v.
\]
Here $u(s)$ is held fixed when differentiating in $v$. The difference of the two Hessians of that
function is a connection difference contracted against its gradient. Uniform equivalence follows by
integrating $\partial_s\bar{g}=-2P$, since $d\le C(n)C_0$. The connection difference is bounded by the integral of
$C|\nabla P|$ on the fixed interval, using the unnormalized derivative estimate. Thus
\[
  \|(\Delta_s-\Delta_{-1})u(s)\|_{\infty}\le Cd(s+1)M\ell((s+1)^{-1}+(s+1)^{-1/2})\le C'M\ell d.
\]
The apparent singularity of the Hessian therefore gives no logarithmic loss. If $w=U(s,-1)\bar{S}(-1)- u(s)$, then $(\partial_s-\Delta_s)w=(\Delta_s-\Delta_{-1})u(s)$ and $w(-1)=0$. The error in \eqref{eq:13.2} is $w(0)$, with the
displayed sign. Its absolute bound follows by integrating the last inequality.
\end{proof}

\Needspace{4\baselineskip}
\begin{proof}[Proof of Theorem~\ref{res:short-time-comparison}]
Lemma~\ref{res:duhamel} gives $d=O(\sqrt\ell)$. Substitute the evolution estimate into the comparison of Lemma~\ref{res:frozen-error}.
Since $\ell/d=1/B_{\ast}\to0$, the error is $o(d^2)$. The integral with factor 2 is between $c_0\kappa^2_{\ast}d^2$ and $2d^2$
by \eqref{eq:13.1}. Divide by $\ell$.
\end{proof}

\Needspace{8\baselineskip}
\subsection{Comparison at the two curvature maxima}\label{sec:13.1}

\Needspace{4\baselineskip}
\begin{corollary}[Comparison at either curvature maximum]\label{res:heat-max}
\resultmark{Corollary}{Comparison at either curvature maximum}
For the flows of Theorem~\ref{res:finite-time-singularity-in-dimension-five} take $\ell=1/Q(t)$ and let $x_t$ maximize either $|\Ric|$ or $|\Rm|$. Then
\[
  D_{\mathrm{fr}}(x_t,t,\ell)\asymp\ell\tau^{-3}\asymp_{\lambda}\tau^{N-5/2},\qquad\frac{D_{\mathrm{fr}}(x_t,t,\ell)}{\ell(1+|\log\ell|)^2}\longrightarrow\infty.\tag{13.3}\label{eq:13.3}
\]
\end{corollary}
\begin{proof}
Set $\ell=1/Q(t)$. Since $\ell=o(\tau)$, the remaining time equals $\tau(1+o(1))$ uniformly over $[t-4\ell,t]$.
Equation \eqref{eq:1.1} gives $|\Rm|\lesssim\ell^{-1}$ there and $\tau^{3/2}B_{\ast}\to y_N/4$. The ratios $|\Ric|/B_{\ast}$ tend to one at
Ricci maxima and to $y_1/y_N$ at full curvature maxima. Thus Theorem~\ref{res:short-time-comparison} gives the first comparison in \eqref{eq:13.3}.
Each comparison fixes its own material point. No temporal identification of slice coordinates has
been assumed.

To verify the uniformity of this application let $\tau'=\tau+v\ell$ with $0\le v\le4$. For $a_{\ast}=N+1/2$
write $Q(-\tau')=(\Lambda/(\lambda^2c_k)+o(1))(\tau')^{-a_{\ast}}$. The remainder tends to zero uniformly since the full
interval of possible $\tau'$ tends to zero. Consequently $Q(-\tau')/Q(-\tau)\to1$ uniformly and the same
holds for $A$. Thus one can use any fixed $\kappa_{\ast}<y_1/y_N$ for full-curvature maximizers and any fixed
$\kappa_{\ast}<1$ for Ricci maximizers. Also
\[
  \frac{\ell\tau^{-3}}{\ell(1+|\log\ell|)^2}\asymp_{\lambda}\frac{\tau^{-3}}{(1+|\log\tau|)^2}\longrightarrow\infty.
\]
This proves the second part of \eqref{eq:13.3} while the numerator $D_{\mathrm{fr}}$ itself tends to zero.
\end{proof}

\Needspace{8\baselineskip}
\subsection{The leading coefficient from a fixed terminal chart}\label{sec:13.2}

\Needspace{4\baselineskip}
\begin{proposition}[Coefficient at a full curvature maximum]\label{res:coefficient-at-a-full-curvature-maximum}
\resultmark{Proposition}{Coefficient at a full curvature maximum}
Let $x_t$ be any full curvature maximizer, $\ell=1/Q(t)$, and $o$ any point on the bolt of $E$. With $R=(1+\rho^4)^{1/4}$, one has
\begin{gather*}
  \lim_{t\uparrow0}\frac{D_{\mathrm{fr}}(x_t,t,\ell)}{\ell\tau^{-3}}=C_N=\frac{y^2_1}{8}\int^1_0(e^{v\Delta_E/\Lambda}R^{-8})(o)\dd v\\
  =\frac{y^2_1\Lambda}{64}[1-(e^{\Delta_E/\Lambda}R^{-2})(o)],\qquad0<C_N<y^2_1/8.\tag{13.4}\label{eq:13.4}
\end{gather*}
\end{proposition}
We fix the notation for the proof of Proposition~\ref{res:coefficient-at-a-full-curvature-maximum}. At a full curvature maximizer set $\ell_i=1/Q(t_i)$ and $\tau_i=-t_i$.
Let $t_i\uparrow0$. Use the scaled quantities of Theorem~\ref{res:short-time-comparison}, so that $\eta_i=\ell_i\tau^{-3/2}_i \to0$ and $d_i\asymp\eta_i$.
Choose spatial charts by the terminal isometry at $s=0$ and keep these maps into the material
manifold fixed for $-1\le s\le0$. By Lemma~\ref{res:spatial-blow-up} and Proposition~\ref{res:full-curvature-peak}, along a subsequence they
exhaust $E\times\R$, with centers tending to $(o,0)$ and terminal metrics converging in spatial $C^2$ on
compact sets to $\Lambda(g_E+\dd y^2)$. Indeed $a^2_i/\ell_i\to\Lambda$.

More precisely, on an exhaustion by compact subsets of $E\times\R$ take the spatial dilations of
Lemma~\ref{res:spatial-blow-up} at $t_i$ and compose with the inverse of the slice isometry into the reference family.
Denote the resulting maps into the smooth flow by $\Phi_i$. Only the metric $\Phi^{\ast}_i\bar{g}_i(s)$ varies with $s$. The
base points in these charts approach the bolt after taking a subsequence, since $\rho/a\to0$ by \eqref{eq:11.4}.
The lift of a bounded $y$-interval fits into a single arc because its physical length is $O(a_i)$. The
maps are defined on every fixed compact subset for large $i$. The metric at $s=0$ carries the factor
$a^2_i/\ell_i\to\Lambda$. In particular its largest limiting curvature norm is one.

\Needspace{4\baselineskip}
\begin{lemma}[Uniform metric control in the terminal charts]\label{res:chart-time}
\resultmark{Lemma}{Uniform metric control in the terminal charts}
On $-1\le s\le0$, the rescaled Ricci tensors satisfy
\[
  \sum^2_{j=0}|\nabla^jP_i|+|\partial_sP_i|\le C\eta_i.\tag{13.5}\label{eq:13.5}
\]
In each fixed compact part of the terminal charts $\Phi_i$, the metrics converge in spatial $C^2$ to $\Lambda(g_E+\dd y^2)$ uniformly in $s$. In particular \eqref{eq:13.6} holds.
\end{lemma}
\begin{proof}
The normalized tensor $P_i/\eta_i$ is bounded and solves the linear Lichnerowicz heat equation. Curvature
derivatives of every fixed order are bounded on $[-3,0]$ by the curvature estimates \cite{r11,r4}.
Commuting derivatives gives for $H_j=|\nabla^j(P_i/\eta_i)|^2$, $0\le j\le2$,
\[
  (\partial_s-\Delta_s)H_j\le-H_{j+1}+C\sum^j_{a=0}H_a.
\]
Time commutation uses derivatives of the unnormalized connection variation, bounded by the
same curvature estimates. Weight $H_1,H_2$ by $\epsilon(s+3),\epsilon^2(s+3)^2$ with small $\epsilon$ and multiply the
sum by $e^{-C'(s+3)}$. This absorbs the positive terms as in Theorem~\ref{res:short-time-comparison}. The equation gives the
time derivative, proving \eqref{eq:13.5}.

To see uniformity after division by $\eta_i$, write $T_i=P_i/\eta_i$. Since $\eta_i$ is constant on the rescaled
interval, the equation for $T_i$ has curvature potential given by the unnormalized metric. In the
commutator with $j$ covariant derivatives, the coefficient of a derivative of $T_i$ of order $j-b$ is
bounded by a constant times derivatives of curvature through order $b$, $0\le b\le j$. For $j=1,2$
the time commutators use $\partial_s\Gamma$ and $\nabla\partial_s\Gamma$, controlled by unnormalized derivatives of $P_i$. Thus no
inverse $\eta_i$ occurs in those coefficients. With $v=s+3\in[0,3]$ the bad coefficients for $H_1,H_2$ in the
weighted inequality are bounded by
\[
  -1+C_1\epsilon+C_2\epsilon^2,\qquad-\epsilon v+(2+3C)\epsilon^2v,
\]
respectively, after enlarging fixed constants. Both are nonpositive for small $\epsilon$. Choose the
exponential weight to absorb the remaining $H_0$ terms. At $v=0$ the weighted quantity has bounded
supremum, and $v\ge2$ on the desired interval. The time derivative follows from the tensor equation
and the second derivative estimate.

For $D_i(s)=\nabla_s-\nabla_0$, integration of $\partial_s\Gamma$ first gives $|D_i|\le C\eta_i$. One terminal covariant
derivative of the same identity costs $C(|\nabla^2_sP_i|+|D_i||\nabla_sP_i|)$ by metric compatibility. Hence
$|\nabla_0D_i|\le C\eta_i$. Integrate $\partial_s\bar{g}_i=-2P_i$ using these comparisons through two derivatives to get
$\|\nabla^j_0(\bar{g}_i(s)-\bar{g}_i(0))\|_{\infty}\lesssim\eta_i$ for $0\le j\le2$. The terminal charts have uniformly bounded metric
derivatives through order two on compact sets, so the comparison is spatial $C^2$. In particular
\[
  |\Rm(\bar{g}_i(s))|\longrightarrow R^{-6}\tag{13.6}\label{eq:13.6}
\]
locally uniformly, uniformly in time.

One can also obtain the terminal derivative comparison by differentiating the metric compatibility
identity. Schematically, with contractions by uniformly bounded inverse metrics understood,
\[
  \nabla_0P_i=\nabla_sP_i+D_i\ast P_i,\quad\nabla^2_0P_i=\nabla^2_sP_i+D_i\ast\nabla_sP_i+(\nabla_0D_i)\ast P_i+D_i\ast D_i\ast P_i.
\]
These formulas and \eqref{eq:13.5} bound both right sides by $C\eta_i$. Integrate from $s$ to $0$ to obtain the
claimed metric estimate. In the limit the full curvature norm is $\Lambda^{-1}\Lambda R^{-6}$ by \eqref{eq:4.1}, which explains
the normalization in \eqref{eq:13.6}.
\end{proof}

\Needspace{4\baselineskip}
\begin{lemma}[The limiting source in material coordinates]\label{res:heat-source}
\resultmark{Lemma}{The limiting source in material coordinates}
In the charts of Lemma~\ref{res:chart-time}, $f_{i,s}=|P_i|^2_{\bar g_i(s)}$ satisfies
\[
 \eta_i^{-2}f_{i,s}\longrightarrow \frac{y_1^2}{16}R^{-8}
\]
locally uniformly in space and time, and $\eta_i^{-2}f_{i,s}$ is uniformly bounded on the whole manifold.
\end{lemma}
\begin{proof}
The global bound follows from $|P_i|\le d_i\lesssim\eta_i$.
Pick arbitrary $s_i\in[-1,0]$. At the fixed material center \eqref{eq:13.6}
tends to one, as does the scaled maximum by \eqref{eq:1.1}. At that one time use the slice isometry and
Proposition~\ref{res:full-curvature-peak}. The center has root $\pm y_1$ and $D_{\ast}\to0$ with the actual remaining time. Points
in a fixed compact set are connected to it by paths in a larger compact set of unscaled length
$O(\sqrt{\ell_i})=o(\tau_i)$. Along these paths \eqref{eq:13.6} gives a positive lower bound while outside the tubes
the scaled curvature tends to zero. Thus the paths stay in one tube. The bound $|\dd z|_{\GG}\le C$
gives common leading root coordinates. Also $|\Rm|\le Cr^{-2}$ and $\min a\asymp\sqrt{\ell_i}$ force bounded $\rho/a$.
Consequently $a^2/\ell_i\to\Lambda$ on this compact set. From \eqref{eq:11.a} and \eqref{eq:11.5} the scaled full norm is
$u^{3/2}+o(1)$ and $\tau^{3/2}_i\quad|\Ric(g)|=y_1u/4+o(1)$. The choice of times and points was arbitrary, so
\[
  \frac{f_{i,s}}{\eta^2_i}=\frac{y^2_1}{16}|\Rm(\bar{g}_i(s))|^{4/3}+o(1)\longrightarrow \frac{y^2_1}{16}R^{-8}
\]
locally uniformly in space-time, with a global bound. No slice isometry has been differentiated in
time.

For the localization argument the relevant comparison of lengths is $\sqrt{\ell_i}/\tau_i\asymp_{\lambda}\tau^{N/2-3/4}_i \to0$.
The bound for $\dd z$ follows directly from the lifted metric because $\dd z$ annihilates every vertical
vector and takes value one on $D_z$. The small metric perturbations preserve its uniform bound. On
any fixed compact set the minimum of $R^{-6}$ is positive. One can therefore use the curvature upper
estimate to deduce $r\le C_K\sqrt{\ell_i}$ at the compared time. As $a$ is bounded below by $c\sqrt{\ell_i}$, all radial
variables remain bounded. The relation $u^{3/2}=(1+(\rho/\sqrt{m})^4)^{-3/2}$ then eliminates the slice radius
from the two limiting formulas. This expresses the limiting source in terms of the curvature of the
fixed material charts alone.
\end{proof}

\Needspace{4\baselineskip}
\begin{proof}[Proof of Proposition~\ref{res:coefficient-at-a-full-curvature-maximum}]
We use the metric limit of Lemma~\ref{res:chart-time} and the source limit of Lemma~\ref{res:heat-source} in the same fixed charts.
Solve $(\partial_s-\Delta_s)w_i=2f_{i,s}/\eta^2_i$, $w_i(-1)=0$. Then $|w_i|\le C(s+1)$
by comparison. In the fixed charts \eqref{eq:13.5} and metric comparison bound the first spatial and
temporal variations of the coefficients and sources. Interior compactness gives a bounded solution
on the complete product with zero initial trace by the barrier. Uniqueness follows by comparison
with small multiples of $e^{Cs}(1+R^2+y^2)$ and exhaustion. Translation invariance makes the solution
independent of $y$. Divide \eqref{eq:13.2} by $\eta^2_i$. The left side becomes the desired ratio, the error is
$O(\ell_i/\eta_i)=o(1)$, and the leading value is $w_i(x_{t_i},0)$. Duhamel on the limit product gives the first
expression in \eqref{eq:13.4}. Bolt transitivity removes the subsequence dependence.

In these charts the limiting Cauchy problem has the explicit form
\[
  (\partial_s-\Lambda^{-1}(\Delta_E+\partial^2_y))w=\frac{y^2_1}{8}R^{-8},\qquad w(-1)=0.
\]
Local compactness can first be applied away from the bottom, on each set $s\ge-1+\delta'$ with $\delta'>0$.
The bound $|w|\le C(s+1)$ then extends the solution continuously to the initial surface. The
barrier for uniqueness grows quadratically and satisfies the supersolution inequality if $C\ge10/\Lambda$.
The translated solution $w(x,y+c,s)$ has identical data for every $c$, so uniqueness removes the line
variable. Thus
\[
  w(o,0,0)=\frac{y^2_1}{8}\int^0_{-1}(e^{-s\Delta_E/\Lambda}R^{-8})(o)\dd s,\qquad\frac{\ell_iD_{\mathrm{fr}}}{\eta^2_i}=\frac{D_{\mathrm{fr}}}{\ell_i\tau_i^{-3}} .
\]
The frozen error divided by $\eta^2_i$ is $O(\tau^{3/2}_i )$. The substitution $v=-s$ gives the heat integral in
\eqref{eq:13.4}.

Finally $\Delta_ER^{-2}=-8R^{-8}$. Integrating $\partial_ve^{v\Delta_E/\Lambda}R^{-2}$ proves the second formula. The heat
evolution of $R^{-8}$ is positive and strictly below one for $v>0$ by the strong maximum principle on
this connected space, giving the strict inequalities.
\end{proof}

\Needspace{9\baselineskip}
\section{Flat products and the extension problem in higher dimensions}\label{sec:14}
The fifth direction in Theorem~\ref{res:finite-time-singularity-in-dimension-five} carries the varying resolution parameter. All further directions
may be taken flat. We record also the effect of this operation on the heat comparison of Section~\ref{sec:13}.

\Needspace{4\baselineskip}
\begin{theorem}[Products with flat tori]\label{res:products-with-flat-tori}
\resultmark{Theorem}{Products with flat tori}
For any closed Ricci flow $g(t)$ on $M$ and fixed flat torus $(\T^b,h)$, $G(t)=g(t)\oplus h$
is a Ricci flow with the same maximal time. Under the projection $\pi$ the scalar curvature and
norms of Ricci and full curvature are the lifts of those on $M$. Also $D^G_{\mathrm{fr}}((x,\theta),t,\ell)=D^g_{\mathrm{fr}}(x,t,\ell)$
for every admissible step.
\end{theorem}
\begin{proof}
The inverse metric is block diagonal and cross derivatives vanish. The Christoffel formula
therefore splits the connection, and flatness leaves only the base curvature. Contracting in product
orthonormal frames gives the identities and $\partial_tG=-2\Ric_G$. Extending $g$ extends $G$. Conversely
a smooth extension of $G$ bounds its curvature up to the finite endpoint by compactness, hence
bounds that of $g$. Apply the closed-flow extension theorem \cite{r4}. The extension need not preserve
the splitting. At a fixed time $s$, $\Delta_G=\Delta_g+\Delta_h$, so uniqueness gives $e^{v\Delta_{G(s)}}\pi^{\ast}f=\pi^{\ast}e^{v\Delta_{g(s)}}f$.
Take $s=t-\ell,v=\ell$. Explicitly, for vector fields lifted from the two factors, the mixed covariant
derivatives vanish and
\[
  \Rm_G((X,U),(Y,V),(Z,W),(L,B))=\Rm_g(X,Y,Z,L).
\]
An orthonormal product basis therefore adds only zero entries to the contractions. The Ricci tensor
is $\Ric_g\oplus0$ and the scalar is $\pi^{\ast}S_g$. For the heat operator, the function $u(v,x,\theta)=(e^{v\Delta_{g(s)}}f)(x)$
solves $(\partial_v-\Delta_{G(s)})u=0$ with $u(0)=\pi^{\ast}f$, because the torus Laplacian annihilates it. This
argument holds at the same fixed earlier time and the same material point as the comparison in
Section~\ref{sec:13}.
\end{proof}

\Needspace{4\baselineskip}
\begin{proof}[Proof of Corollary~\ref{res:flat-products-and-the-critical-ricci-exponent}]
In dimension five use Lemma~\ref{res:reduction-to-a-circle-integral} and Proposition~\ref{res:endpoint-and-concentration}. In higher dimensions
take $b=n-5$. Theorem~\ref{res:products-with-flat-tori} preserves all pointwise limits, $Q$, and the heat comparison and
coefficient. Fubini multiplies each integral including \eqref{eq:12.3} by the volume of the added torus.
\end{proof}

\Needspace{4\baselineskip}
\begin{corollary}[Maximum sets, singular sets and blow-up limits]\label{res:maximum-sets-singular-sets-and-blow-up-limits}
\resultmark{Corollary}{Maximum sets, singular sets and blow-up limits}
The maximum set of full curvature and the spatial singular set are the respective
base sets times $\T^b$. If pointed rescalings $Q_ig(t_i+s/Q_i)$, $Q_i\to\infty$, converge smoothly on compact
sets to $X$, the product rescalings converge to $X\times\R^b$ with static Euclidean factor.
\end{corollary}
\begin{proof}
For maxima use the pointwise identities. For singularity test unbounded curvature on each
product neighborhood over every terminal interval. Such neighborhoods form a basis. Finally $Q_ih$
has injectivity radius growing as $\sqrt{Q_i}$, so every fixed ball is eventually Euclidean. Take products of
the corresponding isometries with the base convergence maps. In detail, if there is a neighborhood
$U$ of $x$ with curvature bounded on $U\times[t_{\ast},T)$, then $U\times\T^b$ has the identical bound for the product.
Conversely a neighborhood of $(x,\theta)$ with such a bound contains some $U\times V$, with $\theta\in V$, so
restriction to this fixed torus coordinate bounds curvature on $U$. For the limit, write $h$ using a
Euclidean universal cover with lattice $\LL$. The map $w\mapsto\theta_i+[w/\sqrt{Q_i}]$ is an isometric embedding
of any fixed Euclidean ball for all large $i$ into the rescaled torus. This map is independent of the
rescaled time. Its product with the base convergence maps gives smooth convergence on every
compact space-time domain.
\end{proof}

\Needspace{4\baselineskip}
\begin{corollary}[Dependence of extension on dimension]\label{res:dependence-of-extension-on-dimension}
\resultmark{Corollary}{Dependence of extension on dimension}
Let $\mathsf{E}_m$ assert smooth extension at any finite endpoint for every closed $m$-dimensional
flow with bounded scalar curvature. Then $\mathsf{E}_{m+b}\Rightarrow\mathsf{E}_m$ for $m\ge2$, $b\ge1$. Assuming
$\mathsf{E}_4$, Theorem~\ref{res:finite-time-singularity-in-dimension-five} implies that $\mathsf{E}_m$ holds exactly for $m=2,3,4$ among dimensions $m\ge2$.
\end{corollary}
\begin{proof}
A counterexample in dimension $m$ gives one in $m+b$ by Theorem~\ref{res:products-with-flat-tori}. This proves the
direction and the conditional classification. A high-dimensional example alone gives no downward
implication for counterexamples. For $m=2,3$ one can also choose record maxima $Q_i\to\infty$ at
times $t_i$ if extension fails. Scaling by $Q_i$ gives curvature at most one on $[-4,0]$ for large $i$, with
equality at the center. The pointwise part of \eqref{eq:13.1} with $\ell_i=1/Q_i$ gives scaled $|\Ric|^2\lesssim\ell_i$ there
without the peak hypothesis. This contradicts $|\Rm|\le C|\Ric|$ in those dimensions.

To see the constants with the four-covariant norm, in dimension two let $K$ be the Gauss
curvature. The four nonzero entries up to sign give $|\Rm|^2=4K^2$, and $\Ric=Kg$ gives $|\Ric|^2= 2K^2$. In dimension three diagonalize $\Ric$. The off-diagonal curvature-operator entries then vanish
since each is, up to sign, an off-diagonal Ricci entry. Write $A,B,C$ for the three sectional curvatures.
The Ricci eigenvalues are $A+B,B+C,C+A$. Hence
\[
  |\Rm|^2=2|\Ric|^2 (n=2),\qquad|\Rm|^2=4(A^2+B^2+C^2)=4|\Ric|^2-\Scal^2 (n=3).
\]
At a record maximum take $Q_i=\max_{s\le t_i}Q(s)=Q(t_i)$. Smoothness on compact subintervals forces
$t_i$ to approach the finite endpoint. Thus the scaled window of length four lies within the original
existence interval for large $i$. The contradiction is $1\le4|\Ric_{\mathrm{scaled}}|^2\le C/Q_i$. No compactness of a
sequence of rescaled manifolds is required.
\end{proof}

\appendix
\Needspace{9\baselineskip}
\section{An independent heat profile on a two-dimensional base}\label{sec:A}
On the square $\T^2$ put $F=4-2\cos z_1-2\cos z_2$ and $\zeta=e^{t\Delta}(F^N+\ii F^{N+1})$, $N\ge1$. Wherever
$\zeta=me^{\ii\phi}\ne0$,
\[
  m_t=\Delta m-m|\nabla\phi|^2,\qquad\phi_t=\Delta\phi+2\langle\nabla\log m,\nabla\phi\rangle.
\]
Define $L_j(X)=\sum^j_{b=0}(-4)^b(j!)^2X^{j-b}/(b!((j-b)!)^2)$. These polynomials are independent of the
weight $L$.

\Needspace{4\baselineskip}
\begin{proposition}[The isolated terminal zero and the phase gradient]\label{res:the-isolated-terminal-zero-and-the-phase-gradient}
\resultmark{Proposition}{The isolated terminal zero and the phase gradient}
For all sufficiently small $\tau>0$,
\[
  c(\tau+F)^{N+1}\le|\zeta(z,-\tau)|\le C(\tau+F)^N.
\]
The only terminal zero is the origin. If $X_1$ is the smallest positive root of $L_N$, then
\[
  \lim_{\tau\downarrow0}\tau^{-N-1}\min|\zeta|=4X_1|L'_N(X_1)|,\qquad\lim_{\tau\downarrow0}\tau^{3/2}\|\nabla\phi\|_{\infty}=\frac{1}{2\sqrt{X_1}}.\tag{A.1}\label{eq:A.1}
\]
\end{proposition}
\begin{proof}
Let $U_j=e^{-\tau\Delta}F^j$. Since $F=|z|^2+O(|z|^4)$ and $\Delta|z|^{2a}=4a^2|z|^{2a-2}$, the finite Fourier
expansion gives
\[
  \tau^{-j}U_j(\sqrt\tau\,y)=L_j(|y|^2)+O(\tau) \text{in }C^1_y\text{ on bounded sets}.
\]
Indeed the spatial remainder after $b\le j$ Laplacians is $O(|z|^{2j+2-2b})$, losing one spatial order upon
differentiation. The time remainder after degree $j$ is $O(\tau^{j+1})$ in fixed spatial norms. Comparing
coefficients yields $L_0=1$, $L_1=X-4$ and
\begin{gather*}
  L_{j+1}=(X-4(2j+1))L_j-16j^2L_{j-1}=(X-4(j+1))L_j-4XL'_j,\\
  0=4XL''_j+(4-X)L'_j+jL_j.
\end{gather*}
For example, if $c_{j,l}$ is the coefficient of $X^l$ in $L_j$, then
\[
  c_{j,l}=\frac{(-4)^{j-l}(j!)^2}{(j-l)!(l!)^2},\qquad4(l+1)^2c_{j,l+1}=-(j-l)c_{j,l}.
\]
The second identity is the coefficient equation for the ODE. The relation $c_{j+1,l}=c_{j,l-1}-4(j+ 1+l)c_{j,l}$, with out-of-range indices set to zero, gives the derivative recurrence. Eliminating the
derivative by $XL'_j=jL_j+4j^2L_{j-1}$ gives the three-term recurrence. Positivity of the roots follows
inductively because the signs force a root between zero and the first root of $L_j$, one in each internal
gap, and one beyond its largest root. This accounts for all $j+1$ roots.

At the roots of $L_j$ the signs of $L_{j+1}$ are opposite to those of $L_{j-1}$. Together with $L_{j+1}(0)= (-4)^{j+1}(j+1)!$ and monicity, induction gives simple positive interlacing roots. On a compact
$y$-ball $|L_N|+|L_{N+1}|$ therefore has positive minimum. The rescaled real and imaginary coefficients
tend uniformly to these polynomials. Since $|A+\ii\tau B|\ge\tau(|A|+|B|)/\sqrt{2}$ for $0<\tau\le1$, this proves
the lower bound there. For $K\sqrt{\tau}\le|z|\le r_0$ expand $U_j=|z|^{2j}(1+O(|z|^2)+O(\tau/|z|^2))$ and use the
real part. Outside use uniform convergence. The upper bound follows from the same expansions.

At a root circle both components are $O(\tau^{N+1})$. The lower bound confines minimizers to
bounded $y$ and every limit lies on such a circle. The imaginary part gives lower limit at least
$\min_{L_N(X)=0}|L_{N+1}(X)|$ after normalization. On each fixed ray the real part changes sign near each
simple root, giving exact real-part zeros and the matching upper bound. The ODE implies
\[
  \mathcal{E}=X^2(L'_N)^2+\frac{N}{4}XL^2_N,\qquad\mathcal{E}'=\frac{1}{2}X^2(L'_N)^2+\frac{N}{4}L^2_N>0 (X>0).
\]
At a root $|L_{N+1}|=4X|L'_N|=4\sqrt{\mathcal{E}}$, so the first root realizes the minimum.

The cancellation in this energy derivative follows by replacing $2X^2L'_NL''_N$ with $\frac{1}{2}X(X- 4)(L'_N)^2-\frac{N}{2}XL_NL'_N$. The last term cancels the mixed derivative of $(N/4)XL^2_N$. Equality in the
remaining positive expression at $X>0$ would require a double root. For the upper bound at the
smallest circle, choose any unit vector $e$ and put $y=re$. The derivative of $L_N(r^2)$ at $r=\sqrt{X_1}$ is
$2\sqrt{X_1}L'_N(X_1)\ne0$. The uniform $C^1$ expansion produces a real-part zero at $r=\sqrt{X_1}+O(\tau)$ by
the intermediate value theorem and the derivative lower bound. The imaginary part at that zero
divided by $\tau^{N+1}$ tends to $L_{N+1}(X_1)$. This realizes the sharp lower bound for the modulus.

For the phase, $|\nabla U_j|\lesssim(\tau+|z|^2)^{j-1/2}$ near zero by the differentiated series. The lower bound
implies $\tau^{3/2}|\nabla\phi|\lesssim(\tau/(\tau+|z|^2))^{3/2}$ there, tending to zero when $|y|\to\infty$. Away from zero the
same limit is immediate. On bounded sets write $\tau^{-N}\zeta=A_{\tau}+\ii\tau B_{\tau}$. Then
\[
  \tau^{3/2}|\nabla_z\phi|=\tau\left|\Im\frac{\nabla_yA_{\tau}+\ii\tau\nabla_yB_{\tau}}{A_{\tau}+\ii\tau B_{\tau}}\right|.
\]
Off root circles the limit is zero. At a limiting root circle of squared radius $X$ the denominator is
at least $\tau|B_{\tau}|$, giving upper limit $2\sqrt{X}|L'_N(X)|/|L_{N+1}(X)|=1/(2\sqrt{X})$. At exact real-part zeros
the imaginary part of the quotient attains this bound in the limit. Maximizing selects $X_1$. For the
last equality, at a real-part zero with $B_{\tau}\ne0$,
\[
  \Im\frac{\nabla_yA_{\tau}+\ii\tau\nabla_yB_{\tau}}{\ii\tau B_{\tau}}=-\frac{\nabla_yA_{\tau}}{\tau B_{\tau}}.
\]
Taking its norm and multiplying by $\tau$ gives the matching lower bound on the first circle. Thus the
extremizing points for the two limits in \eqref{eq:A.1} can be obtained from the same nearby zero of the
real part.
\end{proof}

The isolated zero rules out dependence on a single circle factor. A geometric construction
over two base directions would additionally need both lifts, their bracket and a projected tensor
equation. This appendix does not furnish that construction.
\Needspace{9\baselineskip}
\section{Verification of the model constants}\label{sec:B}
The companion program \texttt{RicciFlow-Expanded-Checks.py} uses Python 3.10 or later with SymPy,
NumPy and SciPy. The checks require assertions to be enabled. The program verifies the moving-frame,
Cartesian and radial identities, endpoint powers and numerical intervals. It also tests the
low-dimensional curvature contractions of Section~\ref{sec:14} and both polynomial recurrences, differential
equations and energy identities of Section~\ref{sec:2} and Appendix~\ref{sec:A} for $1\le j\le16$. It does not test the
parabolic gluing theorem.
\Needspace{8\baselineskip}
\subsection{Geometric checks and a coordinate cross-check}\label{sec:B.1}
For symbolic reduction put $m/R^2=2v/(1+v^2)$, $l=(1-v^2)/(1+v^2)$, $0<v<1$. Differentiation
at fixed $m$ is $\partial_R-2v(Rl)^{-1}\partial_v$ in the independent variables $(R,v)$. The script builds the curvature
matrices from the connection and checks the Ricci contraction, squared norm, double commutators,
curvature actions, divergence identities, radial equations and \eqref{eq:4.2} as rational identities. It also
substitutes $N=6$ into all seven powers of Section~\ref{sec:9} and checks their slopes in $N$.

For comparison one can work on the punctured Cartesian cover. Set $X=|x|^2$, $Y=R^2= \sqrt{X^2+m^2}$. Let $\epsilon$ count axial order. Through order two, in ordinary coordinates,
\begin{gather*}
  g_m=\frac{Y}{X}I-\frac{m^2}{YX^2}(xx^{\top}+(J_1x)(J_1x)^{\top}),\\
  G_{ij}=(g_m)_{ij}+\epsilon^2(H_2)_{ij},\qquad G_{i5}=-\frac{1}{2}\epsilon w(J_2x)_i,\\
  G_{55}=1+\epsilon^2\frac{m^2(p^2+w^2)+w^2X^2}{4Y}.
\end{gather*}
Indeed $\partial_z=D_z-\epsilon wZ_m/2$, $g_m(Z_m,\cdot)=(J_2x)\cdot\dd x$ and $|Z_m|^2=X^2/Y$. The time velocity is
$\epsilon^2\omega XJ_2x/(2Y)$. For first-kind Christoffel matrices $(L_a)_{ij}=\Gamma_{aji}$ put $U_a=G^{-1}L_a$. Differentiating
$G^{-1}$ and using $\partial_aG=L_a+L^{\top}_a$ gives
\[
  R_{ab}=G^{-1}(\partial_aL_b-\partial_bL_a-L^{\top}_aU_b+L^{\top}_bU_a).
\]
Differentiate before evaluating at $x=(1,0,0,0)$. Right quaternion multiplication is transitive
on links and commutes with the $J_i$. Dilation normalizes $\rho=1$. The order-two target in these
coordinates is
\[
  \epsilon^2\OO_{\zeta}(q-p_z-p^2+w^2+\ii(\omega-w_z-2pw)).
\]
The coordinate change from lifted to ordinary arguments differs from the identity at order one, so
it changes this target only at order three and above. The lower-order vanishing and target follow
tensorially from Section~\ref{sec:4}. The companion script also checks this result directly in Cartesian
coordinates independently of the moving-frame contractions. In the script the axial matrix index
is 4 in zero-based array notation. With the above $X,Y$ kept formal until evaluation, the total
operators on the coefficients are
\[
  D_i=\partial_{x_i}+2x_i(\partial_X+XY^{-1}\partial_Y),\quad D_m=m\partial_m+m^2Y^{-1}\partial_Y,\quad D^{\mathrm{coord}}_z =pD_m+p_z\partial_p+w_z\partial_w.
\]
Each axial derivative raises the formal order by one. For $G=\sum^2_{j=0}\epsilon^jG_j$ compute inverse coefficients
recursively by $I_0=G^{-1}_0$, $I_j=-I_0\sum^j_{k=1}G_kI_{j-k}$. Form $L_a$ from the first derivatives and its curl
from the second derivatives, contract $R_{ab}$ and add the time term $qD_mG_0+\LL_{\omega XJ_2x/(2Y)}G_0$ at order
two. Subtract the target above. The script reduces every entry at orders zero, one and two to zero
as a rational identity in $v,p,w,p_z,w_z,q,\omega$, with $m=2v/(1-v^2)$ at $\rho=1$. This last test checks
axial orders only. It contains neither the interpolation annulus nor the estimated higher-order
error.

To detail the coordinate check, write $U^{(r)}_a =\sum^r_{j=0}I_jL^{(r-j)}_a$ for the coefficient of order $r$. In
the curvature formula the coefficient of $L^{\top}_aU_b$ is $\sum^r_{j=0}(L^{(j)}_a)^{\top}U^{(r-j)}_b$. The identity follows by
differentiating $U_b=G^{-1}L_b$, subtracting the term with $a,b$ exchanged and adding the commutator.
The $L_a$ part of $G_a=L_a+L^{\top}_a$ cancels against the commutator. Only the transpose terms in the
displayed formula remain. The first and second derivatives of the metric must be computed before
evaluation on the radial axis, since a component that vanishes on that axis can have a nonzero
transverse derivative there. The test then uses the order-two time term on $G_0$ only. This explains
the separate roles of the formal order and of the radial substitution in the script.
\Needspace{8\baselineskip}
\subsection{Certified enclosures for the heat coefficient}\label{sec:B.2}
The following open intervals are tested by rational comparisons.
\begin{center}
\begin{tabular}{@{}cll@{}}
\toprule
$N$ & Quantity & Interval \\
\midrule
6 & $y_1\qquad(0.628480752508718,0.628480752508719)$ \\
 & $\Lambda/c_{12}\qquad(5.610526674,5.610526675)10^{-6}$ \\
 & $C_6\qquad(0.03009823380,0.03009823381)$ \\
8 & $y_1\qquad(0.546962092276304,0.546962092276305)$ \\
 & $\Lambda/c_{16}\qquad(6.334540154,6.334540155)10^{-9}$ \\
 & $C_8\qquad(0.02279667481,0.02279667483)$ \\
\bottomrule
\end{tabular}
\end{center}
The script generates $P_k$ by recurrence and counts real roots exactly on $[0,a]$ and $[a,b]$ for each
bracket $(a,b)$. The counts are zero and one. Both first crossings have negative slope. Bisect 60
times and use interval Horner arithmetic for $-2P'_k$. Enclose $\sqrt{384}$ by consecutive multiples of
$10^{-40}$ using integer square roots.

Set $q=R^{-2}$ and $x=2q-1$. The identities $\Delta_Eq=-8q^4$, $|\nabla q|^2=4q^3(1-q^2)$ transform the
radial heat generator into
\[
  \DD_x=(2(1+x)^3-\frac{1}{2}(1+x)^5)\partial^2_x-(1+x)^4\partial_x.
\]
Indeed $\Delta_Ex=2\Delta_Eq=-16q^4=-(1+x)^4$ and
\[
  |\nabla x|^2=4|\nabla q|^2=16q^3(1-q^2)=2(1+x)^3-\frac{1}{2}(1+x)^5.
\]
The chain rule for $\Delta_EF(x)$ gives the stated operator. Both endpoints of the interval in $x$ correspond
to a geometric limit. At $x=1$ the function $q$ is smooth in the disk coordinates. At $x=-1$
one approaches infinity. The maximum principle below is applied to functions on the complete
resolution, so there is no artificial boundary condition at either endpoint.

We need $e^{\Delta_E/\Lambda}q$ at $x=1$. Round $1/\Lambda$ down to the grid $10^{-17}\mathbb{Z}$. The error is at most $8\cdot10^{-17}$
by contraction applied to $\Delta_Eq$. Divide the rational time into $m_{\ast}$ equal steps of size $h$. With
spatial Chebyshev degree $n$ let $K_n$ truncate $\DD_x$ to degree $n$. Floating-point exponentiation supplies
candidate endpoint vectors $a,b$ rounded to multiples of $2^{-60}$. The first endpoint is exactly $(1+x)/2$
and adjacent steps share their endpoint. For a cubic Bernstein polynomial in step time take the
four control vectors
\[
  B_0=a,\quad B_1=a+\frac{h}{3}K_na,\quad B_2=b-\frac{h}{3}K_nb,\quad B_3=b.
\]
After raising the derivative from degree two to three, the controls of $h(\partial_t-\DD_x)$ applied to this
trial function are
\[
  (3-j)(B_{j+1}-B_j)+j(B_j-B_{j-1})-h\DD_xB_j,\qquad0\le j\le3,
\]
omitting zero factors. The final operator is the full generator through degree $n+3$. If $A$ multiplies
by $2(1+x)$ and $D$ differentiates in the Chebyshev basis, $64\DD_x=(16A^3-A^5)D^2-4A^4D$ has
integer entries. The derivative rule follows from $T'_j=jU_{j-1}$ in the usual Chebyshev notation. Thus
all residuals after candidate generation are computed with integers and common denominators.

To derive the control formula, let $\mathfrak{b}_{k,j}(v)=(^k_j)v^j(1-v)^{k-j}$ and $P(v)=\sum^3_{j=0}B_j\mathfrak{b}_{3,j}(v)$,
$0\le v\le1$. The physical derivative is $h^{-1}P'(v)$ and
\[
  P'(v)=3\sum^2_{j=0}(B_{j+1}-B_j)\mathfrak{b}_{2,j}(v),\qquad\mathfrak{b}_{2,j}=\frac{3-j}{3}\mathfrak{b}_{3,j}+\frac{j+1}{3}\mathfrak{b}_{3,j+1}.
\]
Collecting the coefficient at index $j$ yields the two finite differences displayed above. The spatial
operator raises degree by at most three. In particular discarding the last three coefficients after
applying $\DD_x$ could underestimate the residual. In the implementation the integer matrix $L=64\DD_x$
is kept with $n+4$ rows. Only the candidate endpoint slopes use its first $n+1$ rows.

Writing $h=p'/q'$ in lowest terms and using the common endpoint grid $1/S$ with $S=2^{60}$ gives
the common control denominator $192q'S$. The residual controls then have common denominator
$64q'(192q'S)$. This follows by multiplying the derivative controls by $64q'$ and the spatial matrix
contribution by $p'$. Thus neither the matrix exponential nor a floating-point estimate for its
rounding error is needed in the comparison proof. Any candidate path passing the rational
inequalities gives a valid enclosure.

Because the Bernstein weights are nonnegative and sum to one and $|T_j|\le1$, the largest
coefficient $\ell^1$ norm among the four controls bounds the time integral of the supremum residual
on a step. Each trial polynomial is smooth and bounded on $E$, including the bolt. Comparison
on the complete space follows by adding a small multiple of $e^{Ct}(1+R^2)$ and exhausting. The
accumulated error is at most the sum of these bounds plus time rounding. For $(n,m_{\ast})= (32,256),(40,512),(48,2048)$ the observed error bounds were respectively below $4.46\cdot10^{-9}$, $5.54\cdot$
$10^{-10}$ and $8.92\cdot10^{-12}$. Their intersection is contained in
\[
  0.75113065213<(e^{\Delta_E/\Lambda}R^{-2})(o)<0.75113065216.
\]
The script uses the actual rational intersection before rounding in \eqref{eq:13.4}. Different numerical
libraries may change the candidate nodes. Only the checked residual and interval assertions certify
the resulting enclosures.

For example, if $[a,b]$ encloses $y_1$, $[l_{-},l_{+}]$ encloses $\Lambda$ and $[H_{-},H_{+}]$ encloses the heat value, the
monotone interval evaluation is
\[
  \frac{a^2l_{-}(1-H_{+})}{64}\le C_N\le\frac{b^2l_{+}(1-H_{-})}{64}.
\]
Both outer expressions are rational in the computation. The nonempty intersection of the three
runs is checked before using these inequalities. The interval tests certify the constants of the
explicit model independently of the analytic construction in Sections~\ref{sec:7}--\ref{sec:10}.

\clearpage
\phantomsection

\bigskip

\begingroup
\small
\scshape
\setlength{\parindent}{1.5em}
\hypersetup{urlcolor=black}

Yuxing Deng, School of Mathematics and Statistics,
Beijing Institute of Technology, Beijing, 100081, China,
\href{mailto:6120180026@bit.edu.cn}{6120180026@bit.edu.cn}

\bigskip

Wenxuan Wu, School of Mathematics and Statistics,
Beijing Institute of Technology, Beijing, 100081, China,
\href{mailto:3120261510@bit.edu.cn}{3120261510@bit.edu.cn}

\par
\endgroup


\addcontentsline{toc}{section}{References}
\begin{thebibliography}{99}

\bibitem{r1} R. H. Bamler. Entropy and heat kernel bounds on a Ricci flow background. \href{https://arxiv.org/abs/2008.07093}{arXiv:2008.07093},
comparison following (5.7) and Theorem 7.1.

\bibitem{r2} S. Brendle and N. Kapouleas. Gluing Eguchi--Hanson metrics and a question of Page.
\href{https://arxiv.org/abs/1405.0056}{arXiv:1405.0056}, Propositions 2.1, 5.1 and 5.2.

\bibitem{r3} J. Enders, R. Müller and P. M. Topping. On Type I singularities in Ricci flow. \href{https://arxiv.org/abs/1005.1624}{arXiv:1005.1624}.

\bibitem{r4} R. S. Hamilton. The formation of singularities in the Ricci flow. Surveys in Differential
Geometry 2 (1995), 7--136.

\bibitem{r5} H. Huang. The Cauchy problem for fully nonlinear parabolic systems on manifolds.
\href{https://arxiv.org/abs/1506.05030}{arXiv:1506.05030}, Theorems 2.2--2.4.

\bibitem{r6} J. O. Lye. Geodesics on a K3 surface near the orbifold limit. Ann. Global Anal. Geom. 63
(2023), article 20. \href{https://arxiv.org/abs/2209.04814}{arXiv:2209.04814}, Section 2.

\bibitem{r7} OpenAI. Bounded scalar curvature and smooth extension of four-dimensional Ricci flow.
Preprint, September 24, 2026.

\bibitem{r8} OpenAI. A closed Ricci flow with bounded scalar curvature and finite-time curvature blowup.
Preprint, September 24, 2026.

\bibitem{r9} G. Perelman. The entropy formula for the Ricci flow and its geometric applications.
\href{https://arxiv.org/abs/math/0211159}{arXiv:math/0211159}, Section 3.

\bibitem{r10} N. Šešum. Curvature tensor under the Ricci flow. \href{https://arxiv.org/abs/math/0311397}{arXiv:math/0311397}.

\bibitem{r11} W.-X. Shi. Deforming the metric on complete Riemannian manifolds. J. Differential Geom.
30 (1989), 223--301.
\end{thebibliography}
\end{document}